\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,microtype,booktabs}
\usepackage{xcolor,tikz,needspace}
\usetikzlibrary{intersections,arrows.meta,positioning,calc,decorations.pathreplacing}
\definecolor{deep}{HTML}{123C53}
\definecolor{redtree}{HTML}{AC4226}
\definecolor{bluetree}{HTML}{136697}
\definecolor{sea}{HTML}{00776E}
\definecolor{muted}{HTML}{5C6370}
\usepackage[colorlinks=true,allcolors=deep,citecolor=sea]{hyperref}
\hypersetup{pdftitle={A Constant-Factor Approximation for Directed Steiner Tree in Planar Graphs},pdfauthor={Mohammad Hajiaghayi}}
\makeatletter
\g@addto@macro\normalsize{%
 \@setfontsize\normalsize\@xipt{13.2pt}
 \abovedisplayskip=8pt plus 2pt minus 2pt
 \belowdisplayskip=8pt plus 2pt minus 2pt
 \abovedisplayshortskip=3pt plus 1pt minus 1pt
 \belowdisplayshortskip=5pt plus 2pt minus 1pt
}
\normalsize
\renewcommand\section{\@startsection{section}{1}{\z@}%
 {-2.2ex plus -.7ex minus -.3ex}{.9ex plus .2ex}{\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
 {-1.8ex plus -.6ex minus -.2ex}{.7ex plus .2ex}{\normalfont\normalsize\bfseries}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}%
 {-1.5ex plus -.5ex minus -.2ex}{.5ex plus .2ex}{\normalfont\normalsize\bfseries}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}%
 {1.4ex plus .5ex minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\renewcommand\@maketitle{%
 \newpage
 \begingroup
 \centering
 {\LARGE\@title\par}
 \vskip .75em
 {\normalsize\lineskip .4em
  \begin{tabular}[t]{c}\@author\end{tabular}\par}
 \ifx\@date\@empty\else\vskip .5em {\normalsize\@date\par}\fi
 \endgroup
 \par\vskip .8em
}
\makeatother
\renewenvironment{abstract}{%
 \par\addvspace{.5\baselineskip}\normalfont\normalsize
 \begin{list}{}{%
  \setlength{\leftmargin}{.05\textwidth}%
  \setlength{\rightmargin}{\leftmargin}%
  \setlength{\labelwidth}{0pt}\setlength{\labelsep}{0pt}%
  \setlength{\itemindent}{0pt}\setlength{\listparindent}{0pt}%
  \setlength{\topsep}{0pt}\setlength{\partopsep}{0pt}%
  \setlength{\parsep}{0pt}%
 }%
 \item\relax
 {\centering\bfseries\abstractname\par}%
 \nobreak\vspace{.35\baselineskip}\noindent\ignorespaces
}{\par\end{list}\addvspace{.8\baselineskip}}
\newtheoremstyle{compactplain}
 {6pt plus 2pt minus 2pt}{6pt plus 2pt minus 2pt}
 {\itshape}{}{\bfseries}{.}{.5em}{}
\newtheoremstyle{compactremark}
 {6pt plus 2pt minus 2pt}{6pt plus 2pt minus 2pt}
 {\normalfont}{}{\itshape}{.}{.5em}{}
\theoremstyle{compactplain}

\usepackage[breakable,skins]{tcolorbox}
\newcounter{algorithm}
\makeatletter
\newtcolorbox[use counter*=algorithm]{procedure}[1]{
    before upper={\setlength{\parindent}{0pt}\protected@edef\@currentlabel{\p@algorithm\thealgorithm}},
    nameref={#1},
    enhanced,breakable,lines before break=8,
    title={Algorithm \thealgorithm. #1},
    title after break={Algorithm \thealgorithm. #1 (continued)},
    fonttitle=\normalfont\bfseries,fontupper=\normalfont,
    colback=white,colbacktitle=white,coltitle=black,colframe=black,
    boxrule=0pt,leftrule=0pt,rightrule=0pt,toprule=.5pt,bottomrule=.5pt,
    frame hidden,
    overlay={\draw[black,line width=.5pt]
      ([yshift=-.25pt]frame.north west)--([yshift=-.25pt]frame.north east);},
    borderline south={.5pt}{0pt}{black},
    arc=0pt,outer arc=0pt,boxsep=0pt,
    left=0pt,right=0pt,top=4pt,bottom=4pt,
    lefttitle=0pt,righttitle=0pt,toptitle=4pt,bottomtitle=3pt,titlerule=0pt,
    before skip=7pt plus 2pt minus 1pt,after skip=7pt plus 2pt minus 1pt}
\makeatother
\setlist[enumerate]{itemsep=1.5pt plus .5pt minus .5pt,topsep=4pt plus 1pt minus 1pt,parsep=.5pt,partopsep=1pt}
\setlist[itemize]{itemsep=1.5pt plus .5pt minus .5pt,topsep=4pt plus 1pt minus 1pt,parsep=.5pt,partopsep=1pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\allowdisplaybreaks[1]
\tikzset{arc/.style={-{Stealth[length=2mm]},semithick},dot/.style={circle,fill,inner sep=1.5pt},pt/.style={circle,fill=white,draw=deep,semithick,inner sep=2pt}}
\title{\bfseries A Constant-Factor Approximation for\\ Directed Steiner Tree in Planar Graphs}
\author{Mohammad Hajiaghayi\\University of Maryland, College Park\\\texttt{hajiagha@umd.edu}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Directed Steiner tree asks for a minimum-cost set of arcs
that connects a root to every terminal by directed paths.
We give a deterministic polynomial-time constant factor approximation
for planar digraphs with nonnegative rational arc costs and
arbitrary terminal locations. This removes the logarithmic
dependence on the number of terminals in the approximation
guarantee of Friggstad and Mousavi. For every fixed positive
rational $\varepsilon$, we obtain a factor of $15/2+\varepsilon$
on planar directed acyclic graphs. This sharper bound also
holds under any fixed bound on the weak diameters of the strongly
connected components, measured by unweighted distances in the
whole underlying undirected graph.

\smallskip\noindent
Both algorithms cut the drawing along a current solution. For each
departure of a tree from the cut, we count its branches returning
to a given boundary interval only once. In a general digraph we first
connect parts of the drawing by paths that may start at several
vertices, then reach those vertices from the root. In an acyclic
digraph a topological ordering lets us change many incoming paths
at once. We choose paths for all these changes simultaneously and
use the interval counts to bound their expected cost.
\end{abstract}

\section{Introduction}

An arc that lies on the routes to many terminals need be bought only
once. This is the source of the savings in directed Steiner tree and
of much of the difficulty in approximating it. Even a planar drawing
can accommodate a single expensive arc followed by arbitrarily many
free branches. A good algorithm has to recognize when to pay for the
shared arc. In a directed graph it must also ensure that the root can
reach the point at which the sharing begins.

In \emph{directed Steiner tree}, the input is a finite directed multigraph $G$ with
vertex set $V$, arc set $E$, a root $r\in V$, and a set $T\subseteq V$ of $k=|T|$
terminals. Parallel arcs, antiparallel arcs and self-loops are allowed.
Each arc $e\in E$ has its own nonnegative rational cost $c_e$. A feasible
solution is a set $S\subseteq E$ containing a directed path from $r$ to each
terminal, allowing the empty path when the terminal is $r$.
Its cost is $\sum_{e\in S}c_e$. On feasible instances we write $\mathrm{OPT}$ for
the minimum cost. We assume that the underlying undirected graph is
planar. Terminals can lie anywhere in the drawing. No embedding is
supplied, but one can be found by a planarity test.
An $\alpha$-approximation reports infeasibility if some terminal is
unreachable from $r$ and otherwise returns a feasible set of cost at
most $\alpha\,\mathrm{OPT}$, in particular of cost zero if $\mathrm{OPT}=0$.

Friggstad and Mousavi~\cite{FM} obtained an $O(\log k)$-approximation
by repeatedly separating the instance along shortest paths from the
root. Their analysis pays for the separators on successive levels of
a recursion. We show that the dependence on the number of terminals
can be removed.

\begin{theorem}\label{thm:constant10}
Directed Steiner tree on finite planar digraphs in the above model
admits a deterministic polynomial-time $8{,}500$-approximation\footnote{Although we substantially improved the original constant, optimizing it was not the goal of this research.}.
In time polynomial in the binary input length, it reports infeasibility
or returns a feasible arc set of cost at most $8{,}500\,\mathrm{OPT}$.
The same algorithm on a deterministic exact-rational algebraic RAM
uses words of $O(\log(|V|+|E|+2))$ bits and a total number of instructions
polynomial in $|V|+|E|$. It uses exact rational arithmetic and comparisons
without conversion of rationals to words, floor or bit extraction.
All intermediate values have bit length polynomial in the binary input length.
\end{theorem}

The numerical constant in Theorem~\ref{thm:constant10} is large.
The point of the result is that the cost of resolving directed
dependencies can be bounded independently of the size of the instance.
With additional structure we can make this cost much smaller.

The \emph{weak diameter} of a vertex set is the maximum, over pairs
of its vertices (possibly equal), of their unweighted distance in the
whole underlying undirected simple graph. We count edges, ignoring
directions, multiplicities and loops, and retain vertices unreachable
from the root. In general take the supremum in $\mathbb N\cup\{\infty\}$,
with infinite distance between disconnected vertices. Strongly connected
components are defined by mutual reachability using zero or more arcs.
The connecting path may leave the component. Every finite strongly
connected component has finite weak diameter, and a singleton has diameter zero.

\begin{theorem}[Acyclic graphs and bounded components]\label{thm:dagintro}
For every fixed positive rational $\varepsilon$, there is a
deterministic polynomial-time $(15/2+\varepsilon)$-approximation on
finite planar directed acyclic graphs (parallel arcs allowed, no directed
cycle of positive length). For every fixed integer $d_0\ge0$, the same guarantee
holds on finite planar digraphs whose strongly connected components all
have weak diameter at most $d_0$. In both cases the input conventions above
apply, with no embedding supplied. The algorithm reports infeasibility or
returns a feasible arc set of cost at most $(15/2+\varepsilon)\mathrm{OPT}$
in time polynomial in the binary input length. The algorithm and the
polynomial may depend on $\varepsilon$ and, in the second case, on $d_0$.
\end{theorem}

The running-time exponent
in the second theorem can depend on both fixed parameters. For example,
taking $\varepsilon$ to be one half gives an $8$-approximation.

\paragraph{Why cycles change the proof.}
Draw the current tree in red and an optimum tree in blue. At a
vertex common to the two trees we might keep its red incoming path
or use the blue one. In a directed acyclic graph, following any such
choices backwards strictly decreases a topological ordering, so the
choices lead back to the root. In a general digraph even two valid
trees can produce a cycle by this rule. For distinct nonroot vertices $u,v$, consider the paths from
$r$ through $u$ to $v$ and from $r$ through $v$ to $u$. Keeping the
last arc of each leaves both vertices without a path from the root.

Our general algorithm separates two tasks that coincide for many
undirected problems. It first constructs a connected drawing using
paths that can start at several specified vertices. It then pays to
reach those starting points. The first task exploits the fact that
every feasible solution reaches every terminal. For the second
we use tentative probabilities that a tree within our budget
meets specified sets of vertices. A fixed positive lower bound
for each starting point suffices to bound the cost of reaching
all of them deterministically.

The general algorithm starts with any solution and tries to
improve it at a proposed budget. Each successful step bounds the
new cost by nine tenths of the old cost plus a constant times
the budget. Once the old cost is high enough this is a strict
improvement. We can repeat the step without paying for a
sequence of separators. Section~\ref{sec:approach} explains how
we obtain the decrease and why the acyclic case permits a
different way of changing the tree.

There is also a direct consequence for other surfaces. If an embedding
of Euler genus $g$ is supplied, cutting along a small number of paths
from the root adds at most $2g$ to the factor in
Theorem~\ref{thm:constant10}
(Corollary~\ref{cor:genus}).
\section{Related work}\label{sec:literature}

\paragraph{Planar directed Steiner tree.}
One way to exploit a drawing is to seek a noncrossing fractional
solution. Demaine, Hajiaghayi, and Klein~\cite[Theorem~6]{DHK}
gave a factor-six rounding result for a specified noncrossing flow,
with the directions reversed relative to our convention.
The hypothesis concerns the flow itself. A crossing at a graph
vertex is possible even in a plane graph, and computing the required
flow is a separate question. Our use of noncrossing is local.
Individual branches of a tree in a disk have ordered sets of leaves.
Paths bought on behalf of different trees are free to meet.

Call the vertices other than the root and the terminals Steiner
vertices. For quasi-bipartite instances, where no two Steiner
vertices are adjacent, Friggstad and Mousavi~\cite[Theorems~1 and~3]{FMQ}
proved a constant bound for each excluded minor and a factor of
$20$ in the plane. Their primal-dual method also bounds the
integrality gap of the cut relaxation. The planar algorithm
of the same authors for arbitrary instances~\cite{FM} instead
uses separators consisting of a constant number of shortest
paths from the root. After purchasing the paths, it can recurse
in disjoint remaining components. Its cost analysis uses a
reduction in the number of terminals at each separation.
Their logarithmic guarantee also covers vertex costs. We compare
the results for arc costs. Splitting a vertex into an entering
and a leaving copy joined by a paid arc can destroy planarity,
as they point out after their Theorem~1.
Chekuri, Jain, Kulkarni, Zheng, and Zhu~\cite{CJKZZ} proved
an $O(\log^2 k)$ upper bound on the integrality gap of the
standard cut relaxation in planar digraphs and developed
algorithms for more general requirements. Our approximation
guarantees compare with integral solutions. The proof uses
information about how a single tree meets several intervals.
It does not imply a constant bound for that cut relaxation.

For directed Steiner forest the demands may have different
sources. For $p$ ordered pairs in a planar digraph,
Chekuri and Jain~\cite{CJ} give an $O(\log^6 p)$ approximation. The common root here is used both in
pruning the tree and in deciding which components need a path
entering them.

\paragraph{Group requirements and bootstrapping.}
Demaine, Hajiaghayi, and Klein~\cite{DHK} studied the planar
group Steiner problem in which each group lies on the boundary
of its own face. Bateni, Demaine, Hajiaghayi, and Marx~\cite{BDHM}
gave a polynomial-time approximation scheme for this undirected
problem. Their spanner construction uses an existing approximate
solution to find a better one. We borrow this principle.
A solution in our setting supplies a geometric order even when
it is far too expensive to retain. Using its edges for travel,
however, has a cost, and an undirected contraction can grant
access in the wrong direction. This is why we distinguish the
edges along which we cut from the arcs we purchase.

\paragraph{The role of planarity.}
Acyclicity by itself still permits the usual set cover construction.
Give the root one outgoing arc per set and charge that arc
the cost of its set.
Add a zero-cost arc from each set to each element it contains and
make the elements terminals. The chosen root arcs are exactly a
cover, after deleting redundant arcs. The incidence graph of this
construction need not be planar. More generally, Grandoni,
Laekhanukit, and Li~\cite[Theorems~1.1 and~1.2]{GLL} gave a
randomized $O(\log^2 k/\log\log k)$-approximation in
quasi-polynomial time for unrestricted directed Steiner tree
and a matching conditional lower bound in that time regime.
Their lower bound assumes the Projection Game Conjecture
and the existence of a problem in NP and a constant $\gamma$
strictly between zero and one such that on inputs of length
$n$ the problem admits no zero-error randomized algorithm
of expected time $2^{n^\gamma}$.
In our acyclic result, planarity controls both how often an
optimal branch is paid for and which local modifications can be
searched in polynomial time.
\section{Our Approach and Techniques}\label{sec:approach}

\subsection{An unknown tree seen from a known one}

An \emph{out-tree} is a rooted tree, not necessarily spanning, with every arc
directed away from its root. Distinct tree arcs have distinct targets.
A single root with no arcs is allowed. The \emph{leaves} are the nonroot
vertices of out-degree zero. The tree is \emph{pruned} with respect to
a required set if all its leaves lie in that set.
We may prune any feasible solution to a feasible out-tree rooted at $r$ by
retaining the discovery arcs of a search from the root, spanning exactly
the vertices reachable in the solution, and repeatedly deleting nonterminal
leaves until every leaf is a terminal. Nonnegative costs ensure that neither
operation increases the cost. This takes deterministic polynomial time
and uses only arcs of the solution. In particular, pruning an optimum
gives a pruned feasible out-tree of cost $\mathrm{OPT}$.
Fix a current pruned out-tree $F$ of cost $W$. It will
be useful to think of a second, unknown, pruned out-tree $O$ of cost at
most a proposed budget $B$. Both trees reach all terminals. Only
$F$ is given to the algorithm.

Cut the sphere along $F$. A common vertex of the two trees can
occur several times around the resulting disk. Separate all the
incidences so that an arc leaving $F$ has its own source on the
circle, and an arc entering $F$ has its own sink. Stop each branch
of $O$ on its next visit to $F$. The part following one departure
is now an out-tree in the disk. Its branches can share a long initial
path. Counting all its root-to-leaf paths separately could charge
that path once per terminal.

Instead, for two disjoint boundary intervals, count each tree once
if its source is in the first interval and it has a leaf in the
second. This statistic is inexpensive to compute on a proposed
tree. List the selected leaves in the order starting at the
source, with an extra symbol before the first leaf. Just the first selected
leaf in the target interval has its predecessor outside that interval.
Thus a dynamic program that combines two consecutive leaf lists
need only inspect their join. We can optimize arbitrary linear
combinations of the statistics even when the best tree is unknown.
This observation is common to both results.

The algorithms differ in what they ask of the statistics. In general
digraphs the routing step connects every disjoint pair of intervals whose
count in a fractional solution reaches a threshold. In the acyclic case we
need to route \emph{particular} sets of sinks, with a bound on their
average cost. In both applications we convert a tree into values
on faces of the disk. Each of its root-to-leaf paths separates two
arcs of the boundary. Across a directed arc the corresponding
indicators can change in only one direction. An order-preserving
rounding therefore gives paths by flow conservation around the
vertices. The cost estimates are different because the two statements
ask for different simultaneous guarantees.

\subsection{Connecting the drawing before reaching it}

We outline the general algorithm. For now use nonnegative integer costs
and a positive integer budget of polynomial magnitude. Write $W_{\rm new}$ for the cost returned on success. Our guarantee is
\begin{equation}\label{eq:replace-c3}
              W_{\rm new}\le \frac{9W+8490B}{10}.
\end{equation}
The coefficient of $W$ comes from averaging the two cost bounds
in Section~\ref{sec:scaling10}, whose savings together cover at
least one fifth of the current cost. The coefficient of $B$
rounds up the average charge for new arcs from $848.8$ to $849$. The algorithm can also
conclude that no tree of cost at most $B$ exists. As long as
$W$ exceeds $8490B$, a successful replacement decreases the integer
cost.
We can therefore keep replacing the tree at a fixed budget.
The proof of Theorem~\ref{thm:constant10} uses the difference between
$8490$ and $8500$ to round the original costs.

Once we buy an arc, we may use it at zero further cost. At
intermediate stages we work with drawings whose vertices can
all be reached from a specified set of origins. These origins
belong to the drawing, and the paths must stay in it. Connectivity
of a drawing without further qualification always refers to the
underlying undirected graph. For example, deleting arcs from $F$
leaves a forest reachable from the tops of the remaining
subtrees. The root need no longer reach these tops. To pay for
reaching them we use intervals of tree vertices along a branch
of $F$ directed away from the root. If we have already bought
all the arcs of such an interval, a single visit to the interval
suffices to reach its last vertex.
We can use that vertex as an origin.

How can the algorithm know whether $O$ visits an interval? We ask
for tentative hit probabilities, including probability one at each
terminal. We call such tentative data a query. It need not come
from a distribution of feasible trees.
Whenever the algorithm relies on such a probability and fails, it
returns a linear inequality that holds for every tree $O$ of cost
at most $B$ and fails at the query. A convex search then finds a successful
query or rules out every such tree. There are three successive choices
of information. First we ask about ordered boundary intervals on $F$.
After buying paths for sufficiently large counts, we ask what can be
reached using $O$ together with these paths. Finally we change the
tree along which we cut and ask about intervals in this new order.
At each stage a single choice for each actual $O$ must work against
all the later tests. This is essential when averaging the failed tests.

\paragraph{Two different probability thresholds.}
Fix a small positive constant $b$. For each origin the query
must give probability at least $b$ to an event that guarantees
reachability from the root, usually a hit on an interval whose
arcs we have already bought. For the first construction each component also
contains a terminal or the root. Consider the cost of joining two
components by a directed path, allowing either direction. A shortest
such path need not start at an origin. Its starting point is already
reachable from an origin, so the path preserves this property. This permits a greedy
algorithm that raises a common cost threshold and buys connections
as they become affordable.

The analysis compares these paths to the branches of $O$ that enter
the components. Each nonroot component has a terminal and therefore
requires an entrance with mass one. A single branch of $O$ might be
asked to pay for many entrances. To control this, triangulate the
regions between the components and the old tree. We project the
routes of $O$ into the triangles. Crossing a retained diagonal
requires either a hit of small probability or a connection between
boundary intervals whose count is small. We also remove a retained
edge when a projected route visits an uncolored vertex on the
path attaching one of its ends to a component. Such a visit gives
a hit of small probability. Initially a triangle gives access to at
most three components. Each deletion that merges two faces adds
at most one component to the bound on the merged face.
Euler's formula bounds how many tests we need. The total error is
a fraction of the number of required entrances. An entrance of mass
one can absorb these errors even though some of the individual tests
have mass nearly $b$.

\paragraph{Changing the tree along which we cut.}
Now take a spanning tree of the connected drawing. Every vertex on
this tree is reachable from some origin. A tree $O$ reaching the origin
can follow the purchased path at no further cost, so we have a lower bound of
$b$ for each vertex. Cutting here eliminates the need to project
across missing parts of the old tree. We can afford to work with
this smaller lower bound.

Maintain the strongly connected components of the purchased arcs.
A component with no incoming purchased arc and without the root
needs an entrance. We can pay for paths that merge such components
as in the first step. The new difficulty is a cheap path that enters
a component from a vertex that only this component can currently
supply. Buying it enlarges the component without reducing the number
of entrances still needed. We keep credit for ordered pairs of vertices
and prune purchases in reverse order. In the analysis, a short branch
of the tree $O$ can become relevant, cease to be relevant, and
become relevant again. A separate rule for returning to a former
component lets the \emph{same pair} pay throughout all these periods.
This bounds the total cost without a factor for the number of changes.

\paragraph{Where to remove arcs.}
An out-tree can have many branches or it can spend most of its cost
on long paths without branching. We partition $F$ so that each unit
of cost is accounted for by one of two estimates. In the first
estimate we color parts of $F$ so that omitting one color leaves
each new origin a path to a terminal. In the second we look for an
entrance into the interior of an expensive path. Such an entrance
creates an undirected cycle, allowing us to omit one of two costly
segments while retaining a connected drawing. We must prevent
an entrance from depending on another omitted segment. We do this
by forbidding a small number of possible starting regions and
then taking an independent set. The first cost bound subtracts one fifth of the cost assigned
to selected parts. The second subtracts two fifths of a score
covering at least half of the remaining cost. Both bounds also
add multiples of the budget. Averaging the bounds gives the tenth
in~\eqref{eq:replace-c3}. We implement just the construction with
the better guarantee.

\subsection{A different exchange when the predecessors can be ordered}

Suppose first that the graph is acyclic. Split the red and blue
trees at their common vertices, using a separate piece for each
outgoing arc. Call the common vertices where a piece ends its
exits. Delete any family of red pieces and switch to the incoming
blue path at each of their exits. Every
predecessor in the resulting collection comes strictly earlier
in a topological ordering. We can therefore change many predecessors
at once. The remaining problem is to find such an exchange and to
bound the cost of sharing its blue paths.

Two steps give the smaller constant in Theorem~\ref{thm:dagintro}.
First, shrink each piece to a star, keeping the common vertices
distinct. A blue star that we need lies two edges away from a
deleted red star. We group red stars within bounded distance of
chosen centers so that the expected number of groups using any
one blue star is at most one plus a prescribed slack. The key is to bound the expected
\emph{number} of groups meeting a small ball. Merely bounding the
probability that the ball is split would leave open how many times
we pay in that event. Contract both the retained red edges and the red edges internal
to discarded vertex sets. Each exchange then fits in a part of
the plane graph of bounded radius. A dynamic program
can search for its combinatorial description.

Second, we have to realize that description in the input graph.
We optimize a distribution on descriptions of exchanges together
with a measure of mass at most one on trees from each individual
source of the disk. For each source and interval we require
the probability that an exchange requests a sink in the interval
to be at most the mass of trees hitting it. For each source
we construct one path to each sink of positive mass, usable for all the
exchanges. We do this by rounding the values on faces to positions
in the boundary order. The cost of an arc is charged to an interval
containing every sink whose path uses it. The probability of
buying that arc for this source is therefore at most the mass
of trees meeting the interval. Taking the median of three
random choices gives an expected charge of at most $15/2$ times
the fractional cost. Conditional expectations make this step
deterministic. The optimization maximizes the expected red
saving minus $15/2$ times the fractional cost. At least one
exchange in the distribution improves the current tree by at
least this objective value. The grouping and the stopping criterion consume
only the prescribed additive slack in the approximation factor.

When strongly connected components have bounded weak diameter,
join the start of each piece to its exits by arcs on the common
vertices. We change predecessors together within each strongly
connected component of this auxiliary digraph. A cycle of predecessors would then have
to use just one of the two original trees, which is impossible.
This increases the distance needed in the grouping step by a
bounded amount and preserves its cost estimate.
\paragraph{Reading the proofs.}
The common starting point is Lemma~\ref{lem:derivation} in
Section~\ref{sec:model}. For the acyclic result one can go from
there directly to Section~\ref{dag:section}. For the general
result, Algorithm~\ref{alg:replace} specifies the three searches.
The first two begin on the current tree in Section~\ref{sec:reverse7}.
Sections~\ref{sec:guard10-projected} and~\ref{sec:radial9-links}
give two different ways to build the connected drawing.
Each calls the same last search, Theorem~\ref{lem:supplied9}.
We prove this theorem first so that both constructions can use
it as a black box. Section~\ref{sec:constant10-pack} combines the
two bounds and returns to the original costs.

\section{Encoding a tree by interval statistics}
\label{sec:model}
\paragraph{Setup.}
Find a planar embedding if necessary, regard it as a drawing
on the sphere, and use separate arcs in parallel corridors
for parallel or antiparallel arcs. Delete loops. Feasibility
and zero cost can be tested by reachability. The respective conditions
are that every terminal be reachable from $r$ using all arcs or using
only zero-cost arcs. Throughout the proofs make
each terminal a \emph{private leaf} (a nonroot vertex of in-degree one
and out-degree zero). For each original terminal, including $r$ if
$r\in T$, add a distinct fresh vertex and an arc of cost zero
from the terminal to that vertex. Designate just the new vertices as
terminals. Adding or removing the new arcs preserves feasibility in
the respective direction and preserves cost. Thus the reduction preserves
planarity, feasibility and optimum cost. One may take a search out-tree
in any feasible solution and prune all unnecessary leaves without
increasing cost. In particular the leaves of every pruned feasible
out-tree now coincide with the terminals.
In the general algorithm, on a feasible instance discard vertices
unreachable from the root together with their incident arcs,
also after restricting the graph. For the weak diameter bound in
Section~\ref{dag:section}, retain the entire original drawing when
measuring unweighted undirected distances. Write $T^+$ for $T$ together with $r$.
For an arc set or subgraph $X$, let $c(X)$ be the sum of its arc costs.
Call an out-tree \emph{pruned} when all its leaves are required
vertices. Unless a different target set is specified, the required
vertices are the terminals. A root-only tree has no leaves and is pruned.
For a rational budget $B$, let $O$ be any pruned feasible
out-tree of cost at most $B$. We fix one for the analysis whenever
one exists. The replacement procedure for general digraphs receives only the
budget and the current tree in addition to the instance. In
Section~\ref{dag:section} even the budget is used only in the proof.

\paragraph{Cutting the drawing.}
Let $L$ be a finite simple undirected tree containing $r$, possibly
just $r$ and possibly using vertices and edges outside $G$. Fix a
noncrossing polygonal drawing of $G$ and $L$ in the plane, viewed on
the sphere, with clockwise rotations extending those of $G$. The two
drawings meet only at common vertices. We will cut the
drawing along $L$. Its edges specify the cut and give no right
to travel. When an edge of $L$ follows an arc of the graph,
keep a single separate traversable copy of that arc in an adjacent
narrow corridor. The two sides form a two-edge face whose closure
meets the drawing only in that arc, the cut edge and their endpoints. Remove a small open regular neighborhood of
$L$. The remaining region is a closed disk. Its interior vertices are exactly the
vertices of $G$ outside $L$, including isolated ones. Each incidence of
an actual arc with $L$ gets its own degree-one boundary vertex,
a source of in- and out-degrees $(0,1)$ for an outgoing arc and
a sink of degrees $(1,0)$ for an incoming arc. Thus an arc with
both endpoints on $L$ has two distinct boundary vertices, and a
vertex of $L$ with no actual incidences contributes none.
We call the corresponding vertex of $L$ its original vertex.
Different boundary vertices can have the same original vertex.
Inside the neighborhood the incidences
can be restored as disjoint radial stubs at each original
vertex. Assign the full cost of an arc to its copy in the
disk. Read the boundary clockwise around $L$, equivalently
counterclockwise around the disk, by splicing the clockwise rotations
along the tree edges and retaining the actual arc incidences.
The open boundary interval from a vertex to its cyclic successor
will be called a sector. There is one wraparound sector for a single
vertex and none for an empty boundary list. We can cut the circular
order at a chosen root corner, immediately clockwise of an incident
half-edge at $r$, or the full angle if $r$ is isolated. For a nonempty
list start with the first boundary vertex after that corner. Its
preceding sector contains the corner. These boundary operations
require just the orders of incident edges.

A face in the disk means a connected component of the open disk after
removing the drawing, equivalently a complementary region of the
combined drawing on the sphere. Include isolated vertices in the
drawing and count a region shared by several components only once.
An edgeless drawing has one face. The right and left faces of a
directed arc may coincide. A sector borders the face immediately
to the right of its starting half-edge as it enters the disk. A root
corner belongs to the face occupying that angle, the unique enclosing
face if $r$ is isolated. An interior vertex is incident to a face
if it is in its closure, and a boundary vertex is incident to the
faces on either side of its unique arc.
A directed walk or path in the disk uses only actual arcs and
cannot switch between copies of the same original vertex. Neither
a directed walk nor a simple undirected path can use a boundary
vertex internally. Only after the disk is glued back do all such
boundary vertices represent one vertex. We use this convention also for
vertices of degree two and for repeated occurrences on a face.

\subsection{What must be encoded}

For the first cut take $L$ to be the current out-tree $F$.
An interval $Q$ in $F$ is empty or the vertex set of a simple path
directed away from $r$, including a path of length zero. We use hits of such intervals,
or of singletons $\{v\}$ anywhere in the graph. For a set $U\subseteq V$ the hit of $Q$ is one if $U$ meets $Q$
and zero otherwise.
At queries we use averages $q$ of such hits for sets
containing $r$ and all terminals, taking finite convex combinations
with nonnegative weights summing to one. Write $q(Q)$ for the resulting
hit value of $Q$. Thus the values are
in $[0,1]$, monotone for nested intervals, subadditive for
consecutive intervals, and one at the root and terminals.
Consecutive intervals here are disjoint intervals whose union is
an interval in $F$. The empty interval has hit value zero.

Consider any out-tree with root and all leaves on $L$. This
argument applies on any sphere-embedded instance, even with loops,
unreachable vertices or terminals that are not private leaves.
The out-tree need not be feasible or contain any arcs, and its
root may be any $r_0\in V(L)\cap V$. Split
the tree at each visit to $L$ and separate departures by their
first arcs. The result is an arc-disjoint collection of out-trees
in the disk. Each starts at a distinct boundary source and ends
its branches on first returning to $L$. Each piece has just one
departure arc, all internal vertices strictly inside the disk and
a nonempty set of boundary sinks as leaves. Every arc with both
endpoints on $L$, including any corridor copy, forms a piece by
itself. Every arc belongs to the piece starting at the last
departure on its root path. In particular we can
split $O$ in this way for the cut along $F$.
See Figure~\ref{fig:disk} for the distinction between the
number of trees and the number of paths.

Let $z$ be a finitely supported nonnegative rational measure on
disk out-trees $Y$ rooted at a boundary source $s(Y)$ and having
a nonempty set $T(Y)$ of boundary sinks as their leaves. Thus each
has at least one arc and all its internal vertices are interior. Write $z_Y$ for the mass of $Y$.
Write $c(Y)$ for the sum of the cut-disk arc costs in $Y$,
using the specified working costs when applicable. For each ordered
pair of disjoint cyclic intervals $I,J$ of boundary vertices define
the weighted cost and the mass of connections by
\[
 \begin{split}
 C(z)&=\sum_Y z_Y c(Y),\\
 m_z(I,J)&=\sum_{Y:\ s(Y)\in I,\ T(Y)\cap J\ne\varnothing} z_Y
 \end{split}
\]
where the first sum charges each tree once per unit of weight
and the second sums the masses of trees rooted in $I$ that
reach $J$. Nonempty intersection means that at least one selected
leaf belongs to $J$. Several such leaves still give just one hit. Either interval
can include both sources and sinks. We allow singletons and empty
intervals, and the full circle paired with the empty interval.
An empty argument gives count zero. Give unit mass to each tree obtained
by splitting $O$, call this measure $z_O$, and denote its interval
counts by $m_O$. Its support is exactly the set of pieces, empty
if $O$ has no arcs. The same formula counts each qualifying piece
once even for arbitrary boundary subsets $I,J$. The total mass
equals the number of departure sources, at most the number of
boundary sources. For nonnegative rational working costs $w_e$
and rational budget $B$ with $\sum_{e\in O}w_e\le B$, the partition
of the arcs gives
\[
 \sum_{Y\in\mathrm{supp}(z_O)}\sum_{e\in Y}w_e
   =\sum_{e\in O}w_e\le B,\qquad
 \sum_{Y\in\mathrm{supp}(z_O)}c(Y)=c(O)
\]
where the second equality uses the original costs. In particular,
if $L$ contains the vertices of any feasible solution $F$, including
$r$, it contains all terminals. Every pruned out-tree $O'$ rooted
at $r$ of original cost at most a rational budget $B'$ therefore
splits with the same mass bound and cost $c(O')\le B'$.
This reasoning works for any later cut along a tree containing
the root and all leaves of the out-tree being split, provided
the out-tree has working cost at most $B$.

In Figure~\ref{fig:disk} the single source on the left is $s$.
On the right the two paths have sources $s_1,s_2$ and
respective sinks $t_1,t_2$. Their intersection will be useful
in Corollary~\ref{thm:disk-ranges}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,scale=.93]
 \begin{scope}
 \draw[deep] (0,0) circle (1.72);
 \coordinate(S) at (180:1.72);
 \coordinate(A) at (120:1.72);
 \coordinate(B) at (49:1.72);
 \coordinate(C) at (-25:1.72);
 \coordinate(D) at (-117:1.72);
 \draw[arc,bluetree] (S)--(-.58,.03);
 \draw[arc,bluetree] (-.58,.03)--(-.12,.81);
 \draw[arc,bluetree] (-.12,.81)--(A);
 \draw[arc,bluetree] (-.12,.81)--(B);
 \draw[arc,bluetree] (-.58,.03)--(C);
 \draw[arc,bluetree] (-.58,.03)--(D);
 \draw[sea,very thick] (141:1.72) arc (141:27:1.72);
 \node[dot,label=left:$s$] at (S){};
 \node[dot,label=above left:$1$] at (A){};
 \node[dot,label=above right:$2$] at (B){};
 \node[dot,label=right:$3$] at (C){};
 \node[dot,label=below left:$4$] at (D){};
 \node[sea] at (0,2.02) {$J$};
 \node at (0,-2.53) {(a) One tree, one hit on $J$};
 \end{scope}
 \begin{scope}[xshift=6.3cm]
 \draw[deep] (0,0) circle (1.72);
 \coordinate(X) at (155:1.72);
 \coordinate(Y) at (79:1.72);
 \coordinate(Z) at (-6:1.72);
 \coordinate(VV) at (-98:1.72);
 \draw[very thick,redtree] (105:1.72) arc(105:52:1.72);
 \draw[very thick,sea] (20:1.72) arc(20:-35:1.72);
 \draw[arc,bluetree,name path=first] (X)--(Z);
 \draw[arc,bluetree,name path=second] (Y)--(VV);
 \path[name intersections={of=first and second,by=meeting}];\fill[deep] (meeting) circle (1.65pt);
 \node[dot,label=left:$s_1$] at (X){};
 \node[dot,label=above:$s_2$] at (Y){};
 \node[dot,label=right:$t_1$] at (Z){};
 \node[dot,label=below:$t_2$] at (VV){};
 \node[redtree] at (53:2.02) {$I$};
 \node[sea] at (-32:2.04) {$J$};
 \node at (0,-2.53) {(b) Switching at a common vertex};
 \end{scope}
\end{tikzpicture}
\caption{Two consequences of boundary order. On the left the paths
to sinks 1 and 2 share an initial segment. Their tree contributes
once to the count for the indicated interval. On the right the
endpoints occur in the order $s_1,s_2,t_1,t_2$, so the pairs
of endpoints interlace.
Following the second path up to a meeting and the first thereafter
connects the red interval to the green one.}
\label{fig:disk}
\end{figure}

\needspace{7\baselineskip}
\begin{lemma}\label{lem:derivation}
Disk out-trees have descriptions by polynomially many
types of rules, for any sphere-embedded finite multidigraph and cut
tree containing the root, with no further instance assumptions.
The rule family is independent of costs. Its size is bounded by
universal polynomials both in $|V|+|E|$ and in the number of
cut-disk vertices. Reports and arc charges are additive over the
rules, hence linear in their multiplicities. For any nonnegative
rational arc costs, each disk out-tree $Y$ has a description with
the same source and leaf set and arc charge at most $c(Y)$. Its report
for each ordered pair of disjoint cyclic intervals $I,J$ is exactly
$\mathbf 1[s(Y)\in I,\ T(Y)\cap J\ne\varnothing]$.
Conversely each complete description gives a disk out-tree with the
same source and leaf set, the reported statistics and cost at
most the arc charge.
\end{lemma}
\begin{proof}
For each source $s$ cut the counterclockwise boundary order immediately
after $s$, placing $s$ last. Adjoin a single least sentinel preceding all boundary vertices.
For a disk vertex $v$ and selected boundary sinks $i\le j$ in this order,
use a state $(s,v,i,j)$ for a subtree rooted at $v$ with first
sink $i$ and last sink $j$. If the sinks coincide and $i$ is reachable
from $v$, a final rule buys a shortest simple directed path from $v$
to $i$ and has no children. For $i<j$ choose a disk vertex $w$
reachable from $v$ and two consecutive sinks $h,h'$
of the desired list. A split rule buys a shortest simple directed path from $v$ to
$w$ and produces the states
\[
                 (s,w,i,h),\quad (s,w,h',j)
                 \qquad(i\le h<h'\le j).
\]
The first list starts at $i$, so it cannot end earlier. Its
last sink must strictly precede the first sink of the second
list. That list must begin no later than its final sink $j$. Only finite paths are
allowed in the disk, including the empty path of cost zero for
coincident ends. The arc charge is the shortest-path distance under
the given nonnegative rational costs. The rule type is determined by
its labels, independently of ties among shortest paths.
A start rule chooses $s,i,j$ with $i\le j$ and produces $(s,s,i,j)$
at zero charge. We call a finite complete expansion from a start rule
ending in final rules at all leaves a \emph{derivation}. Its charge
is the sum of its rule charges. Every disk out-tree is represented
with no increase in cost. Indeed below any branch its leaf
sets are consecutive in the order of selected sinks. If two
leaves of a branch bracketed an outside leaf, their path in
the branch and the path from $s$ to the outside leaf would
join alternating boundary points with disjoint curves.
Charge for the path to the first branch only once. Split a
higher-degree branch repeatedly at the same vertex in the order
of its children, paying zero between successive splits there.
Using a shortest path for each segment can only lower its charge.
Conversely a derivation gives paths reaching
its selected sinks. Pruning their union to a search tree
preserves exactly those sinks, since private sinks cannot
be used internally, and does not increase the charged cost.

At each split report the consecutive pair $(h,h')$ and at the
start report a sentinel followed by the first sink. Each
consecutive pair, including the sentinel pair, is then
reported once. For $s\in I$ the interval $J$ is linear in
the chosen order. A hit of $J$ is counted exactly once by
a pair whose first member is strictly before $J$ and whose
second member is in $J$. Sum these contributions over
$s\in I$ to obtain the report for $(I,J)$.

Each split strictly shortens both child intervals, and
each final rule gives a distinct leaf. There is one start rule
in all, and one final rule per selected sink. Since the splits are binary,
their number is one less than the number of final rules. All rules come from the
polynomial family above, since each rule uses a bounded number
of disk vertices as labels and the disk has at most $|V|+2|E|$ vertices.
\end{proof}

\subsection{Searching over convex combinations}
\label{sec:oracle}

The general algorithm will only use working costs that are polynomially
bounded nonnegative integers, with a positive integer budget $B$
of polynomial magnitude in $S=|V|+|E|+1$. Section~\ref{sec:scaling10} ensures this by
scaling before any iteration. We describe the finite optimization
that simulates access to an unknown $O$.

We will optimize over two finite sets of vectors, each
described implicitly.
\begin{itemize}
\item For a disk with $n$ boundary vertices (one per incidence,
counting sources and sinks), take a list of at most $n$ derivations of Lemma~\ref{lem:derivation} of total
charged cost at most $B$ under the working costs. Repetitions
and shared sources are allowed. Sum their reports to obtain the rational
vector $m$ of counts for all ordered pairs of disjoint cyclic intervals. The empty list gives the zero vector.
\item For $F$, take any vertex set $U\subseteq V$ containing $r$ and all
terminals. Form the rational vector $q$ of its hits on all intervals in $F$,
including empty and singleton intervals, and all $\{v\}$ for $v\in V$.
\end{itemize}
These are independent choices. The searches use one of the two
sets at a time and retain a realizing list or set for every
vector produced.

\begin{lemma}\label{lem:opt10}
One can minimize a homogeneous rational linear function over either
set of vectors and recover the exact minimum and a realizing choice.
Negative coefficients are allowed and coefficients of duplicate keys
are summed. For each case a single deterministic multitape Turing
machine works on framed binary inputs $x$ under the following assumptions.
\begin{itemize}
\item For any sphere-embedded finite multidigraph and cut tree
containing $r$, use nonnegative integer working costs and a positive
integer budget $B$. No loop, terminal or reachability restrictions
are needed. Encode the graph, costs, budget, $V(L)\cap V$ and the
circular list of boundary vertices, each given once by arc index
and source or sink tag. The list may be empty. Each objective term
specifies a coefficient and two disjoint cyclic intervals, each empty
or given by its first and last indices. In time and space polynomial
in $|x|+B$, the machine returns the value and at most $n$ derivations
as preorder rule lists of total charge at most $B$.
\item For any finite multidigraph with $r,T$ and an out-tree $F$
rooted at $r$, encode $F$ by its arc indices. No other assumptions
on the graph or tree are needed. Keys are the empty interval, a
path $F[a,v]$ from an ancestor $a$ to $v$ (possibly $a=v$), and
singletons $\{v\}$. Identify keys naming the same subset.
In time polynomial in $|x|$ the machine returns the value and a
duplicate-free list for a realizing set $T^+\subseteq U\subseteq V$.
\end{itemize}
In each case a faithful encoding of polynomial length in the binary
sizes of the graph, numerical data and aggregated objective coefficients
is obtained by listing each key once.
\end{lemma}
\begin{proof}
For a linear function of the hits, use tree dynamic programming.
At a vertex remember its nearest selected strict ancestor,
or the absence of one. The choice whether to select this
vertex now settles all intervals ending here. Add their fees
and the optimum child costs with the updated state.
Singleton decisions outside $F$ are independent.
For the disk choices give each rule the linear cost of
its reports. Minimize the sum of these costs over derivations
at each state, with an extra index for the exact integer
arc charge in $[0,B]$. At a split try all divisions of the
remaining charge between its children. Combine the start
tables for the slots of the list by the same rule, allowing
a blank slot of charge and cost zero. Each index set has
polynomial size, and every assembled vector has polynomial
length. Negative fees are allowed. The tables use polynomially
many entries and trials in the stated parameters, since intervals
have two endpoints and each derivation has at most $2n$ rules.
Fees may use the product of the input denominators, so their sums
have polynomial bit length. Recording minimizing choices recovers
the required lists.
\end{proof}

Queries are convex combinations of vectors. They
come with the list of vectors and their weights. In particular
the disk measure and all its statistics are available, by
taking a weighted sum over the lists. A query need not be
a mixture of feasible solutions. The algorithm uses the
query to choose its objects, fixes them, and then proves
inequalities for every such $O$. A \emph{test} is a linear expression in the coordinates of
a vector. We evaluate it at a query by linearity.
When a test is positive on the vectors of a fixed $O$, its value
at the query may still be smaller. For instance, a sum of hit indicators may
bound the indicator of a union for each such $O$.

\begin{lemma}[Search using linear optimization]\label{lem:regret10}
Let $K$ be the rational convex hull of either set of vectors under
the respective assumptions of Lemma~\ref{lem:opt10}. At each query
$x\in K$ either a purchase succeeds or we get a rational affine
function $g(v)=a\cdot v+b$ with $g(x)\ge1$. Let the integers $H,L_{\rm bit}\ge0$
bound $\|a\|_2$ and the bit length of each coefficient (including $b$),
respectively. For reduced $p/q$ with $q>0$ use length
$2\operatorname{bitlen}(|p|)+\operatorname{bitlen}(q)+3$, counting zero
as having no magnitude bits.

A uniform deterministic controller works against any adaptive sequence
of such replies. In at least one and at most $p_{\rm rounds}(S+H)$ rounds
it returns the first successful query and purchase or the nonempty
chronological list of failures, with repetitions, whose arithmetic mean
is at least $1/2$ throughout $K$ and its real convex hull.
Here and below the polynomials are universal. Write $G_{\rm len}$ for
the binary graph description length. Encode indices, labels and rationals
in binary and $H$, working costs $w_e$ and $B$ in unary.
\begin{itemize}
\item The input has an encoding of length at most
$p_{\rm enc}(G_{\rm len}+H+1+\sum_e w_e+B)$, omitting the costs and
budget in the hit case. With compact indices a duplicate-free sparse
or dense reply function takes at most $p_{\rm enc}(S+L_{\rm bit})$ bits
in the disk case and $p_{\rm enc}(G_{\rm len}+L_{\rm bit})$ in the hit case.
\item Each query gives an explicit rational mixture with realizing
choices. Its length in terms and the bit length of each weight are at
most $p_{\rm query}(S+H)$. Its total encoded length is at most
$p_{\rm query}(G_{\rm len}+H)$ and the controller state between rounds
uses at most $p_{\rm query}(G_{\rm len}+H+L_{\rm bit})$ bits.
\end{itemize}
In particular the round and query bounds are independent of the
working costs, budget and coefficient bit lengths. With any deterministic
polynomial-time routine answering these bounded queries, the entire
algorithm runs in polynomial time in the encoded input and auxiliary
context lengths.
\end{lemma}
\begin{proof}
Replace $H$ by $\max\{1,H\}$ in the proof. Take a positive integer
diameter bound $R$ polynomial in $S$. There are polynomially many
coordinates, each between zero and $n$ in the disk case and between
zero and one in the hit case. The compact encodings of
Lemma~\ref{lem:opt10} give the asserted input and reply lengths.
Use step size $\eta$ of $1/(8H^2)$ and start at any vector of the finite set.
At a failed query $x$ with slope $a$ let $y$ be $x-\eta a$.
We would like to project $y$ back onto $K$. For our purposes it
suffices to find a point $p$ in $K$ such that for every $v$ in $K$
\[
               (p-y)\cdot(p-v)\le \eta/8.
\]
This test limits the error in the projection. Start $p$ at $x$
and check it by minimizing the linear function of $v$ with
coefficient vector $p-y$ by Lemma~\ref{lem:opt10}. On finding a violating vector $v$,
take a fraction $\lambda$ of the step from $p$ to $v$, using
$\eta/(8R^2)$ for this fraction. The decrease in squared
distance to $y$ is at least
\[
            2\lambda\eta/8-\lambda^2 R^2=\eta^2/(64R^2).
\]
The linear term uses the violation and the quadratic term uses
the diameter bound. The equality substitutes the step length.
The initial squared distance is at most $\eta^2H^2$ by the
slope bound, so each projection needs at most $64R^2H^2$
updates and one more minimization for the stopping test. The iterates are explicit mixtures.

Use $p$ as the next query. For each fixed $v\in K$,
\begin{align*}
 \|p-v\|^2 &\le \|y-v\|^2+\eta/4\\
   &\le \|x-v\|^2-2\eta(1-g(v))+\eta^2 H^2+\eta/4.
\end{align*}
The first line uses the stopping test and drops
$-\|p-y\|^2$. The second uses $a\cdot(x-v)=g(x)-g(v)$
by affinity, together with the unit margin at $x$ and the norm
bound on $a$.
Take $N$ to be the ceiling of $8R^2/\eta$.
After $N$ failures the average of the values at $v$ is at least
\[
        1-\frac{\eta^2 H^2+\eta/4}{2\eta}
         -\frac{R^2}{2N\eta}\ \ge\ 1/2 .
\]
Summing the squared distances telescopes, leaving at most $R^2$
for the initial distance squared. The inequality follows since
the two losses are respectively $3/16$ and at most $1/16$, by
the choices of the step size and the number of rounds.
All mixture updates use the same rational $\lambda$,
so the weights have polynomial bit length. In detail, put
$D=64R^2H^2$. Then $N=D$ and $\lambda=1/D$ by substitution.
Starting from one vector, after $t$ updates the mixture has at most
$1+t$ terms, with common denominator $D^t$. This follows by retaining
a fraction $(D-1)/D$ and inserting one term of weight $1/D$ at each
update. The same denominator works for coordinates and induced disk
masses since individual reports and multiplicities are integral.
Here $t\le D^2$ over the whole search. These bounds give the claimed
query sizes. The controller need retain only the queries, replies
and indices between calls, using the input and temporary optimization
tables separately. Optimization takes polynomial time by
Lemma~\ref{lem:opt10}. The proof for each $v$ uses only the observed
replies and extends to the real convex hull by affinity. Finally, the
bound on the queries does not use $L_{\rm bit}$, so a polynomial-time
answering routine itself supplies a polynomial bound on that length.
\end{proof}

\paragraph{Using several searches.}
In the initial search each $O$ has a witness vector
among the allowed choices. Every failure function is nonpositive
at all these witnesses, so exhausting the rounds proves
that no such $O$ exists. We say we \emph{separate} a
query when we supply such a function, scaling a violation
to margin one if needed.

Suppose that the current search uses finitely many coordinates $x$, including
those fixed by all earlier calls. At a fixed query $\bar x$ it
invokes a new search over the rational convex hull $K_y$ in finitely
many coordinates $y$. At failure number $j$ the new search gets a
rational affine function in the joint coordinates.
Write it as $u_j(x)+v_j(y)$. Its value at the tested pair with
first coordinate $\bar x$ and second coordinate $\bar y_j\in K_y$
is at least one. For each tree
$O$ with earlier witness $x_O$ we require a \emph{single} new vector
$y_O\in K_y$ making all these functions nonpositive at $(x_O,y_O)$.
It may depend on $\bar x$ and the new domain but must be independent
of $j$. If $N\ge1$ failures exhaust the new search,
return the affine function
below to the preceding search.
\[
      g(x)=1+\frac2N\sum_{j=1}^N\bigl(u_j(x)-u_j(\bar x)\bigr).
\]
Split the constant term arbitrarily between $u_j$ and $v_j$,
grouping the remaining terms by coordinates. The subtraction centers
each term at the old query and cancels the chosen constant. The factor
two converts the half-unit average margin to one. The sum starts
at one to include the first failed query. In particular
the returned function equals one at $\bar x$. For every witness, subtracting the
exhaustion bound of Lemma~\ref{lem:regret10} at $y_O$ cancels all
the $v_j(y_O)$ terms and gives
\[
 \frac1N\sum_j\bigl(u_j(x_O)-u_j(\bar x)\bigr)
 =\frac1N\sum_j\bigl(u_j(x_O)+v_j(y_O)\bigr)
 -\frac1N\sum_j\bigl(u_j(\bar x)+v_j(y_O)\bigr)
 \le 0-\frac12 .
\]
Thus $g(x_O)\le0$ and local failure separates the preceding query.
A direct separating test with violation at least $\delta>0$ can be
scaled by $1/\delta$ for rational $\delta$, or by any positive rational
factor giving margin at least one. Its slope norm scales by the same factor.

If $a_j$ is the slope of $u_j$, the returned slope is
$a_g=(2/N)\sum_j a_j$, independent of $\bar x$ for fixed rows.
By the triangle inequality, $\|a_g\|\le (2/N)\sum_j\|a_j\|
\le 2\max_j\|a_j\|$ in each of the $\ell_1,\ell_2,\ell_\infty$ norms.
For each entry use the product of the $N$ denominators and then
multiply by $2/N$. Its bit length is polynomial in $N$ and the
maximum slope bit length alone. For the constant $1-a_g\cdot\bar x$
and total description size we also use the dimension and the bit
lengths of $\bar x$.

There are at most three levels including the initial one, hence at
most one further level in any call with enclosing coordinates.
Use Lemma~\ref{lem:regret10} at each level, allowing the responses
to depend on the history. Zeroing any subset of working costs preserves
their integer bounds and leaves the positive budget unchanged. With
compact indices both domains have polynomially many coordinates in
$S$ and polynomial bounds in $S$ on choice and vector lengths, norms
and diameters. The compact binary disk description (before conversion to
unary for the controller) also needs the costs and budget, using
$O(S\log(M+2))$ additional bits if bounded by $M$.
For a joint Euclidean slope bound $H_0$ on direct failures, after
$i\le2$ transfers the bound is $2^i H_0\le4H_0$. Thus given a polynomial
bound on $H_0$ in $S$ independent of query precision, the diameter and
slope parameters can be chosen using this bound and $S$ alone.
For any fixed polynomial bounds on valid $R,H,H_0$, the round,
projection and optimization counts, the number of nested calls and
the query sizes are polynomial in $S$ with no further dependence on
the cost bound, failure bit lengths or enclosing query precision,
by the common denominators in Lemma~\ref{lem:regret10}.
If enclosing coordinate counts and query lengths are polynomial in
$S$ and direct coefficient lengths are polynomial in $S$ plus the
active query sizes, the preceding sum bounds give polynomial lengths for all
transferred rows, projection targets and linear objectives as well.
In particular no projection of a full system of constraints is required.

\subsection{The replacement algorithm}\label{sec:replacement}
For the remainder of the general proof, use positive integer
budgets and nonnegative integer costs of polynomial magnitude.
A failure must be justified for every $O$ at this budget. The following algorithm specifies the nesting of the
searches. The constants and individual steps are justified below.
Purchases made for a query are provisional. On failure discard
its purchases and those of its subcalls, retaining the purchases
of the enclosing queries. Only the choices on one successful
sequence of calls contribute to the cost of the solution.
\begin{procedure}{Replacement at a proposed budget}\label{alg:replace}
\textbf{Input.} A finite loopless planar multidigraph embedded on the
sphere, with private terminal leaves, all vertices reachable from $r$,
a pruned feasible out-tree $F$ of working cost $W$, nonnegative integer
working costs, a positive integer budget $B$ and positive integer
diameter and slope bounds $R_\ell,H_\ell$ for each of the three levels
of Lemma~\ref{lem:regret10}. Each search starts at a single vector of
its finite set.
\begin{enumerate}
\item Cut along $F$, keeping each tree arc in a separate corridor. Search over
averages $\bar m$ of the disk statistics. At each trial buy the interval
connections with threshold $3/50$. Keep only simple directed witness
paths for the disjoint nonempty interval pairs of count at least
$3/50$, obtaining $A$ of cost at most $202B$ by
Corollary~\ref{thm:disk-ranges}.
\item For this purchase, search over hit probabilities $\bar q$ of intervals
of $F$ and of individual vertices. For each $O$ the witness is the hit
vector of the vertices reachable from $r$ in $O\cup A$.
Partition the tree as in Section~\ref{sec:constant10-pack} at
$b=3/25$ using costs before zeroing $A$. Let $Z$ be the total cost
of selected parts and $L_0$ the total score of recorded paths.
\item Compare the bounds $W-Z/5+75B$ for selected parts
(Section~\ref{sec:guard10-projected}) and $W-2L_0/5+158.1B$ for recorded
paths (Section~\ref{sec:radial9-links}). Choose the smaller, favoring
selected parts on ties. Either separate the joint query or, charging
zero on $A$, buy $P_{\rm draw}$ within that bound. The union with $A$
must contain a weakly connected drawing $M$ with origins
$T^+\subseteq H\subseteq V(M)$ reaching every vertex of $M$ within it.
Each $h\in H$ has an interval of hit value at least $b$, namely
$F[u,h]$ with all its arcs bought if $h\in V(F)$, or $\{h\}$ otherwise.
\item Cut along a spanning tree $L_M$ of the drawing. Charge zero on
$A\cup P_{\rm draw}$. Search over the disk statistics at budget $B$.
For each $O$ fix one search out-tree $O'\subseteq O\cup A\cup P_{\rm draw}$
pruned to the vertices of $L_M$ reachable from $r$ in that union.
On buying additional arcs of cost at most $530.25B$ that together with
the previous purchases reach every vertex of $L_M$ from $r$, return
the purchased arcs pruned to a feasible out-tree with leaves in $T$.
\item Use $\eta_\ell=1/(8H_\ell^2)$, $\lambda_\ell=\eta_\ell/(8R_\ell^2)$
and $N_\ell=\lceil8R_\ell^2/\eta_\ell\rceil$ rounds unless a
purchase succeeds earlier.
A failure supplies a rational affine function of the full coordinates
through level $\ell$, of value at least one at the joint query,
Euclidean slope norm at most $H_\ell$, and value at most zero at
every joint witness for an $O$ within budget. Discard the trial's
purchases and apply Lemma~\ref{lem:regret10} to the restriction fixing
the enclosing coordinates. On exhaustion of an inner search pass the
centered and rescaled average of Section~\ref{sec:oracle} to its parent,
subject to the same conditions at the parent level. Reject the budget
only on exhaustion of the first search.
\end{enumerate}
\end{procedure}
These guarantees permit any choices of cut trees, initial vectors,
purchases, separators and approximate projections meeting the stated
conditions. We fix deterministic choices for the implementation.

\section{Buying paths between boundary intervals}
\label{sec:range-disk}

Consider the disk network and measure of the previous
section. Write $m$ for $m_z$ and number the boundary vertices from $1$ to
$n$ in a chosen linear order. We will buy paths at a cost bounded by a constant times
$C(z)$ at any fixed positive threshold.

\subsection{Sharing costs across orders}

Here $1,\ldots,n$ follows the counterclockwise boundary order.
Choose a nonempty prefix $[1,p]$ ending at boundary vertex $p$ and a nonempty
interval $[a,b]$ strictly to its right, with $1\le p<a\le b\le n$. A demand
$(p,[a,b])$ asks for a directed path from a boundary source in that prefix to a
boundary sink in the indicated interval. We work with several versions of the disk
simultaneously, all sharing a finite list of nonempty disk
out-trees $Y_i$ with nonnegative rational masses $z_i$.
In each version we may reverse the linear order by reflecting
the disk and mapping $x$ to $n+1-x$. We may prune each $Y_i$
to the empty tree or to a nonempty disk out-tree with the same
source, a subset of its arcs and all leaves at boundary sinks.
After pruning, if every nonempty tree is a single directed path,
we may reverse those paths and all arcs of the digraph, swapping
boundary sources and sinks and keeping arc identities and costs.
An empty tree contributes
nothing. The mass of a demand is the sum of masses of
nonempty trees whose source is in the prefix and which have a sink in
the interval in that version, counting each index once. Call a demand \emph{heavy} at a
rational threshold $\delta$ if its mass is at least $\delta$. All purchases are
translated back to the original arcs by undoing any arc reversal before taking the union.

\begin{lemma}\label{lem:disk-priority}
On any finite loopless planar disk network with nonnegative rational
arc costs, given with its combinatorial embedding and counterclockwise
boundary order, use either two or four versions of the disk, with the same
nonnegative rational weights on the explicit finite original list of trees.
Let $\delta$ be a positive rational threshold. One can compute a single set
of original arcs meeting all demands of mass at least $\delta$
simultaneously in every version, in deterministic time polynomial
in the binary input length, including the vertex count, embedding,
costs, weighted tree list, version descriptions and $\delta$.
For two versions the cost
is at most $5.09\,C(z)/\delta$. For four versions it is at most
$6.06\,C(z)/\delta$.
\end{lemma}

\begin{proof}
We first describe the rounding and the cost calculation.
We then explain how labels on the faces give paths and how
to implement the rounding. Write $i$ for an index on the list,
$z_i$ for its weight, and $w_i$ for $z_i/\delta$. Let $\alpha$
be a positive constant, chosen below. Independently mark each
index $i$ with probability $\min\{\alpha w_i,1\}$. Buy these
trees in full for use in all versions. By linearity of expectation
the expected cost of these single marks is at most $\alpha C(z)/\delta$.

\paragraph{Rounding a list of values.}
Each face will carry one value per index. We want a
nondecreasing function of this list with the following property.
If the indices of value at most a given threshold have total
normalized weight at least one, the output must also be at most
that threshold. A single marked index can certify such an output,
but there may be no single mark in the set. We supplement the
single marks as follows.

For each positive integer $j$ independently mark every ordered
tuple of $6j$ indices, allowing repetitions. For a tuple with
successive indices $i_1,\ldots,i_{6j}$ the marking probability is
\[
                      1-\exp(-2w_{i_1}\cdots w_{i_{6j}}/j).
\]
The tuple marks are independent of the single marks. For a set of
indices of normalized weight $x$, let $S(x)$ be the probability
that it contains no marked tuple. With the positive part denoted
by a subscript $+$, we have
\[
 S(x)=\exp\left(-2\sum_{j\ge1}x^{6j}/j\right)=(1-x^6)_+^2 .
\]
The first equality multiplies the nonmarking probabilities, using
the expansion of the power of the sum of the weights. The sum
ranges over the allowed positive lengths divided by six. The second
uses the series for the logarithm below one and divergence at or
above one. One may first use bounded lengths and then take a limit.
Use the last expression for $S$ on all nonnegative real arguments,
including weights that no subset attains.

For a list $u$ of values in a finite linearly ordered set with largest
element $\infty$, indexed by a finite set with nonnegative real
normalized weights $w_i$, define $L(u)$ as the minimum, over all
marked single indices and marked ordered $6j$-tuples, of
the maximum value in the mark. An empty collection of marks gives
$\infty$. For every realization of the marks this function is
coordinatewise nondecreasing. Almost surely, simultaneously for all
lists $u$ and all thresholds $\theta<\infty$, the output is strictly
above $\theta$ if the indices with $u_i\le\theta$ have total normalized
weight zero, and at most $\theta$ if they have total normalized
weight at least one. Indeed zero-weight indices
do not occur in marks and a set of weight at least one has zero
survival probability. There are only finitely many subsets to check.

\paragraph{Paying for a change of value.}
Compare two lists $u,u'$ on the same finite index set with
nonnegative rational normalized weights $w_i$, using the same
marks. Denote by $D=\{i:u_i\ne u'_i\}$ the set of differing
coordinates and by $p=\sum_{i\in D}w_i$ their normalized weight.
An unpaid change means that no single mark lies in $D$ and
$L(u)\ne L(u')$. Condition on the single marks. If one lies in $D$, we have
already paid for the change in the application below. In either case
sort the unchanged indices $\{i:u_i=u'_i\}$ by their common
value, breaking ties by a fixed linear order independent of the marks.
Let $A$ be the normalized weight strictly before the first single mark
in that order, or all the unchanged weight if there is no such mark.

For any realization of the single marks with none in $D$,
expose all tuple marks disjoint from $D$. Write $X$ for the
normalized weight of the longest unchanged prefix in this order
with no single mark and no marked tuple wholly inside it. It is at most $A$. Its tail probability at any
$x$ in $(0,1]$ is at most $S(x)$, by considering the shortest
prefix of weight at least $x$ whenever one exists. In particular
$X\in[0,1)$ almost surely.

For the outputs to differ, a marked tuple meeting $D$ must lie
in the union of $D$ and this prefix. Indeed the smaller output
must beat every mark in the unchanged indices, so every unchanged
member of a witnessing tuple belongs to the longest unchanged
prefix containing no mark. The unexposed tuple marks are independent of the prefix.
For $x$ in $[0,1)$ put
\[
 f(x)=1-\frac{S(x+p)}{S(x)} .
\]
This defines the conditional probability of the necessary event
when the prefix has weight $x$. The quotient cancels exactly
the nonmarking probabilities of tuples wholly in the prefix.

We record details of the estimate because the conditional upper
bound will also be used by the deterministic algorithm. Define
two functions on the same half-open interval by
\[
 h(x)=-S'(x)/S(x)=\frac{12x^5}{1-x^6},
 \qquad P(x)=12(x^5+x^{11}/11).
\]
The first identity defines the logarithmic derivative with sign
reversed, the second follows by differentiation, and the polynomial
is chosen so that $h'S=P'$. Indeed both sides of this last identity
are $60x^4+12x^{10}$. Use the polynomial also at one.
When $x+p$ is below one,
\[
 0\le f'(x) S(x)=(h(x+p)-h(x))S(x+p)
                         \le \int_x^{x+p} P'(u)\,du .
\]
Nonnegativity follows from monotonicity of $h$, the identity from
the quotient rule, and the upper bound by integrating $h'$ and
using that $S$ is nonincreasing. For $x\in[0,1)$ with $x+p\ge1$ the derivative
of $f$ vanishes, including at $x+p=1$ since $S$ is continuously
differentiable there with $S(1)=S'(1)=0$. Thus $f$ is differentiable
on $[0,1)$, $f'(x)S(x)$ is integrable on $[0,\min(1,A)]$
(extending it by zero at one)
and $f(X)$ is integrable since it is bounded. The initial term satisfies
\[
 f(0)=\int_0^{\min(1,p)} h(v)S(v)\,dv
     \le \int_0^{\min(1,p)}(p-u)P'(u)\,du .
\]
The equality integrates the negative derivative of $S$. For the
inequality express $h(v)$ as the integral of $h'$ from zero to $v$,
replace $S(v)$ by its larger value at $u$ under this integral and
interchange the order. The remaining interval has length
$\min(1,p)-u$, at most $p-u$. We take the product $h(v)S(v)$
at one by continuity. Consequently
\[
 \mathbb E f(X)\le f(0)+\int_0^{\min(1,A)} f'(x)S(x)\,dx
                         \le pP(\min(1,A+p)).
\]
The first inequality integrates the tail bound for $X$. In the
second, each $P'(u)$ occurs for a length of at most $\min(u,p)$
in the second integral after changing order. The initial term
adds at most the positive part of $p-u$. This gives the multiplier
$p$ on the entire interval of integration.

For every realization of the single marks, use the last expression multiplied by the indicator of no single
mark in $D$ as a rational upper bound on the conditional
probability of an unpaid change given the single marks. The
remaining randomness is in the tuple marks. We refer to this
quantity as the conditional bound for the two lists.
For any $x$ in $(0,1]$, the joint event of no such mark and
$A+p\ge x$ requires that no single index in a fixed set of weight
at least $x$ was marked. Here the inequality specifies the tail
event used in integrating $P'$. Take $D$ together with a shortest
unchanged prefix of weight at least $(x-p)_+$, unless the event
is impossible. Independence and the exponential upper bound on
each nonmarking probability bound the event by $e^{-\alpha x}$.
For the expected upper bound define the coefficient
\[
 I(\alpha)=\int_0^1(60x^4+12x^{10})e^{-\alpha x}\,dx .
\]
This integrates the derivative of $P$ against the tail estimate.
Thus for every $\alpha>0$, the expected conditional bound, averaging over the single marks,
is at most $p I(\alpha)$.
For the two values of $\alpha$ used below,
\[
 I(\alpha)\le
 \frac{1440}{\alpha^5}
 -e^{-\alpha}\left(\frac{1440}{\alpha^5}
      \sum_{j=0}^{4}\frac{\alpha^j}{j!}
 -\frac{12}{11-\alpha}\right).
\]
The first term in the integral is evaluated by four integrations
by parts, giving the displayed finite sum. In the second use
$e^{\alpha(1-x)}\le x^{-\alpha}$, which follows from concavity
of the logarithm at one. Both choices of $\alpha$ are below eleven,
so the resulting power is integrable on $(0,1]$. Its integral gives
the last fraction. The sum starts at zero to include the constant
term from the upper endpoint. For each choice of $\alpha$ the
coefficient in parentheses is positive.
Substitution gives
\[
 I(15/4)<0.67,\qquad I(9/2)<0.39 .
\]
For the first bound substitute $42.6$ as an upper bound on
$e^{15/4}$, and for the second substitute $90.1$ for $e^{9/2}$.
Both exponential bounds follow by summing the series through
degree twelve and bounding the remaining tail by its first term
divided by $1-\alpha/14$. Subsequent term ratios are at most
$\alpha/14$. With two versions use $\alpha$ of $15/4$ and with
four use $9/2$. The respective bounds on the joint coefficients are
\[
 \tfrac{15}4+2(0.67)=5.09,\qquad
 \tfrac92+4(0.39)=6.06 .
\]
The first equality adds two change bounds of $0.67$ to the shared
single-mark charge of $15/4$. The second adds four of $0.39$ to
the charge of $9/2$.
\paragraph{From face values to paths.}
We use the classical description of planar circulations by
differences of face potentials~\cite{BK}. Here the disk boundary
is open to flow. We verify the signs and the imbalances at its
boundary vertices explicitly.
Use the same marks in each version, independently of the
particular faces considered. In the version under discussion
number the boundary vertices $1,\ldots,n$ counterclockwise in its order, and use $m$ for
its own interval counts with masses $z_i$ before normalization.
The entries lie in $\{1,\ldots,n,\infty\}$ with largest element
$\infty$. Use $\infty$ entries and $g_Y(f)=0$ for empty trees.
For each nonempty tree $Y$ retain only the paths to its targets
(sink leaves) of index
strictly larger than $s(Y)$. Denote the number of such targets by $h$ and list them as
$t_1<\cdots<t_h$ in strictly increasing order. For each complementary face $f$ in the disk define
$g_Y(f)$ as follows. For each $j$ from one through $h$, the unique tree
path from $s(Y)$ to $t_j$
separates the disk into two sides. Give value zero to every face
reachable in the dual from the sectors after $s(Y)$ through $t_j-1$,
crossing only graph arcs outside this path and never crossing
the disk boundary. Give one to every other face. Sum these indicators
over the $h$ paths to obtain $g_Y(f)\in\{0,\ldots,h\}$. Append a final sentinel
of value $\infty$ to the list and let $u_Y(f)$ be its entry at
position $g_Y(f)+1$. Thus
\[
 u_Y(f)=t_{g_Y(f)+1},\qquad t_{h+1}=\infty .
\]
The first equality reads the next entry after the counted paths.
The second is the sentinel convention, also used for an empty
target list ($h=0$). Write $u(f)$ for the vector of these entries.
Across a directed arc the indicators either agree or change from
zero to one in the same order of the two incident faces. This order
depends only on the direction of the arc and the chosen boundary
orientation. For each directed arc $e$ denote the face on its
right by $f_e^-$ and that on its left by $f_e^+$. Then
$u(f_e^-)\le u(f_e^+)$ coordinatewise because each list is
increasing and the path indicators are nondecreasing. Only
trees using $e$ in this version can have a different coordinate.

On the sector after boundary vertex $x$ a nonempty tree in this version whose source lies in the
first $x$ positions gives its first retained target strictly
after $x$, or $\infty$ if no such target exists. A nonempty tree with a later source
gives $\infty$, since this sector is on the one side of every
path. For any position $b\in\{1,\ldots,n\}$, the mass of coordinates of
value at most $b$ is therefore $m([1,x],(x,b])$. The normalized weight
is this mass divided by $\delta$. Both quantities vanish
when $x$ reaches or passes $b$, when $(x,b]$ is empty.

In this version buy each arc $e$ across which the two
outputs $L(u(f_e^-))$ and $L(u(f_e^+))$ differ. Pruning and reversal
cannot increase tree costs, so the sum over arcs $e$ of $c(e)$
times the normalized weight of trees using $e$ in this version
is at most $C(z)/\delta$. Thus for every positive rational $\delta$
and every $\alpha>0$, the sum of the conditional bounds for unpaid
changes multiplied by arc costs has expectation over the single marks
at most $I(\alpha) C(z)/\delta$,
since the weight of the changed coordinates on $e$ is at
most the normalized weight of trees using $e$. For any
heavy demand $(p,[a,b])$ of mass at least $\delta$ in this
version give face $f$ label one if $L(u(f))$
exceeds $b$, and zero otherwise. Almost surely under the joint distribution
of marks, the bought arcs meet all such demands simultaneously,
as we now show. On this same event, on sectors after boundary vertices $p$
through $a-1$ the label is zero, since the coordinates from
the demand already have normalized weight at least one.
On sectors after boundary vertices $b$ through $n$ the label is one,
since that weight is zero. The sector after
$n$ also precedes boundary vertex 1. Across each arc the change from
$f_e^-$ to $f_e^+$ is nonnegative and a positive change occurs
only on a bought arc.

Take those positive-change arcs with unit flow. Their imbalances
at interior vertices vanish by telescoping around the vertex.
At each boundary vertex, inflow minus outflow is the label just after
the boundary vertex minus the label just before it, by telescoping on a small
semicircle. The sign is also seen from a single path indicator.
Outside $[1,p]$ and $[a,b]$ all imbalances vanish. On $[a,b]$
the sum of inflow minus outflow equals one. The vertices
reachable from $[1,p]$ by positive-change arcs must include a
vertex of $[a,b]$. Otherwise their total inflow minus outflow
would be negative, although no such arc leaves the reachable set. This argument permits sources inside the target
interval. It uses only the net imbalance there.

The sum of the single-marked tree costs and the conditional bounds
times arc costs in all versions can be made no larger than
its expectation by fixing one single mark at a time. Each
conditional expectation is computable by enumerating the
first single mark on the unchanged list, including absence,
and multiplying the probabilities of the prescribed independent
choices. Evaluation of a fixed
polynomial at rational arguments and these products have
polynomial bit complexity. After fixing the single marks,
use the exact dynamic program in each version with the
previously bought arcs free. Its cost is bounded by the conditional
expected unpaid cost of the construction in that version.
Thus the tuple marks never have to be generated.

For the polynomial algorithm we give an exact dynamic program.
In any feasible network assign every reached vertex to the earliest
allowed source reaching it. Keep a predecessor edge from a shortest
hop-count path from that source to each nonsource vertex. Every
predecessor has the same assigned source, as an earlier source
there would reach the vertex too. The result is a forest of
vertex-disjoint out-trees, preserving all demands. Discard all arcs unnecessary to reach the selected sinks. Prune leaves
that are not sinks later than their assigned source, and
discard any tree with no such target.

Clamp boundary intervals to $[1,n]$, with $[i,j]$ empty for $j<i$.
For a boundary interval $[i,j]$ let $D(i,j)$ be the optimum for the
demands whose target intervals lie entirely in this segment,
allowing sources only within the segment. A segment with no such
demand has value zero, including an empty segment. Otherwise
enumerate its first used boundary source $s\in[i,j]$. Require
$s$ to be in the prefix of every demand whose target interval
lies in $[i,j]$, since each such demand
uses a source no earlier than $s$. Every such target interval therefore starts
strictly after $s$. If the disk out-tree $Y$ at $s$ has nonempty
sink leaf set $T\subseteq(s,j]$, every such demand meeting $T$ is
satisfied. The other target intervals lie in gaps between consecutive
members of $\{s\}\cup T\cup\{j+1\}$. In the pruned forest all other
trees are confined in their boundary vertices to single gaps. Indeed a later
source strictly between consecutive members cannot reach across
the right member, when it is a selected sink, without crossing its
path from $s$. All targets of such a source are later than itself.
For each consecutive pair $x,y$ in this augmented list the
intervening subproblem has endpoints $x+1,y-1$. Consequently
the recurrence minimizes over these choices of $s$ and $Y$ the sum
\[
 c(Y)+\sum_{x,y\text{ consecutive in }\{s\}\cup T\cup\{j+1\}}
                         D(x+1,y-1).
\]
Infeasible
choices have infinite cost. In the reverse direction the union
of the selected networks is feasible and overlaps can only help.

For each valid $s$ we can minimize the displayed expression without enumerating
lists. For each vertex $v\in V$ and first and last selected boundary
sinks $k,\ell$ in $(s,j]$ with $k\le\ell$, compute a table for a
branching from $v$ including the gap fees internal to its list.
For a single sink ($k=\ell$) use the shortest path cost from $v$ to $k$. Otherwise use a split
of Lemma~\ref{lem:derivation} at a vertex $w\in V$, allowing $w=v$
at zero path cost. If the left list ends at boundary sink $h$ and
the right one begins at boundary sink $h'$ with $k\le h<h'\le\ell$, add $D(h+1,h'-1)$
and the shortest path cost from $v$ to $w$ to the two child
costs. Minimize in increasing order of $\ell-k$. At the root
$s$ also add the two outer gap fees $D(s+1,k-1)$ and $D(\ell+1,j)$
and minimize over $s<k\le\ell\le j$ with $k,\ell$ boundary sinks. This recurrence represents each rooted plane out-tree at
$s$, since the descendants of each branch occupy a contiguous
block of its ordered leaves by noncrossing. A vertex of higher
out-degree can be split repeatedly at the same vertex. Conversely
every table construction gives directed walks to the selected
sinks of cost at most its charged arc cost when united. This is
sufficient even if the walks meet. Every gap $[x+1,y-1]$ is strictly shorter
than the current segment $[i,j]$ of length $\max\{0,(j+1)-i\}$,
and each nonempty gap lies in $[1,n]$. The outer table has at most
$n^2$ nonempty segments. For fixed $(s,j)$ the inner table has at
most $|V|n^2$ entries, each with at most $|V|n^2$ split choices.
The desired value for all demands is $D(1,n)$.
\end{proof}

The infinite family of random tuples served only to bound a
conditional expectation. For clarity, the following finite
procedure summarizes the proof of Lemma~\ref{lem:disk-priority}.
\begin{procedure}{Meeting demands with a prefix of sources}
\label{alg:prefix}
\begin{enumerate}
\item In each version list all heavy demands by scanning the
given trees. Compute the face values for each tree and the two
lists at every arc. Use $15/4$ for $\alpha$ with two versions
and $9/2$ with four.
\item Process the original trees one at a time. Of the choices
of positive probability for the next single mark, take one
minimizing the conditional expectation of the following sum.
Charge each marked original tree once. For every version and arc
add the arc cost times its conditional bound. Use the same
decision in every version.
\item Buy the marked trees. With their arcs free, solve the
interval dynamic program in each version. Translate all purchases
back to the original graph and return their union together with
all marked trees.
\end{enumerate}
\end{procedure}

\begin{corollary}\label{thm:disk-ranges}
On a finite loopless planar disk network with nonnegative rational
arc costs, combinatorial embedding and counterclockwise boundary
order, let $z$ be a nonnegative rational measure given by an explicit
finite list of weighted disk out-trees. For every positive rational $d$,
one can compute an arc set $A$ simultaneously meeting
all disjoint nonempty cyclic boundary interval pairs $(I,J)$ of mass at least $d$ at
cost at most $12.12\,C(z)/d$. Meeting a pair means that a
boundary source in $I$ can reach a boundary sink in $J$ by a
directed path in $A$. The algorithm runs in deterministic time
polynomial in the binary input length, including the vertex count,
embedding, costs, weighted tree list and $d$, uniformly in $d$.
\end{corollary}
\begin{proof}
Consider two ordinary intervals $I$ and $J$ with $I$ entirely
before $J$. Denote their endpoints by $a,b$ and $c,d'$,
respectively. Suppose their mass is at least $d/2$. A version of
Lemma~\ref{lem:disk-priority} at threshold $d/2$ supplies
a path from $[1,b]$ to $J$. For each tree with any target later
than its source, keep one path to its latest target. Reverse these
paths and the underlying digraph and reverse the boundary order.
Their total weighted cost is at most $C(z)$. A second version at the
same threshold, translated back to the original order and
directions, supplies a path from $I$ to $[c,n]$. If neither
path already goes from $I$ to $J$, their endpoints in increasing
order are $s_1,s_2,t_1,t_2$. Indeed the first source precedes
$I$, the second lies in $I$, the first sink lies in $J$ and the
second follows $J$. The paths meet by planarity. Switching
from the second path to the first there gives the required path.

Use two further versions with the opposite linear order to handle $J$
before $I$. For disjoint cyclic intervals at most one is split by
the chosen cut. If the cyclic pair has mass at least $d$,
at least one resulting ordinary pair has mass at least $d/2$
by subadditivity. The four versions thus suffice together. At threshold $d/2$ the joint coefficient is $2\cdot6.06=12.12$,
by the four-version bound with the halved threshold.
\end{proof}

\section{Boundary order in a cut disk}\label{sec:gaps}

We describe a geometric fact used for both purchases.
A collection of pairwise disjoint connected drawings, called
pieces here, together with the boundary circle forms a finite planar
multigraph on the sphere. The circle has $n\ge1$ distinct boundary
vertices and $n$ sectors. Each piece meets the boundary at private
vertices of interior degree at most one, with no interior loop there.
We allow a single boundary vertex of interior degree zero as a piece.
Every interior vertex and edge belongs to a piece, and each piece
is connected by interior edges. The remaining boundary vertices
are called uncolored and have interior degree zero. Give each piece
one color. Suppose the pieces of each color can be joined outside
the disk into one connected subgraph so that the different colors
stay vertex-disjoint. The added edges attach to the disk only at
colored boundary vertices, preserve all interior face walks and
give these connections together with the piece edges, without
using boundary sectors. For example,
when cutting a connected colored drawing along a tree,
give every boundary vertex at a colored vertex of that tree its color,
using a singleton if its arc is absent. The radial stubs
and any edges of the tree belonging
to that color restore its connectivity on the sphere.

\paragraph{Gaps of a face.}
Include the boundary circle, with a single exterior face,
and consider any interior face $D'$. It is a disk in
the sense of its boundary walk, with repeated incidences
distinguished. Orient the walk to follow the interior sides
of boundary sectors in forward cyclic order. A sector is
visible when its interior side borders $D'$.

The following assertions do not require the exterior connections.
If no sector is visible, the entire frontier of $D'$ lies in a unique
piece. Otherwise the visible sectors occur on its walk
in strict forward cyclic boundary order, so consecutive visible
sectors on the circle are consecutive there as well.
Consecutive visible sectors $s_1,s_2$ delimit
a gap, the forward interval of boundary vertices from the end
of $s_1$ to the start of $s_2$, inclusive, on the original
circle. With one visible sector there is one gap containing
all boundary vertices. Each gap either consists of a single uncolored
boundary vertex, or its first and last boundary vertices belong to a unique
colored piece. In the latter case the intervening portion of the
walk uses only interior edges of this piece and is empty for a singleton piece.
Every curve from $D'$ to a boundary vertex in the latter gap,
in the open disk until its endpoint, meets the color of that piece.

To see these assertions, follow the face boundary with
the circle oriented in its direction of traversal.
Upon leaving a circle edge the walk must return to the
circle using the same piece or continue immediately across
a single unused boundary vertex. At a private boundary vertex a return to the
circle is forced. Between two different ends of the frontier
use a simple path in the piece. It is a crosscut separating
the intervening forward circle arc from the face, by the
local side at the first end. Thus the walk skips no visible
sector and every route to an intermediate boundary vertex must meet
the piece. Ends themselves belong to the piece, covering
also a singleton or an excursion with the same end.
A thin collar along the walk makes the argument unchanged
at bridges or repeated vertices.

\paragraph{Nonalternation.}
Now assume the exterior connections exist. List the colors
of the colored gaps of an interior face $D'$ in forward cyclic
boundary order, ignoring uncolored gaps. The list is empty if
no sector is visible. It cannot have $c_1,c_2,c_1,c_2$ with
$c_1\ne c_2$ at four strictly increasing positions. Use a slightly
shrunken disk inside the face and short disjoint stubs
from the four occurrences on it to the corresponding
frontiers. The disjoint color connections in the complement
of this shrunken disk on the sphere would join alternating
ends. The same conclusion holds for any subsequence of any cyclic shift,
including repeated copies of a retained gap color at consecutive
positions.

\section{Reaching all vertices of an embedded tree}
\label{sec:dynamic-growth}

In the sphere drawing of a finite loopless multidigraph $G=(V,E)$
let $L$ be an embedded geometric tree with vertex set $R\subseteq V$
containing $r$. Its open edges avoid all vertices and arc interiors
of $G$. Cutting along $L$ yields a closed disk with private degree-one
boundary vertices. Every vertex of $R$ must now be reached from $r$.
We work with fixed nonnegative integer input arc costs and a
positive integer budget $B$. Previously purchased arcs have working
cost zero, and all others keep their input costs. An original tree
$O$ is a pruned feasible out-tree rooted at $r$ of input cost at most
$B$. Consider an out-tree
$O'$ rooted at $r$, pruned to the vertices of $R$ it reaches
(so each nonroot leaf is in $R$), of working cost at most $B$. For each $v\in R$ suppose we have an
indicator $\ell_v$, a specified rational linear expression in the
coordinates of the preceding search in Section~\ref{sec:oracle}.
It takes values in $\{0,1\}$ on every original witness $x_O$.
Each original tree $O$ admits a single such $O'$ for which
$\ell_v(x_O)$ is dominated by the indicator that $O'$ reaches $v$,
simultaneously for every $v\in R$. In the application each
expression will simply be one hit, thus $\{0,1\}$-valued on
every allowed vector of the preceding search.

\begin{theorem}\label{lem:supplied9}
Let $\beta$ be a fixed positive rational. Suppose the preceding
query $\bar x$ in the convex hull of allowed vectors gives each $\ell_v$ for $v$ in $R$ value at least $\beta$, with
each $\ell_v$ a single hit coordinate. Given $G,r,R,B$, the
working costs $c(e)$, the private boundary vertices of the disk cut
along $L$ in counterclockwise order, a valid genus-zero counterclockwise dart
rotation system for this disk network with that boundary order,
and the coordinate index and value $\ell_v(\bar x)$ for each
$v\in R$, one can compute either a duplicate-free list of arcs
reaching $R$ from $r$ at working cost at most $63.63B/\beta$,
or a sparse rational affine separator $g$ on the preceding
coordinates with repeated indices combined. It satisfies
$g(\bar x)\ge1$, $g(x_O)\le0$ for every original tree $O$,
and has Euclidean slope norm at most $Q(|V|+\sum_{e\in E}c(e))$
for a polynomial $Q$ depending only on $\beta$, independent of
the coordinate count and query precision.

A deterministic multitape Turing machine uses time and work space
polynomial in $|x|+B+\sum_{e\in E}c(e)$, with the polynomials
depending only on $\beta$. Here $|x|$ is the encoded input length,
with $|V|$ in unary and the remaining fields in framed binary.
Thus the time is polynomial when the working costs and $B$ have
polynomial magnitude.
\end{theorem}

Use the convex search of Section~\ref{sec:oracle} on $L$.
Write $m$ for its local vector of interval counts.
At each local query buy jointly the two sets of paths of
Lemma~\ref{lem:disk-priority}, in the two linear orders,
with threshold $\beta/7$. Their union $A_0$ has cost
at most $35.63B/\beta$, by multiplying the two-version
coefficient $5.09$ by seven. Keep only the witness paths.
An unreachable vertex $v$ of $R$ in the input graph gives a
separating inequality $\ell_v\le0$, since no tree $O'$ can
reach that vertex. The violation is at least $\beta$ at the query,
so $\ell_v/\beta$ gives the required separator. Thus assume each can be reached. We describe an
augmentation and show how a failure gives a separating inequality
for the local search.

\subsection{Growth and pruning}

Let $A_0$ be any preliminary disk network, pruned so that every
vertex of the network is reached from $R$ by its arcs. Always
retain it. Write $A$ for the currently purchased arcs, initially
$A_0$, and let $M$ consist of $R$ and the endpoints of arcs in $A$. An active component
is a strongly connected component of $(M,A)$ that omits $r$
and has no entering arc.
Every member of $M$ is reached in $A$ from $R$, so each active
component contains some vertex of $R$. Each vertex of $M$ is reached by $r$ or by an active component,
since every vertex of the acyclic graph obtained by contracting
the strongly connected components is reachable from a source. The absence of active
components is equivalent to feasibility.

For every pair $u,v$ fix a simple shortest directed path of cost $d(u,v)$
in the fixed nonnegative integer working costs of this section, if finite.
At each step the time $t$ and pair credits are nonnegative
integers, initially zero, and there are initially no live records.
Consider pairs whose two endpoints are in $M$, with $v$ in an
active component $S$ excluding $u$. If $u$ is reachable in $A$
from $r$ or another active component, buy the path as a
\emph{merger} as soon as its cost is at most the current time.

Otherwise $S$ is the sole supplier of $u$. While this
holds with $v$ in an active component excluding $u$,
grow an account for $(u,v)$ at unit rate. Keep the credit
across purchases and changes of status, even if the target component changes.
When the account reaches $d(u,v)$ in this state, buy the
path as an \emph{expansion}. It makes $u,v$ permanently
strongly connected, as $v$ already reaches $u$. Both
rules ignore pairs of infinite cost.

Figure~\ref{fig:pair} illustrates the useful effect of an expansion.
Here $v'$ is a second vertex of the active component containing $v$.
A difficulty remains if the component supplying the first endpoint
loses its status before the account has enough credit.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\foreach \shift/\idx in {0/1,6.15/2}{
\begin{scope}[xshift=\shift cm]
\draw[thick,sea,fill=sea!5] (2.8,0) ellipse (1.08 and 1.06);
\node[dot,label=above:$u$] (u) at (0,0){};
\node[dot,label=below:$v$] (v) at (2.25,-.43){};
\node[dot,label=above:$v'$] (w) at (2.9,.43){};
\draw[arc,bluetree,dashed] (u)--(.8,0)--(v);
\draw[arc,bluetree,dashed] (.8,0)--(w);
\draw[arc,sea] (w) to[bend left=14] (v);
\draw[arc,sea] (v) to[bend left=14] (w);
\draw[arc,sea] (v) to[bend left=49] (u);
\ifnum\idx=1
\node[sea] at (2.84,-1.34) {active component};
\node at (1.8,1.42) {(a) Credit grows for $(u,v)$};
\else
\draw[arc,very thick,redtree] (u) to[bend right=24] (v);
\node at (1.84,1.42) {(b) Expanding the component};
\node[redtree] at (1.76,-1.34) {$u$ and $v$ are now mutually reachable};
\fi
\end{scope}}
\end{tikzpicture}
\caption{The dashed path lies in the tree $O'$.
The green paths are already available. The red path in (b) is
the shortest path bought by the expansion rule. It makes the
two endpoints mutually reachable even if its internal vertices
differ from those of the dashed path.}
\label{fig:pair}
\end{figure}

\paragraph{Returns to old components.}
The merger rule always has first priority. Whenever a purchase
leaves an old active component $C$ outside every new active
component, record its vertex set and the current time $d_C$.
Discard the record when $C$ is next contained in an active component.
An old strongly connected component stays strongly connected, so it returns
as a whole. A later loss of activity may create a new record.

When no merger is possible, consider all live records $C$,
all $u\in M$ reachable from $C$ using the current arcs, and
all $v$ in any active component $S$. If the fixed path from
$u$ to $v$ has finite cost at most the recorded time $d_C$, buy it as a
\emph{return}.
Give this rule precedence over expansions.

To check the rule, every old vertex of $M$ on the path has
a suffix to $v$ of cost at most $d_C\le t$, since the record
was created no later than the current time. Since no merger
was possible, its only supplier among the active components
and $r$ was $S$. In particular $S$ supplied $C$, as every
supplier of $C$ supplied $u$. After the purchase, $C$ and $S$
are strongly connected. This enlarged component remains active.
Indeed a path from an old competing supplier to $S$ would
have to use a new arc, and the tail of the first new arc
would be an old vertex of the purchased path reached from
that supplier. This is impossible. Thus the record used
expires, and at least one new arc was purchased since $C$
was outside all active components.

Whenever a rule applies, purchase the entire path as one
object, adding its arcs to $A$ and all its vertices to $M$.
Recompute after each purchase, allowing zero-duration steps
for thresholds already met. While an active component remains and no
purchase applies, advance time by the positive integer $\Delta$
to the next merger or expansion threshold. No finite-cost candidate
threshold is overshot. Add $\Delta$ to each current expansion
candidate's credit and keep all other credits unchanged.

Under our standing assumptions ($r\in R$, pruned $A_0$, every
vertex of $R$ reachable from $r$ in $G$, and fixed nonnegative
integer working costs), each active component contains a vertex
$v\in R$, so $(r,v)$ is a finite-cost merger candidate. Thus if
no purchase applies the next positive integer advance exists.
Every purchase includes a new arc, since otherwise its triggering
condition would fail. There are at most $|E|$ purchases and at
most $2|E|$ steps in total, since each advance enables an immediate
purchase. Every incomplete trace admits a next step, so a complete
trace terminating with no active components exists.
For every real interior time $t$ of a positive-duration open step
$(t_i,t_i+\Delta_i)$, where $A$ and $M$ stay constant, the following
implication holds with $d(u,v)<t$ requiring finite distance.
\begin{equation}\label{eq:dynamic-link}
\begin{gathered}
 u,v\in M,\quad d(u,v)<t,\quad v\in S\ \text{active}\\
 \Longrightarrow\quad u\ \text{is reachable in $A$ solely from } S
 \ \text{among the active components and } r .
\end{gathered}
\end{equation}
The strict cost condition excludes a waiting merger at an
interior time. If $u$ lies outside $S$, any competing supplier
would already have triggered that rule. If it lies in $S$, the
conclusion is the source property.

Each new active component contains an old active component.
Indeed choose a vertex of $R$ in it and follow a previous path
to that vertex from $r$ or a previous active component. The
whole path must lie in the new source component, ruling out $r$.
Old components remain strongly connected. It follows that the
active count cannot increase. A merger purchase decreases it
strictly, since a path from $r$ or from a different active
component to $S$ is created.

\begin{procedure}{Augmentation and pruning for the tree $L$}\label{alg:grow}
\begin{enumerate}
\item Given $G$ with the fixed nonnegative integer working costs,
$L$ with vertex set $R\ni r$ reachable from $r$ in $G$, the fixed
simple shortest directed paths for finite-distance pairs and fixed
linear orders within the purchase rules, start with the union $A_0$
of the two preliminary purchases. Prune it so every vertex of the
network is reachable from $R$ by its arcs, and always retain it.
Set the integer time and
all pair credits to zero. Start with an empty set of records.
\item While an active component remains, apply the first available
operation in this order. Buy the fixed path for the chosen
pair. Choose the least eligible candidate in each rule's fixed
order, on pairs $(u,v)$ for mergers and expansions and on
$((C,d_C),(u,v))$ for returns.
\begin{enumerate}[label=(\alph*)]
\item Merge using a merger candidate $(u,v)$ of cost at most the current time.
\item Return using a live record $(C,d_C)$ and a pair $(u,v)$ of
finite cost at most $d_C$, with $u\in M$ reachable from $C$ in
$A$ and $v$ in an active component.
\item Expand using an expansion candidate $(u,v)$ with credit at least $d(u,v)$.
\item \interlinepenalty=10000 If no purchase applies, advance by the positive integer
duration $\Delta$ to the earliest merger or expansion threshold
without overshooting any finite-cost candidate. Add $\Delta$ to
each eligible expansion pair's credit. Keep all other credits unchanged.
Save the graph $(M,A)$, start time and duration $\Delta$ of each
positive interval before the next purchase.
\end{enumerate}
After each purchase update the components, record any losses of
activity and remove expired records before testing the rules again.
Keep every purchased path as one object.
\item On termination process the purchased path objects in reverse
purchase order. Remove an object if the union of $A_0$ and all
other remaining objects (earlier unprocessed and later retained)
still reaches every vertex of $R$ from $r$. Keep arcs shared with
$A_0$ or another remaining object. Return $A_0$ together with
the arcs of the retained objects, the retained objects themselves
and the saved intervals.
\end{enumerate}
\end{procedure}

Prune the purchased objects in reverse purchase order, deleting
an entire object when the remaining union still reaches $R$.
For a complete execution under the above assumptions, let $T$ be
the termination time. For real $t\in[0,T]$ use the right-continuous
arc set $A(t)$ after all purchases at time $t$, constant on each
$[t_i,t_i+\Delta_i)$ and equal to the final set for $t\ge T$.
All retained objects bought strictly after $t$ are essential in the
union of those objects with $A(t)$. This union reaches $R$ from $r$,
but dropping any one such object while keeping all shared arcs
destroys that property. Likewise, at state $k$ just before step
$k$ (numbered from zero), retained objects bought at or after
step $k$ are essential together with the arcs then present.
This distinguishes purchases at the same time. Indeed, at each reverse-deletion decision all
the earlier objects are still present. If a retained object
were redundant in the indicated union, it was redundant then.
Let $a(t)$ denote the active count in the same right-continuous
state and let $D=\int_0^T a(t)\,dt$ be its Lebesgue integral. Equivalently $D$ is the
sum over open steps of their durations times their active counts.

\begin{lemma}\label{lem:dynamic-upper}
In any complete execution of Algorithm~\ref{alg:grow} with
$r\in R$, pruned $A_0$, all of $R$ reachable from $r$ in $G$,
and fixed nonnegative integer working costs, the sum of the
working costs of the retained path objects is at most $4D$,
both for the integral and for the equivalent discrete sum above.
This excludes $A_0$, whose arcs need not have cost zero.
\end{lemma}

\begin{proof}
Each merger costs at most its purchase time and decreases
the active count by at least one. Their total cost is at
most $D$, by summing the times of the count drops with
multiplicity. At each purchase the number of records
created is at most the drop in active count, since each
new active component contains a different old one.
Thus $\sum_C d_C\le D$ by charging each birth time to a
different unit of decrease in the active count. Each record pays for at most
one return, so returns cost at most another $D$.

Friggstad and Mousavi~\cite[Section~5.3]{FMQ} bound the number
of expansion edges paid for at one iteration in a quasi-bipartite
instance by twice the number of active moats. Here we have to
count entire paths, which can intersect one another. The following
argument uses those intersections to group the paths.

Fix an open step with $a$ active components.
Count future retained expansions whose triggering accounts
are receiving credit at this time. Contract
each of the current active components to a mark. If a
counted expansion path $P$ goes from $u$ to a mark $s_P$,
there is already a path from $s_P$ to $u$ in the current
arcs. Let $E_P$ consist of $s_P$ and the vertices of $P$.
They are mutually reachable using $P$ and the current arcs, without
any other future object.

Keep the current arcs and all future retained objects
except the counted expansions as a residual graph.
Group the sets $E_P$ into blocks by transitive intersection,
including singleton blocks for uncovered marks. There
are at most $a$ blocks since each has a mark. Denote their
number by $c$. Make a graph
on the blocks, with $r$ an extra singleton if outside
the blocks. Add an arc whenever a residual directed path
leads from one block to another, including the possible
extra singleton. All blocks are reachable from the root
block. Indeed the full union reaches all marks, and each
counted expansion can be traversed entirely within one
block. Fix an out-tree on these blocks and a residual
path realizing each of its arcs.

In a block with $m$ marks, at most $2(m-1)$ counted
expansions suffice to strongly connect those marks.
Join two marks if some sets containing them intersect,
allowing a single set containing both.
This graph is connected since the sets are transitively
intersecting and each contains a mark. Take a spanning
tree with at most two witnessing sets per edge.
Each endpoint of a chosen residual path within a block
can now be joined to its marks in both directions by
at most one more set, as can $r$ if in a block.
There are at most $2c$ such attachments, since there
are $c$ tree edges if the root is external and $c-1$
otherwise.

Thus at most $2(a-c)+2c=2a$ counted expansions suffice
to reach every mark, by summing the spanning-tree bounds in the
$c$ blocks, adding the attachments and canceling the $2c$ terms. This reaches $R$ by the current
arcs. Each counted object is essential by reverse deletion,
so there are at most $2a$ of them. Each triggering account
accumulated exactly its path cost. Integration bounds the
retained expansion costs by $2D$, as required.
\end{proof}

Call all active components \emph{colors}, so their count
$a(t)$ integrates to $D$. For integration ignore the finitely many
endpoints of growth steps and of the intervals used below.
When there is no positive-duration step, the augmentation
cost is zero.

\subsection{Which boundary vertices can be reached in one face}
\label{sec:disk-excess}

Fix a time $t$ and a face $\Omega$ in the disk cut at $L$,
drawn using $A_0$ and all the subgraphs $A[S]$ induced
by colors, including isolated marked boundary vertices. This coarsens
the faces one would obtain from all of $A$.
We identify each boundary vertex with its original vertex for membership in
$M$ or a color, keeping all boundary vertices private for disk paths.
No $A$-arc enters a color. At each colored vertex of $L$, mark every boundary vertex with its color. In the disk call a
boundary vertex of color $S$ \emph{eligible} for $\Omega$ if
$S$ is incident with $\Omega$ and a curve from $\Omega$
to the boundary vertex satisfies the following conditions.
\begin{enumerate}
\item It stays off the disk boundary up to the boundary vertex.
\item It avoids every drawing $A[S']$ of a different
color and meets $A_0$ only in $S$. Here meeting in $S$
means at a vertex of $S$ or on an arc of $A[S]$.
\end{enumerate}
This definition applies to sources and sinks. Eligibility
is computable by planar accessibility after excluding the
forbidden vertices and arc interiors. Equivalently one can
pass between the allowed cells of a subdivision of the
drawing according to incidence, keeping the boundary
forbidden except for the final boundary vertex.

For any valid growth trace from pruned $A_0$ under fixed
nonnegative integer working costs, take any $t\in[0,T]$ up to its
final time $T$, using the right-continuous post-purchase state
at endpoints, and any coarsened face $\Omega$ at $t$.
Keep just the $A[S]$ drawings of the colors in the disk
and all marked boundary vertices, using singletons as necessary.
The pieces of a color are the connected components of its drawing
in the closed disk. Every piece touches the circle, since every color is
connected on the sphere to a vertex of $L$ of that color.
There is a unique enlarged face $\mathcal D$ of this drawing
containing $\Omega$. Enumerate the private boundary vertices
counterclockwise from any point of the circle avoiding them.
If there is at least one boundary vertex, a sector (the punctured
circle for just one vertex) is visible when it lies in the closure
of $\mathcal D$. With no visible sector there is at most one
eligible color by Section~\ref{sec:gaps}. Otherwise each eligible
position of color $S$ belongs to a unique gap between consecutive
visible sectors, containing all positions if only one sector is
visible. That gap has color $S$, with both endpoints in one
connected component of $P\cap\partial\mathcal D$ for some piece
$P$ of $S$. Indeed the gap frontier must be met on the eligibility
curve and the curve avoids the other colors. Thus Section~\ref{sec:gaps}
shows that the eligible sequence of sources and sinks is
nonalternating for every cut avoiding the boundary vertices,
in either orientation. For an empty boundary list this is vacuous.

\paragraph{The whole complement of a run.}
When at least two distinct eligible colors occur for $\Omega$,
a run is a maximal consecutive block of one color in the
counterclockwise cyclic sequence of eligible boundary vertices.
Otherwise there are no runs.
For a run of color $S$, let $J$ be the closed counterclockwise cyclic span
from its first to its last boundary vertex, including all boundary vertices
in between, eligible or ineligible, sources and sinks. A singleton
run spans just its single vertex.

The following assertion applies to any valid growth trace under
nonnegative integer costs, even without pruning $A_0$, completing
the trace, fixing tie rules or assuming $R$ reachable from $r$.
At any real time $t\in[0,T]$ with the same post-purchase convention,
take a coarsened face $\Omega$ with at least two distinct eligible
colors and a run of color $S$ with span $J$.
There is no directed path in $A_0$ in the cut disk, with boundary
vertices kept private, from a boundary source $s$ outside
$J$ to a boundary vertex $w$ in $J$, source or sink, regardless
of the eligibility of either endpoint. To prove this take such a simple
path. First it must meet color $S$ along a curve witnessing
eligibility of that color. If $w$ is eligible we already have
such a meeting at $w$. Otherwise it lies strictly between
the two extreme boundary vertices of the run. The two open boundary arcs
between $s$ and $w$ then each have an eligible boundary vertex of
color $S$. One is on the opposite side of the path from
the face, so its eligible curve meets the path. The meeting
lies in $S$ since the path belongs to $A_0$.

The prefix up to this meeting lies in $S$ because no purchased
arc enters that color. Following the eligible curve to the
meeting and this prefix backwards shows that $s$ itself
is eligible of color $S$. In particular it belongs to a
different run of $S$. Both open arcs between $s$ and $w$
therefore contain an eligible boundary vertex of some color other
than $S$, since distinct runs of $S$ are separated in
both directions by other colors. The opposite side of
the path now gives a second meeting with a different
color. This is impossible because either meeting forces the
whole preceding directed prefix into its own color.
When the meeting used to establish eligibility of $s$
is at $w$ itself, turn onto the path just before $w$ by
a short detour inside the disk. This is possible at a
private degree-one boundary vertex, and that final arc lies in $S$.

\paragraph{Lists for a fixed time.}
Fix a linear order by cutting the boundary circle at a point
avoiding all boundary vertices, in either orientation.
Use each coarsened face $\Omega$ with at least three distinct eligible
colors. Set aside
one run per such face, choosing the unique run split by the
linear cut if there is one, and any one run otherwise. The remaining
spans $J$ are pairwise disjoint nonempty closed intervals in linear order. List for each $J$ the
pair from the entire prefix strictly before $J$ to $J$, and that
from the entire suffix strictly after $J$ to $J$. Omit the prefix test
for the first remaining span and the suffix test for the
last. Index the list $\mathcal R(t)$ by face, run and direction,
keeping repeated pairs as separate entries whenever their indices differ.

Return to the hypotheses of Algorithm~\ref{alg:grow}, including
$r\in R$ and reachability of $R$ from $r$. For any positive rational
$\beta$ and rational interval counts $m$ at the local query, assume
the pruned $A_0$ meets all heavy prefix demands of
Lemma~\ref{lem:disk-priority} at threshold $\beta/7$ in the chosen
order and its reverse from the same cut, keeping boundary vertices
private. At any interior time $t$ of a positive-duration step of a
complete execution, for every valid choice of runs to set aside,
each entry of $\mathcal R(t)$ satisfies $m(I,J)<\beta/7$. A larger or
equal one would have supplied a forbidden path in $A_0$.

Let $r_\Omega$ be the number of runs of eligible boundary vertices of
$\Omega$. The number of listed tests is $2(r_\Omega-2)$
on each face with at least three eligible colors, counting indices
and taking the difference in $\mathbb Z$. These faces are finite in
number since the drawing is finite. We claim
\[
                 \sum_{\Omega}(r_\Omega-2)\le 2a(t)
\]
over these faces. This bound will follow from Euler's formula
after we draw the incidences between colors and faces. A color
can occur several times at the same face, so we must preserve
the cyclic order of the incidences.

First draw just the color pieces $A[S]$ and the marked boundary vertices.
Take the face $\mathcal D$ of that drawing containing $\Omega$, using
its boundary-walk disk. A face with no sector has only one
possible color and can be ignored. Each colored gap of $\mathcal D$
has its own frontier portion of this walk. Within $\mathcal D$ now
draw the remaining portions of $A_0$, ending each at its
first contact with the boundary at a separate leaf
in incidence order. Corners can be spread into short intervals
as before. Reserve a small boundary interval of the frontier
color on both sides of each leaf meeting a colored frontier,
including a singleton frontier. Give each colored frontier
positive length and subdivide the boundary at each change of
color, leaf and representative. Every remaining piece touches the
boundary since
each $A_0$ vertex is reachable from a boundary source. Give each
leaf the color of its frontier if there is one. Include
uncolored boundary vertices and a private representative position on
each colored frontier as needed. For the face $\Omega$ of
these pieces, record along the circle of $\mathcal D$ the colors of
frontier intervals visible from $\Omega$, omitting uncolored
intervals and compressing equal cyclic neighbors. Here
visibility means a boundary sector of $\mathcal D$ incident with
$\Omega$. A colored leaf incident with $\Omega$ has a visible
sector of the same color beside it by the convention of separate incidences.
Write $v_\Omega$ for this compressed length.

We show $r_\Omega\le v_\Omega$ by inserting the hidden eligible
positions without creating any new run. Any eligibility curve of
color $S$ can be followed in the closed disk of $\mathcal D$ up to
the representative of its target gap, avoiding the added
pieces except at leaves of color $S$. Indeed each excursion
out of the open face $\mathcal D$ must return through the same gap
frontier, or end at a boundary vertex in that gap. Different frontier
pieces are separated by crosscuts in $\mathcal D$. Indeed for two
different gaps choose one visible sector between them in each
direction around the circle and join interior points of these
sectors through the open face. The resulting crosscut separates
their boundary vertices and hence their connected frontiers. An excursion
outside $\mathcal D$ cannot cross it. Replace the excursion by the intervening
frontier walk, which has color $S$ by eligibility. This is
valid also for repeated incidences, since all incidences of
one piece on this face belong to a single gap. One can take
curves with finitely many passages by using the cells of the
drawing.

Consider a hidden portion of the circle of $\mathcal D$ between two
consecutive visible sectors of $\Omega$. If it contains
representatives hidden from $\Omega$, it is cut off by a
simple path in one added piece between its two bounding
leaves, by the gap property. The path has no other boundary
point. A projected eligibility curve to a hidden representative
must pass through one of these leaves. Thus the color of every
such eligible representative occurs at one of the two neighboring
visible frontiers. If both leaves are uncolored there is none.
If they have different colors $S,T$ in this order, all hidden
eligible representatives of $S$ come before all those of $T$.
Otherwise the corresponding gaps of $\mathcal D$ would alternate
$S,T,S,T$, including the two leaf positions. Equal-color leaves
allow just that color. If no sector is visible at all, a curve
cannot reach any frontier even at a permitted leaf, since a
leaf is private. These observations prove the claim by reading
the cyclic sequence. A visible colored gap can account for
all its eligible boundary vertices at its own position, and inserting
hidden representatives creates no new run.

Place a center in each counted $\Omega$ and draw disjoint
spokes in the face to one frontier incidence per compressed
visible occurrence in this cyclic order. Restore the corners
and contract the connected colors on the sphere. This gives
a plane bipartite multigraph whose face-center vertices have
degrees $v_\Omega\ge3$, since each counted face has at least
three eligible colors. No digon using parallel edges is
possible since two consecutive spokes at the same center
have different colors. A face of length two using a single
edge twice would require an isolated edge component, also
impossible. Euler's bound applied to each nontrivial component
therefore gives
$\sum_\Omega(v_\Omega-2)\le 2a(t)$, since the sum of the
center degrees is the number of edges and there are at most
$a(t)$ color vertices. This proves the claim.
The finite set of indices can therefore be listed, each exactly
once, and any such list contains at most $4a(t)$ tests in all.

\paragraph{How the list is used.}
At any such non-endpoint time $t$ fix the boundary order and
the set-aside runs defining $\mathcal R(t)$. Take a disk out-tree
$Y$ with source $s(Y)$, at least one arc, and nonempty leaf set
$T(Y)$ consisting of private boundary sinks. Assign distinct colors
to a finite set of pieces of $Y$, with each chosen color assigned
once across all pieces, possibly many to a piece. Suppose each
piece has a coarsened face $\Omega$ and each assigned color $S$
has a target in $T(Y)$ eligible of color $S$ for that face.
All but at most two assignments on each piece trigger listed pairs.
For each such assignment some entry $(I,J)$ indexed by $\Omega$
and a remaining run of color $S$ has $s(Y)\in I$ and an eligible
target of that color in that run, hence $T(Y)\cap J\ne\varnothing$.
Indeed if the face has at most two eligible colors there is
nothing to prove. Otherwise allow the
run set aside. The source $s(Y)$ lies in at most one
of the remaining spans. If one of the two omitted tests
could apply to this source it lies before all remaining
spans or after all of them, hence in none. Thus in all
cases at most one further run needs an allowance.
No indexed entry needs to be used twice across all pieces of $Y$, since
each run has just one color.

\subsection{Comparison to a disk tree}

For the analysis follow a fixed disk tree
$Y$ over time. Initially split its paths at every vertex of
$M$, keeping $A$-arcs as separate transitions. For all other
arcs use out-tree pieces with one departure from a vertex of $M$,
internal vertices outside $M$, and leaves in $M$. Continue
refining only unfixed pieces as $M$ and $A$ grow, moving any
of their arcs entering $A$ to separate transitions.
As soon as the cost of a current piece $X$ is at most the
current time, fix it for the separate treatment of short pieces below.
Do so before any purchase at that time and immediately after each
purchase for any newly formed subpiece already satisfying the bound.
Initial zero-cost pieces are fixed immediately at time zero.
Any remaining piece is long. Its open part, consisting of its open
arc interiors and internal vertices, lies in a single face $\Omega$
as just defined. Pieces at their initial fixation have
disjoint arcs over the entire process.

\paragraph{One account per short piece.}
Never split a short piece $X$ again. Refine the time partition
for this analysis at every fixation time. The root $u$ of $X$
and all its leaves remain in $M$. Call an open interval after
fixation relevant if a leaf lies in an active component excluding $u$.
If any such interval exists, let $s$ be the beginning
of the first and choose a witnessing leaf $v$ there.
We have $d(u,v)\le c(X)\le s$. The first inequality uses the
path in $X$, the second the fixation condition. At every interior
time of this interval, \eqref{eq:dynamic-link} implies that $v$
reaches $u$ in the purchased arcs. It continues to do so forever.

In any relevant interval let $v'$ be a witnessing leaf,
in an active component $S'$ excluding $u$.
All interior times $t$ of this interval satisfy
$d(u,v')\le c(X)\le s<t$. Again the path in $X$ bounds the
distance, fixation is no later than $s$, and $t$ is interior to this
or a later relevant interval. Thus $S'$ is the unique supplier
of $u$. If $v$ is active it must be in $S'$ since it reaches
$u$. If it is inactive, consider the last update at which it
lost activity. This left a live record $C$ containing $v$ with
$d_C\ge s$, since $v$ was active on the first relevant
interval. But $C$ reaches $u$ and $d(u,v')\le d_C$ since the distance
is at most $s$ and the record time is at least $s$. This contradicts exhaustion of
the return rule. So $v$ belongs
to $S'$ on every relevant interval.

It follows that the \emph{same} expansion account $(u,v)$
grows on every relevant interval. Once it purchases a path,
$u$ and $v$ are permanently strongly connected and no further
interval can be relevant. Thus the total relevant duration
is at most $d(u,v)\le c(X)$, by the path within $X$. If this
cost vanishes, the rule would apply before any positive time elapses.

\paragraph{Charging one tree in the disk.}
At each time charge each color $S$ reached at a target of $Y$
with $s(Y)\notin S$ once. Choose a path to such a target.
Consider on it only the breaks between the pieces just described
and the individual transitions. Take the passage between
successive breaks starting at the last break outside $S$.
An individual $A$ transition cannot enter $S$. Charge the
corresponding piece. Each short charge occurs in a relevant
interval, and at most one color can charge a short piece
at a time by the unique supplier property. The short pieces
have disjoint arcs, so these charges integrate to at most $c(Y)$.

For a long piece, the chosen target is eligible for its current
face in the sense of Section~\ref{sec:disk-excess}. The end of the
charged passage is in $S$ and incident with the face. Every later
break is in $S$. The rest of the path meets $A_0$ only in $S$
since the original $M$ vertices are always breaks. It also avoids
all $A[S']$ for other colors $S'$. The only possible issue would
be an interior vertex of a short piece that has since become
a vertex of $S'$. But the short piece begins at a break in $S$
and would give a path of cost less than $t$ from $S$ to $S'$,
contrary to \eqref{eq:dynamic-link}. This proves eligibility.
The curve starts inside the face and uses the end of the charged
passage and the subsequent path.

Keep up to two charges per long piece, assigning the
others to listed pairs as above. Distribute the kept charges
proportionally to arc costs. If a positive-cost arc is
in long pieces until a positive time $\tau$, the cost of its
long piece is at least $\tau$ throughout those times. Indeed the pieces only refine
and their costs exceed the current time. Thus the integrated
kept charges on the arc are at most twice its cost, contributing
at most $2c(Y)$ in total.

We obtain for every $Y$, with $q_Y(t)$ the number of its charged
colors at $t$,
\begin{equation}\label{eq:dynamic-tree}
 \int q_Y(t)\,dt
 \le 3c(Y)
   +\int\sum_{(I,J)\in\mathcal R(t)}
        \mathbf1\{s(Y)\in I,\ T(Y)\cap J\ne\varnothing\}\,dt .
\end{equation}
The first term pays once for the disjoint fixed pieces and
twice for the long pieces. The indicator in the integral counts
a listed pair exactly when the source belongs to its first
interval and some selected leaf belongs to its second interval.
All remaining charges are covered by these incidences, with no
reuse of a list entry within $Y$. The list is determined by the
growth, independently of $Y$ and of its time-dependent splitting.

\subsection{A local inequality on the original indicators}
\label{sec:c3mixed}
\begin{proof}[Completion of the proof of Theorem~\ref{lem:supplied9}]
Write $\beta=p/q$ in lowest terms, $p,q\ge1$, and fix the
preceding query $\bar x$ of Theorem~\ref{lem:supplied9}, with
$\ell_v(\bar x)\ge\beta$ for every $v\in R$. Assume all of $R$
is reachable from $r$. Cut the boundary order at any point avoiding
the vertices, in either orientation. Let $\bar m$ be a local query
in the convex hull of interval-count vectors of lists of at most
$n$ disk out-trees of total working cost at most $B$, where $n$
counts the boundary vertices. Use a pruned $A_0$ of working cost
at most $35.63B/\beta$ meeting the prefix demands of $\bar m$ at
threshold $\beta/7$ in both orders. Take a complete execution of
Algorithm~\ref{alg:grow} from $A_0$ ending at integer time $T$.

At each positive-duration growth interval and for each color $S$
choose one $v_S\in R\cap S$, possible by the source property and
pruning. For any valid choice of runs to set aside, list each index
of $\mathcal R(t)$ once on that interval, as justified above.
Each pair consists of nonempty disjoint cyclic intervals. With
these choices fixed, both integrands below are piecewise constant
and integrable on $[0,T]$. The integrals equal the rational sums
over open steps weighted by duration, counting repeated pairs with
multiplicity. The following row is valid at $(x_O,m_{O'})$ for each
original tree $O$ and every augmented tree $O'$ as above dominating
all its hits $\ell_v(x_O)$ simultaneously, in particular the one
fixed for $O$. Splitting $O'$ at $L$ yields at most $n$ disk
out-trees of total working cost at most $B$, so $m_{O'}$ belongs
to the local allowed set by Lemma~\ref{lem:derivation}.
\begin{equation}\label{eq:dynamic-cut}
 \int_0^T\sum_{S\ {\rm color}}\ell_{v_S}\,dt
    \ \le\ 3B+\int_0^T\sum_{(I,J)\in\mathcal R(t)} m(I,J)\,dt .
\end{equation}
Indeed when the hit indicator $\ell_{v_S}$ is one, the path
in $O'$ from $r$ to
$v_S$ must go from a vertex of $L$ outside $S$ to a vertex
of $L$ in $S$ between successive visits to $L$. All arcs
are in the disk, including those following the embedded tree.
Sum \eqref{eq:dynamic-tree} over the trees obtained by splitting
$O'$ at $L$, counting each tree once with all its charged colors.
Their total cost is at most $B$ and the two charge bounds sum to three times that cost.

If $D$ is at most $7B/\beta$, Algorithm~\ref{alg:grow} reaches
every vertex of $R$ from $r$ and Lemma~\ref{lem:dynamic-upper}
bounds the total working cost by that of $A_0$ plus the retained
path costs, hence by
$(35.63+28)B/\beta=63.63B/\beta$.
The two summands pay for the preliminary network and the
augmentation, the latter at four times the stated threshold
for $D$.
Otherwise at $(\bar x,\bar m)$ the left minus right side of
\eqref{eq:dynamic-cut} has value at least
\[
   \frac{3\beta}{7}\int_0^T a(t)\,dt-3B
   =\frac{3\beta}{7}D-3B\ \ge\ \frac{3}{7q}>0,
\]
where the equality uses the definition of $D$. The last bound
uses $pD-7qB\ge1$ by the failed budget test and integrality of
$D$ from the open-step sum. The lower bound follows
because the left side contributes at least $\beta$ per active
component and the list contains at most $4a(t)$ tests of value
below $\beta/7$. Scale the left minus right side by
$\alpha=7q/3$, writing the result as $u(x)+v(m)$ with the constant
$-7qB$ in $v$. It has value at least one at $(\bar x,\bar m)$
and is nonpositive at every $(x_O,m_{O'})$ above. Each duration
contributes once per color in $u$ and at most four times per color
on average in $v$. Thus the slope $\ell_1$ norms, and hence the
Euclidean norms, are at most $\alpha D$ and $4\alpha D$,
respectively, and the joint Euclidean norm is at most $5\alpha D$.
Since durations are integers, reduced denominators are at most
three, and numerator magnitudes are at most $7qD$ on $x$,
$28qD$ on $m$ and $7qB$ for either constant term.

Only growth endpoints are needed to compute
the row. The unit-rate accounts and integer shortest path
costs give integer growth times. Indeed each step uses
only differences of previous such times and integer costs.
By the merger rule every growth time is at most
$\max_{v\in R}d(r,v)$, so $T\le\sum_{e\in E}c(e)$ and $D\le |R|T$.
If every working cost is at most $M_*$, simple paths give
$T\le(|V|-1)M_*$ and $D\le |R|(|V|-1)M_*$. Thus the slope bounds
are independent of query precision. Upon local exhaustion,
Section~\ref{sec:oracle} returns the required separator, with slope
norm at most twice the largest bound for $u$ over these rounds.
Use the supplied hit indices to combine repeated coordinates and
their values to evaluate the centering terms. The disk search,
purchases and open-step sums use polynomial time and work space
in the stated parameters by Section~\ref{sec:oracle},
Lemma~\ref{lem:disk-priority} and the step bound above.
The choices of pieces and fixation times for $Y$ are
needed only for the proof.
\end{proof}

\section{Extending the unknown tree along purchased paths}
\label{sec:reverse7}
We now describe how to use a purchase twice. Its paths
provide geometric information in the disk. They also extend
the set that $O$ reaches, which will let us charge
a crossing by a single vertex hit.

\paragraph{First search.}
Use vectors $m$ for the original disk of $F$ with the
original costs. At the current query buy the network $A$
of Corollary~\ref{thm:disk-ranges} with threshold $d$ of $3/50$.
Keep only its witness paths, one simple directed path in the disk
from a boundary source in $I$ to a boundary sink in $J$ for each
pair $(I,J)$ of disjoint nonempty cyclic intervals with $m(I,J)\ge d$.
The cost is at most
$12.12B/d=202B$, by substitution of $d$. If a pair of disjoint cyclic intervals
$(I,J)$ has no directed path in $A$ from a boundary source in $I$
to a boundary sink in $J$ in the disk,
call it missing. Its test $m(I,J)$ has value below $d$.
Empty intervals do not need tests.

\paragraph{Second search.}
With $A$ fixed, use costs zero on $A$ and original costs
elsewhere. For each $O$ let $U_O$ consist of the
vertices reached from $r$ in $O\cup A$ after gluing boundary vertices.
Include the hit vector $q$ of $U_O$ for intervals
in $F$ and all individual vertices of $G$. We write $q(v)$
for the singleton hit. Take a search out-tree in $O\cup A$
rooted at $r$ reaching $U_O$,
prune it to the reached vertices of $F$ and call the result
$O_F$. Its working cost is at most $B$, since every arc outside $O$
used in its construction is free.
The second vector consists just of $q$. The hits of $U_O$ on $F$,
both on intervals and on individual vertices, coincide with those of $O_F$.
The second search may use inequalities on $(m,q)$.
They will be proved on each actual $O$ with $A$ fixed,
so the same second vector works for all queries in the
call. The geometric purchase below uses $m,q$. A different
purchase for unbranched paths uses $q$. Both are
followed by a final search on an embedded tree
using Section~\ref{sec:dynamic-growth}. Unless stated
otherwise, costs after this point exclude the $202B$
already allowed for $A$.

\section{Connecting a drawing with several origins}
\label{sec:guard10-projected}
Recall that $T^+$ consists of the terminals and the root.
Fix the hit threshold $b$ at $3/25$. Suppose some arcs
have been bought. Consider a drawing $P$ using only these arcs,
with a vertex set $H$ in $P$ containing $T^+$. Every vertex of
$P$ is reachable in $P$ from some member of $H$. Every weak component
of $P$ contains a terminal or the root.

Assume every vertex of $F$ outside $P$ points to a neighbor in $F$.
Following pointers reaches
$P$, and until first contact the vertices visited, including
the starting vertex but excluding the contact, form an interval in $F$ of hit value less than $b$. The pointers are geometric.
They may point upward or downward. In particular each vertex
of $F$ with singleton value at least $b$ belongs to $P$.

\begin{theorem}\label{thm:guard10-projected}
Under these hypotheses and the setup of
Sections~\ref{sec:model} and~\ref{sec:reverse7}, one can obtain
a weakly connected drawing $M$ containing $P$ (vertices and arcs),
with all its vertices directedly reachable within $M$ from $H$
and possibly additional origins $v\in V(M)$ of singleton value
$q(v)\ge b=3/25$, for additional cost at most $75B$, or
separate the query. Additional cost charges zero on previously
bought arcs and on $A$, and $c_e$ elsewhere.

Specifically, $G=(V,E)$ is a finite loopless planar multidigraph
embedded on the sphere, all vertices are reachable from $r$, and
$T$ consists of private zero-cost terminal leaves. The original
costs $c_e$ are nonnegative integers, $B$ is a positive integer,
$F$ is a pruned feasible out-tree, and $(m,q)$ is a valid query
with $A$ fixed as in Corollary~\ref{thm:disk-ranges} at $d=3/50$.
The deterministic algorithm runs in time polynomial in the binary
input length, given $|V|$ in unary, the combinatorial embedding,
cut disk of $F$, $A$, complete tables of $m,q$ without their
realizing mixtures, previously bought arcs, $P,H$ and the pointers.

A separator is a rational affine function $g$ of the joint coordinates
(disjoint nonempty cyclic interval pairs, nonempty intervals of $F$
and individual vertices of $G$, without duplicates) with $g(m,q)\ge1$
and $g(m_O,q_{U_O})\le0$ for every pruned feasible out-tree $O$ of
original cost at most $B$. Put $C_*=\sum_{e\in E}c_e$ and let
$\operatorname{size}$ denote binary bit length. The Euclidean slope
norm is bounded by a fixed polynomial in $|V|+|E|+C_*$ and the bit
length of each coefficient, including the constant term, by a fixed
polynomial in $|V|+|E|+\operatorname{size}(C_*)+\operatorname{size}(B)$,
independently of query precision.
\end{theorem}

\begin{proof}
Start $M$ at $P$. After gluing, put into $H$
every vertex $v$ on a retained witness path of $A$ for which
all vertices reachable from
$v$ in $A$, including itself, have $q$-value at least $b$.
Add these origins to $M$. Now and after every further
purchase, close $M$ under $A$, including each arc of $A$
whose tail is in $M$. Each added origin is weakly connected to
a vertex of $P$ in this initial $A$-closed drawing.
Indeed it lies on a witness path of $A$,
so can reach a vertex of $F$ with value at least $b$,
which belongs to $P$. Thus every weak component still
contains a terminal or the root.

The following fact will be used throughout. For any drawing $M$
containing this initial drawing and any vertex $u$ incident to $A$
after gluing but still outside $M$, one can choose, independently
of $O$, a vertex $w(u)$ that $u$ reaches in $A$ (possibly $u$
itself) with $q(w(u))<b$, since otherwise $u$ would have been
added as an origin. For each pruned feasible out-tree $O$ of
original cost at most $B$, if a vertex of $O$ can reach $u$ in
$A$ then the singleton hit of $w(u)$ in $U_O$ is one. This holds even if
the query itself has no consistency between distinct
singleton coordinates.
\paragraph{Mergers.}
Fix working costs, giving cost zero to all arcs bought so far,
including $A$, and original cost to the others.
At time $t$, initially zero, repeatedly buy a shortest
directed path of cost at most $t$ from one weak component
of $M$ to another, updating $M$ after every purchase. When
none exists, raise $t$ to the next merger threshold. At every
state at least one weak component remains. All weak components
still contain a terminal or the root, and every added vertex is
reachable within $M$ from the extended set $H$, by construction.
While two or more components remain, a minimum-cost simple
directed connecting path exists since $r$ reaches every vertex
of $G$. Each purchase strictly reduces the component count.
Thus a completed run exists and every such run ends at one component.

Write $a(t)$ for the component count on each saved half-open time
interval and set $a(t)=1$ elsewhere. Then $a(t)-1$ is an integrable
step function. With $t_{\rm final}$ the final time, put
\[
 D=\int_0^\infty(a(t)-1)\,dt
  =\int_0^{t_{\rm final}}(a(t)-1)\,dt .
\]
If purchase $j$ at time $t_j$ reduces the component count by
$\Delta_j\ge1$, summing the contributions of the drops gives
$D=\sum_j t_j\Delta_j\ge\sum_j t_j$. Each path costs at most its
purchase time, so their total working cost is at most $D$.
The final drawing costs at most this total, since the initial
drawing and all closure arcs are free.

\begin{procedure}{Connecting a drawing with several origins}\label{alg:weak}
\begin{enumerate}
\item Start with $M=P$ at integer time $t=0$ and the fixed working
costs above. Add to $H$ and $M$ every vertex incident to $A$ after
gluing from which every vertex reachable in $A$, including itself,
has singleton value at least $b$. Close $M$ under $A$ by repeatedly
including each arc of $A$ with tail in $M$, together with its head.
\item While two or more weak components remain, find a simple directed
path in $G$ of minimum working cost $t'$ between distinct components,
considering both directions and allowing intermediate vertices of $M$.
If $t'>t$, save the pre-purchase drawing with the interval $[t,t')$
and advance $t$ to $t'$. Otherwise save nothing and leave $t$ unchanged.
Add the path with its endpoints, close $M$ under $A$ again, and
update the weak components.
\item Sum the saved durations weighted by the number of weak components
of each saved drawing in excess of one. If this sum $D$ is at most
$75B$, return the final drawing. Otherwise output the saved drawings
with their intervals and $D$, and form the inequality proved below.
\end{enumerate}
\end{procedure}

Fix a completed run with the working costs above and a pruned
feasible out-tree $O$ of original cost $c(O)\le B$ as in
Section~\ref{sec:reverse7}. Consider any saved open step $(t_0,t_1)$
of positive duration with pre-purchase drawing $M$. We have
$r\in V(M)$. Write $a\ge2$ for the current weak-component count.
Call the components colors. Each nonroot color $S$ contains a terminal.
Choose any such terminal and charge $S$ on its simple directed route
from $r$ in $O$. Take the passage from the last vertex
of $M$ outside $S$ to the next vertex of $M$. It is nonempty,
with no internal vertex in $M$, and all visits to $M$ strictly after
its start are in $S$. Its working cost is at least $t_1$, the
minimum connecting cost, hence at least $t$ throughout $(t_0,t_1)$.

Split $O$ at all current vertices of $M$, with a separate piece
per departure arc up to the next visits to $M$ on the branches.
Each piece includes its departure arc and all arcs reachable in
$O$ from its head while avoiding $M$ up to the tail of each such
arc. These pieces partition the arcs of $O$ by their last departure
from $M$, since $r\in V(M)$. Charge $S$ to the unique piece
containing its passage. This piece is long throughout the step,
meaning that its working cost is at least $t$.

Count long pieces on each saved open step and set the count to zero
elsewhere. This is an integrable step function on $[0,\infty)$.
Its integral is the sum over the saved steps and is at most the
working cost of $O$, hence at most $c(O)$.
Distribute a unit per such piece among its arcs in proportion
to working cost. For a fixed positive-cost arc its piece
only refines as $M$ grows. Its cost throughout the times it
contributes is therefore at least the supremum of those times.
Integration charges each arc at most its cost.

\paragraph{A triangulation in each face.}
For any arc set $A$ and any $A$-closed drawing $M$ whose weak
components all contain a terminal or the root, cut at $F$ and
draw $M$ in the disk. Color all boundary vertices at vertices of
$F$ in $M$ by their weak component in $M$, as singleton disk
components if necessary. Each disk component meets
the boundary by its connection on gluing to a terminal or the
root. Use the visible sectors and gaps of Section~\ref{sec:gaps}
in any interior face $D'$ of $M$ together with the disk boundary
having at least one visible sector. If there is only one, all
boundary vertices form the unique gap. A disk component facing
$D'$ at a colored gap has all its boundary vertices in that gap. Indeed
paths in this component separate its different intervening
boundary intervals, so all visible sectors lie in a single
one. A directed path of $A$ in the cut disk starting at a boundary
vertex in a colored gap and ending at a boundary vertex can end only
in the same gap. To reach a different gap it would have to
meet the frontier component and would then stay in that disk
component by closure, since there are no intermediate boundary vertices.

Return to the fixed witness paths and the saved drawing $M$.
Take the portions of $A$ outside $M$ in $D'$, ending each
arc first meeting $M$ at a new leaf. Use a separate leaf per
incidence even at a common contact.
A path of $A$ in the disk between two different gaps
starts at an accessible uncolored boundary vertex. Up to its first
new leaf or sink it stays in the open face. That attachment
belongs to the target gap, since a path once in $M$
remains in its disk component. Every nonboundary vertex
of the remaining network has a path to a sink or new leaf,
by following a witness path on which it lies.

Use the polygon of the boundary walk of $D'$, with at least three
corners, inserting empty sides if necessary. The interior of
this polygon maps homeomorphically onto the open face. Only
boundary points are identified in restoring the drawing. Give every
uncolored boundary vertex and every leaf a distinct short side and
give each colored gap a representative side on its frontier.
These sides occur in consecutive groups, one group per
gap. They are inserted at the corresponding vertices,
respecting incidence order, with distinct designated
corners for the attachments. One can insert extra empty
sides to keep these corners distinct. Retain every edge occurrence on the walk, including the edges of
$F$ along visible sectors even when no boundary vertex intervenes. Traversal
of such an edge, when permitted, uses a separate arc in the disk.
Insert extra sides only at vertex occurrences. Upon restoration
we collapse them there, keeping separate approach directions for
incident diagonals and open triangles. Thus a triangle can become
a digon or a monogon. At each new leaf on a colored frontier leave
a small interval of the same color on both sides of the leaf.
This convention applies also when the frontier is a single marked
boundary vertex.

\paragraph{Corners.}
For each corner occurrence $z$ of the polygon fix the following
convention before drawing the diagonals.
Keep the frontier of each colored gap, its leaves and
representative side in one consecutive block. Put each
attachment corner next to its own side. Insert spacer sides
before triangulation so each gap block is a proper arc and all
corners of different gap blocks are distinct.
For an occurrence in a colored block specify that gap
and let $r_z$ be any boundary vertex of its frontier
piece in the gap. At the designated attachment corner of a true
uncolored boundary vertex take its singleton gap and the boundary
vertex itself. At an occurrence outside the colored blocks and
without an attachment, specify neither gap nor boundary vertex.
This includes a corner at a colored vertex lying on a
visible sector with no gap there. Its color is still available
for access from its incident triangles. For any diagonal, whenever a gap is
split between the two sides, it is colored and specified
at a splitting end. Each specified gap, on the side containing
its position, is next to its end. If both ends have the
same colored gap, one side has no other gap.

In the part of $A$ inside this polygon, choose a forest
directed towards the sinks and new leaves. For example, take
one outgoing arc from each internal vertex decreasing
the number of hops to such an attachment. Leave the boundary
sources as singletons. Each tree, called a cell, touches
the polygon at one attachment. Contract it to the designated
corner there. The remaining edges give a noncrossing
graph on polygon corners. Include all its chords between distinct
nonadjacent corners in a triangulation, discarding loops, boundary
sides and duplicate copies. The triangulation is a maximal set of
pairwise noncrossing diagonals, empty for a triangle.
This is possible since edges with alternating ends could
not have been drawn disjointly in the polygon.

Each diagonal now has the following property. Any undirected walk
of the residual network joining attachments whose short
sides are on opposite sides of the diagonal visits a vertex of the
cell at one of its ends, possibly one of the attachments.
Otherwise its contraction would be
a walk in the noncrossing graph avoiding both ends and
joining corners strictly on opposite sides. A corner with
no designated attachment has no cell.

Associate a vertex $u$ with each cell. For a true source
or sink use the corresponding vertex of $F$. For a new leaf
use the last vertex before the leaf on its unique incoming
arc. It lies outside $M$. A path in $A$ starting at a true
source and meeting the cell before or at its attachment
can reach $u$ in $A$. Indeed from its first contact it can
follow the cell towards the attachment, stopping before
the new leaf when the attachment is such a leaf. If it meets the cell only at
the leaf it has just passed through $u$.

Restore the vertex occurrences, retaining as $J$ just
$F\cup M$ and the diagonals. The residual cells and
their edges served only to choose the triangulation.
Triangulate faces without visible sectors arbitrarily.
The face walks have length at most three, since collapsing
extra sides can only shorten them. Loops, parallel edges
and repeated vertex occurrences are allowed.

\paragraph{Two missing pairs across a diagonal.}
Use a diagonal $xy$ in a polygon with visible sectors.
Give each gap a position in the middle of its representative
side or of the side for its single uncolored boundary vertex.
The two sides of the diagonal thus give two ordered lists of
gaps, oriented from $x$ to $y$ and from $y$ to $x$ respectively.

At an uncolored end test the pointer path up to but excluding
its first colored vertex. At a colored end with a cell ending at a new leaf
use the test of $w(u)$ for that cell's associated vertex $u$.
No test is needed at any other colored end. These tests, summed
with multiplicity, have total value at most $2b$. They detect visits to the uncolored
endpoint paths, and also any contact of $O$ with an endpoint
cell outside $M$, since contact permits continuing in $A$ to
the associated vertex. At a new leaf with no other vertex
of its cell, a path to the leaf passes through the associated
vertex on its last arc.

For either end $z$ of the diagonal let $E_z$ consist of all true sources in the
polygon with a directed path in the residual network
meeting the cell at $z$ before or at the first sink or new leaf
reached after departure.
Include the source itself in the case of a source cell.
The set is empty if no cell is designated there.
Each $p\in E_z$ has a directed connection in $A$ to the
attachment at $z$, with an important property. Contact by
$O$ at any point of that connection, except possibly the
last point at a colored leaf, triggers the endpoint test.
Indeed take a prefix up to the cell and continue in its
in-tree, or use the incoming arc when the new leaf is its entire cell.
The entire connection before the leaf can reach the
associated vertex. In the colored case extend the connection
geometrically in its piece of $M$ from the leaf to $r_z$.
Consequently the resulting curve from $p$ to $r_z$ is
a barrier for any connected drawing in $O$ avoiding the
color of $z$ and not triggering its test. In the true boundary vertex
case the same conclusion holds with no color condition.
For two distinct sources of $E_z$ there is also a connection
between them that avoids $M$ altogether. Join their prefixes
at or before the associated vertex. A true sink of degree
one can be avoided by joining at its predecessor.
Contact with this connection always triggers the test.

Trim both lists of gaps as follows. On each full side list,
simultaneously at both ends $z\in\{x,y\}$,
remove the endpoint gap, if specified and present there,
and remove every gap up to and including the last gap with a source
of $E_z$ encountered on that side when scanning from $z$.
The unions of original boundary vertices of the surviving gaps
on the $x$-to-$y$ and $y$-to-$x$ sides are the middle intervals
$U,V$, respectively. Empty middle intervals are allowed.

In Figure~\ref{fig:trim}, trimming at $x$ past a source $p$
discards position $a$. Position $b'$ survives on the other side.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
 \draw[deep,semithick,rounded corners=12pt] (0,-1.12) rectangle (10.8,1.12);
 \draw[muted,dashed,thick] (0,0) -- (10.8,0);
 \draw[bluetree,very thick] (3.4,1.12)--(7.45,1.12);
 \draw[bluetree,very thick] (3.4,-1.12)--(7.45,-1.12);
 \node[bluetree,above] at (5.4,1.12) {$U$};
 \node[bluetree,below] at (5.4,-1.12) {$V$};
 \node[dot,label=left:$x$] at (0,0){};
 \node[dot,label=right:$y$] at (10.8,0){};
 \draw[sea,thick] (2.83,1.12) to[bend left=19] (0,0);
 \node[dot,label=above:$p$] at (2.83,1.12){};
 \node[dot,label=above:$a$] at (1.1,1.12){};
 \node[dot,label=below:$b'$] at (4.65,-1.12){};
 \draw[redtree,thick,densely dotted] (1.1,1.12)--(4.65,-1.12);
 \node[sea] at (1.24,-.59) {barrier};
 \node[muted,above] at (7.04,.05) {diagonal};
\end{tikzpicture}
\caption{Trimming at the end $x$ of a diagonal, shown with one
source $p$ and one boundary position per gap. The green curve
joins $p$ to the frontier at $x$. Every curve from a discarded
position $a$ to a surviving position $b'$ on the other side
meets it. The dashed diagonal specifies the division into sides.
It need not be an arc of the input.}
\label{fig:trim}
\end{figure}

Here is the point of trimming. Fix an out-tree $O$ rooted at $r$,
spanning $T$, pruned to $F$ and of working cost at most $B$.
This includes both the original tree and $O_F$. Evaluate the
endpoint tests on $U_O$, the vertices reachable from $r$ in $O\cup A$.
Suppose two gap positions on opposite sides are connected by
directed routes in $O$ to private boundary sinks in these gaps.
Start either at a common vertex in the open face outside $F\cup M$,
or along a common open arc of $O\setminus M$ in the face, proceeding
from its head. The routes may leave the polygon in the original
disk, but have no strictly intermediate boundary vertex. Suppose
further that neither route meets any color at $x,y$ from the common
vertex or arc head onward (excluding the arc's tail), and neither
endpoint test is positive on $U_O$. Then one boundary vertex lies
in $U$ and the other in $V$.
Indeed a boundary vertex in an endpoint gap would already require
meeting its frontier or causing the test at its boundary vertex
to be positive.
A boundary vertex cut off by a source $p\in E_z$ must be separated
from the opposite boundary vertex by the connection $p$ to $r_z$,
by alternation on the original disk boundary. Equality
with $p$ triggers the test as well.
If $p$ is itself the true source at the endpoint, the connection
to $r_z$ has length zero. In that case its singleton gap is next
to the end and there is no strictly separated position. Only the
direct test at $p$ is needed. The assertion applies
also to one nonempty directed path of $O$ in the cut disk joining
a true uncolored source visible in the polygon to a boundary sink
in an opposite gap, with no strictly intermediate boundary vertex
and avoiding the colors at $x,y$ at every vertex. Use a common
interior point on its first arc. This use of a curve extended through the
endpoint color is why we will allow a projected route to
end at that color as soon as it is available.

If either middle interval is empty we use no further tests.
Otherwise there are two intervening intervals of full gaps,
one around each end $z$, containing its gap when specified
and all of $E_z$. In each such interval remove the closed
span of $E_z$ if nonempty. If $E_z$ is empty, simply cut
the order there between the two original lists, using
the representative position to assign a split gap.
We obtain two disjoint intervals $I_U,I_V$ containing
$U,V$ respectively. Any path of $O$ in the disk from a removed
span to $U$ or $V$ triggers the corresponding endpoint test.
This follows from the connection between the extreme sources
of the span and alternation, or directly at an extreme.

When both middles survive, a source originally on the side
of $V$ can be retained in $I_U$ past an end only when the
deleted span there is wholly on the $V$ side. Such a source
lies between that end and the nearest deleted source on that
side. With no deletion there is no such transfer.

When both $U$ and $V$ are nonempty, both pairs
\[
                         (I_U,V),\qquad (I_V,U)
\]
consist of nonempty disjoint cyclic intervals and are missing in $A$.
To see this consider a directed path in $A$ in the cut disk from
$I_U$ to $V$. Its source belongs to an uncolored singleton
gap, since a path leaving a colored gap cannot reach a
different gap. If the source is on the original side of
$U$, the first sink or new leaf reached after departure lies
on the opposite side, since the target belongs to a gap wholly in $V$. The cell
property of the triangulation puts the source in $E_x$
or $E_y$, impossible. Otherwise the source has been
included in $I_U$ past an end $z$ on the side of $V$.
There is a $p\in E_z$ farther along that side before $V$.
The path to $V$ must meet the connection from $p$ to
$r_z$. It cannot meet the extension inside $M$ or even
the colored leaf. After doing so it would stay in that disk
piece, whereas $V$ omits its gap. At any earlier meeting
it can follow the directed connection to the cell, making
its own source a member of $E_z$, again impossible.
Indeed it cannot have already entered $M$ before such
a meeting outside $M$, by closure. This proves the claim
in both directions.

When both middle intervals are nonempty use the tests for the two
missing cyclic pairs, each of value less than $d=3/50$. Otherwise
use neither. In either case the total value with both endpoint
tests is at most $2b+2d$ per diagonal.
The lists require only
reachability and scans of the orders.

\paragraph{Choosing a common starting region.}
Fix a tree $O$ as in Section~\ref{sec:reverse7}. In each polygon call a diagonal open if
one of its tests is positive on $O$ and closed otherwise.
Evaluate endpoint tests on $U_O$ and test missing pairs for
$m_O(I,J)>0$. Sectorless faces have no tests and no open
diagonals. In the tree
dual to the triangulation contract the edges of open
diagonals. Its nodes are regions in which one can travel by
crossing only open diagonals. A region has access to a color
if one of its triangles has a corner on that color, or a
side representing one of its colored gaps. At a colored
corner the route can end there by approaching within the
triangle. For an uncolored boundary vertex access means incidence with
its designated short side by one of the region's triangles.

All charges of one long piece share the open first arc outside $M$
and hence an opening face polygon (in the adjacent narrow corridor
if the arc belongs to $F$) and a boundary source $s$, the
last departure from $F$ at or before this arc in $O$.
A sectorless opening face has its entire boundary in a single
color of $M$ and permits only its own color.
Otherwise, for each charged color $S$ consider the first
visit to $F$ at or after the head of this common arc, at a private
boundary sink with no strictly intermediate visit to $F$. Its gap
position is the destination for this move. A colored gap has color
$S$ by the choice of the last exterior passage, and its representative
side is the destination. If the gap is uncolored, the destination
is its true boundary vertex at its designated short side.
In either case we may stop early at any occurrence of
$S$. All visits to $M$ after the common open arc on this
route are to $S$.

There is a region serving all these destinations, where
serving means access to the destination or to its charged
color. If not, at every node of the contracted dual tree
choose an unserved destination and point to the next node
on the path to its position. This gives a pair of nodes
pointing at each other across a closed diagonal. The two
chosen positions are on opposite sides. Neither charged
color occurs at an end of the diagonal, since both nodes
have access to its colored ends. Thus the actual routes
from the common arc avoid the endpoint colors. By trimming
the two targets are in $U,V$. The common source $s$ cannot
be in either deleted span without triggering a test. But
the private departure at $s$ specifies a single tree in the
disk. If $s$ lies in $I_U$, this tree has a target in $V$,
so the test for $(I_U,V)$ is positive. If $s$ lies in $I_V$, it has
a target in $U$, so the test for $(I_V,U)$ is positive. Both cases
contradict closure of the diagonal.

Start the curves, one per charged nonroot color $S$, at one point
inside any triangle of such a common region. Travel between adjacent
triangles across open diagonals to their destinations or charged colors.
After an uncolored destination, continue at the same vertex of $F$
with the true source of the next disk tree of $O$ along the route to
the chosen terminal. Enter the face with visible sectors containing
the outgoing arc at its designated short side. The region of any
triangle incident to this side serves the next destination (the gap
position of the next visit to $F$) or the charged color. This holds
for every uncolored true source whose incident arc starts a directed
walk in $O$ to the chosen terminal of $S$ with all visits to $M$
in $S$. Otherwise the first closed diagonal toward that
destination separates the true source and target, and
neither endpoint is of the charged color. The one-route
trimming assertion puts them in opposite middle intervals,
again triggering a missing-pair test. Continue until the
color is reached at a corner or colored-gap representative side of
color $S$, at latest at the chosen terminal.
Thus every curve stays off $F\cup M$ before its end except
at actual visits of its charged route in $O$ to uncolored vertices
of $F$, hence vertices in $U_O$. It crosses only diagonals in faces
with visible sectors and with a positive test on $O$. As usual, the curves can intersect each
other, and the polygon collars preserve all choices on
restoring the vertices.

\paragraph{Counting by deletion.}
Take spanning trees of the colors in $M$ and add the pointer
edge of each uncolored vertex of $F$, stopping pointer paths
at the first color. This gives a spanning forest with one
color per tree. Contract the forest
in $J$. The connected plane multigraph on $a$ roots still
has face lengths at most three, since each contraction of
a nonloop edge only removes its occurrences. Distinguish
a spanning tree of surviving original edges, possible since
$F\cup M$ was connected. Delete monogon loops and one edge
of each digon bounded by distinct edges, always keeping the
distinguished tree. Connectivity and the length bound persist.
With at least three colors the result has $3a-6$ edges by Euler's formula,
since a face bounded by a single edge traversed twice alone
would require both endpoints to have degree one. With just two colors keep only the distinguished edge.

Lift the retained edges with the full forest. Mark each
retained edge crossed by any projected curve, or having an
end whose forest path to its color has an uncolored vertex
visited by any curve. A retained original edge cannot be
crossed. Use a pointer path test for each of its at most two
uncolored ends, for total value at most $2b$. For each diagonal use
the tests above, or none in a sectorless face where all ends
are colored and no moves occur. In total the number of marks
is bounded pointwise by a fixed list of query value at most
\[
       (a-1)\bigl(2b+2(2b+2d)\bigr)=(a-1)(6b+4d),
\]
by expanding the coefficients. The first term pays for the
distinguished tree. The second pays for at most $2(a-1)$ other
edges, allowing at most two endpoint tests and two missing-pair
tests per edge.

Delete all marked edges. The following bound holds for any subset
of retained edges marked for deletion. The lifted multigraph is
finite, weakly connected and of genus zero, with at least one
retained edge. Its spanning forest is loopless and acyclic, with no
parallel or antiparallel edges, one tree per color and a colored
vertex of every color. Contracting the forest maps each retained
endpoint to its tree's color and preserves genus zero. The successor
on each contracted face walk is the first return to a retained
dart along a lifted face walk, since each tree-edge contraction
just skips the two removed darts. Every lifted face contains a
retained dart because a forest alone does not separate the sphere
and at least one retained edge remains before deletion.
Thus before deletion each lifted face corresponds to a unique
contracted face sharing a retained dart. The tree-colors of its
incident vertices are exactly the colors of the at most three
contracted corners, since skipped forest segments stay in one
tree. The colors of its colored vertices are among them.

A merged-face group is a component of the old faces under dual
adjacency across marked retained edges. A group of $h\ge1$ faces
has used at least $h-1$ deletions, counting marked edges with both
sides in the group, and meets at most $3+(h-1)$ tree-colors and
hence at most that many colors of colored vertices. Indeed grow a
spanning tree of the group in the old dual graph. Across each
common edge two end corners are already accounted for, even
for a loop which repeats one corner name twice, so at most
one new color appears. An edge deletion not merging faces
adds no incident color since all vertices remain.

Prune pendant forest branches containing neither a colored
vertex nor an endpoint of an unmarked retained edge. This
does not merge faces or add incident colors. No projected
curve meets the remaining drawing before its end. It cannot
cross a remaining edge, and every remaining uncolored vertex
lies on an endpoint path of an unmarked retained edge. Thus
curves of the same long piece stay in their common starting
face until reaching their colors. Each color is charged
only once in $O$. Summing over occupied faces
gives at most three charges per long piece plus the total
number of marks, counting also pieces in sectorless faces.

Integrate this bound. If $L_t(q,m)$ denotes the fixed sum
of tests for retained edges at time $t$, the valid row is
\[
                    D\le3B+\int L_t(q,m)\,dt .
\]
The first term integrates the three charges allowed for each
long piece and uses the budget of $O$. The other term integrates
the tests paying for marked edges. The lists of tests depend on
the current drawings and the purchased paths, independently of
the choice of $O$. They are obtained by
polynomially many operations on paths, cyclic orders and
face walks. The merger thresholds have polynomial bit length
since costs stay fixed. The merger times are integers
bounded by the sum of all arc costs, so $D$ is an
integer at most $|V|C_*$, of polynomial bit length. At the query,
$\int L_t\,dt\le(6b+4d)D=24D/25$. The inequality integrates
the bound per step, and the equality substitutes $3/25$ and
$3/50$ for the two thresholds. If $D$ exceeds $75B$, the row
is violated by at least $(D-75B)/25\ge 1/25$, by integrality
of $D$ and $B$. Thus $g(m,q)=25(D-3B-\int L_t(q,m)\,dt)$ separates the
query. Each list has at most $10(a-1)$ terms and total duration is
at most $C_*$. Hence the slope has $\ell_1$ norm at most
$250|V|C_*$, and all coefficients are integers of the stated bit
length. Otherwise the merger cost is at most $75B$ as claimed.
\end{proof}
\section{Partial access to the interiors of paths}
\label{sec:radial9-links}
In this section only, abbreviate the tree $O_F$ by $O$,
and give the arcs of $A$ cost zero. We use natural logarithms.

For a finite set of positive indices $i$, let $K_i$ be disjoint
intervals of $F$ avoiding $r$, each
occupying at most two ordinary intervals of boundary vertices in the
order cut at $r$. We refer to each $K_i$ as a region.
A boundary vertex belongs to the region when its original vertex does.
Within each $K_i$ fix a nonempty
interval $Q_i$ in $F$ of hit value at least $b$. Give each index a
nonnegative integer score $L_i$ of polynomial magnitude. Let
$L_0$ denote their sum. Write $q_O$ for the actual hits of
$O$ on $F$. Its working cost is at most $B$ by
Section~\ref{sec:reverse7}.

\begin{theorem}\label{thm:radial9-links}
Use the setup of Sections~\ref{sec:model} and~\ref{sec:reverse7},
with nonnegative integer costs $c_e$, positive integer $B$,
$b=3/25$ and $A$ fixed as in Corollary~\ref{thm:disk-ranges}
at $d=3/50$. The boundary order is cut at a corner of $r$.
The query $q$ is given by a finite list of vertex sets containing
$T^+$ with nonnegative rational weights summing to one.
We can either separate the query or select a possibly empty set $I$ of
indices and buy one simple directed path in $G$ to a vertex of $Q_i$
for each $i\in I$, each starting at a vertex of $F$ outside
\emph{all} the selected $K_j$, $j\in I$. The working cost $P$ of
their arc union (zero on $A$, $c_e$ elsewhere) satisfies
\[
 \sum_{i\in I} L_i-P
 \ \ge\ \frac25L_0-\frac{7\log 15}{b}B.
\]
The bound integrates the savings from batches of paths after
retaining an independent set of indices. A separator is a rational
affine function $g$ on the distinct nonempty intervals of $F$
and singleton vertices outside $F$, with $g(q)\ge1$ and
$g(q_{U_{O_{\rm orig}}})\le0$ for every original pruned feasible
out-tree $O_{\rm orig}$ of cost at most $B$.
Writing $C_*=\sum_{e\in E}c_e$, the deterministic algorithm uses
time and space polynomial in the binary input length plus $B+C_*+L_0$.
The Euclidean slope norm and the bit lengths of all coefficients,
including the constant term, are bounded by fixed polynomials in
$|V|+|E|+B+C_*+L_0$, independently of query precision.
\end{theorem}

\begin{proof}
Ignore zero scores. Each served index $i$ has a purchased path
to $Q_i$ from a vertex of $F$ outside $K_i$. Put an arrow from
$i$ to $j$ if its origin belongs to $K_j$, with no arrow for
an exterior origin. An unserved index has no outgoing arrow.
Its weak component is a tree directed towards it. All other
weak components are called closed. New arrows can attach trees
to a closed component but can never join two closed components.

\paragraph{Forbidding three regions.}
For each remaining index $i$, forbid origins in $K_i$ and
also in the regions of the two highest-scoring vertices
at positive even distance from $i$ in its tree. Use all such
vertices if fewer, breaking ties arbitrarily. Call the union
$U_i$. These unions are disjoint since the trees are disjoint.

Each batch of paths has a common origin exterior to the
corresponding $U_i$ for every index it serves. Each undirected
cycle is directed, since its edges use up the one outgoing
arrow available at each vertex on it. All new arrows have
the same head, so a new odd cycle contains exactly one new
arrow $i\to j$. The vertex $j$ was at positive
even distance from $i$ in the old tree. As $K_j$ was allowed,
two other vertices were forbidden, each of score at least
$L_j$. They and $i$ form an independent triple. They were on
the same side of the old bipartition and the new arrow goes
to $j$. All three are now served, and further attachments
cannot destroy their independence.

At the end consider the underlying undirected simple graph induced
by served indices, with opposite arrows collapsed to one edge.
The batches of newly served indices are pairwise disjoint, all
scores are positive integers and the regions are pairwise disjoint.
Each component is a tree or has a single simple cycle. Write $W'$ for
the total score of the component under consideration. For a
bipartite component take the heavier side of any two-coloring,
worth at least $W'/2$. In an odd-cycle component let $m$
be the minimum cycle score. Remove a cycle vertex of score $m$
and find the heavier side of the resulting bipartition. Compare
that side to the saved independent triple and take the one with
larger score, breaking ties arbitrarily. This gives at least
\[
                \max\{3m,(W'-m)/2\}\ge 3W'/7 .
\]
Indeed the tail $i$ of the arrow $i\to j$ closing the odd cycle
lies on that cycle, so its score is at least $m$. All other cycle
vertices were already served in the old tree. The two forbidden
partners of $i$ in that batch, also already served, each
have score at least that of the head $j$, which is also on the
cycle. Thus the triple has score at least $3m$.
The first bound suffices for $m$ at least $W'/7$ and the second
suffices for smaller $m$.
Thus we can keep an independent set with at least $3/7$ of
the served score, having all its origins exterior to all its selected regions.

\paragraph{Buying a batch.}
The batch argument works for nonnegative real arc costs, positive
integer $B$, real $b>0$, positive integer scores, and pairwise
disjoint $U_i$ each consisting of at most three regions including $K_i$.
Write $R$ for the total remaining score. Continue while $R$
exceeds $49B/(3b)$, the threshold above which the saving below
is positive. For this iteration let $\lambda$ be $bR/(7B)$. Seek a disk out-tree
$Y$ with one source $s$ and a nonempty finite set of distinct
selected sinks, pruned to those sinks. Each selected sink $w$ must be in some remaining
$U_i$ with $s$ outside $U_i$. Require at most one selected
sink per ordinary interval of each constituent region, hence
at most six per index. Let $p_w$ be the cost of a shortest
continuation from the vertex of $F$ corresponding to $w$ to $Q_i$ in the
graph. Forbid infinite costs. Let $i(w)$ be the unique eligible
index for $w$. Seek a tree satisfying
\[
       \sum_{w\text{ selected}}(L_{i(w)}-\lambda p_w)
                       \ \ge\ 6\lambda c(Y).
\]
This test asks for enough total reward to pay for the tree
after allowing for six uses of a single index.
Maximize the left minus right side by the disk derivations of
Lemma~\ref{lem:derivation}. For each fixed source, add the
displayed rewards at leaves, charge the displayed cost on
arcs, and forbid consecutive selected sinks in the same
ordinary interval of a constituent region. This suffices
since every eligible interval avoids $s$ and hence is still
consecutive in the order cut at $s$. The derivations
represent every tree, and conversely reconstruction preserves
the selected sinks without increasing cost.

If no such tree exists, every out-tree $O$ rooted at $r$
of working cost at most $B$ satisfies
\[
 \sum_{i\ \mathrm{remaining}} L_i q_O(Q_i)
                        \le \lceil bR\rceil-1.
\]
First prune $O$ to the vertices of $F$ that it reaches. This
preserves all hits on $F$ and cannot increase cost. For each hit
take a route in the pruned tree to $Q_i$. After the
last vertex of $F$ outside $U_i$ mark the next visit to $F$.
These are distinct sinks of the trees obtained by splitting
$O$ at $F$. Prune each tree to its marked sinks and ignore
empty ones. The
resulting trees obey the selection rules, with total cost at
most $B$. The continuations in $O$ after the marks have
total cost at most $B$ as well. On any arc of a continuation
the last visit to $F$ on the path in $O$ up to its tail belongs to its own $U_i$.
Since the $U_i$ are disjoint, these continuations are
arc-disjoint. Summing the strict failures shows that the
total hit score is less than $(6+1)\lambda B=bR$,
by the bounds on the two costs and the definition of $\lambda$.
This is also true with no hit. The hit score is integral,
giving the displayed inequality. At our query its left side
is at least $bR$, so for $b=3/25$ the margin is at least $1/25$
since $R$ is integral. Multiplying the left minus right side by
$25$ gives the claimed separator, since $O_F$ has the same hits
on $F$ as $U_{O_{\rm orig}}$. Its slope has $\ell_1$ norm at most
$25L_0$ and its integer coefficients have magnitude at most $25L_0$.

On success drop only sinks with strictly negative reward and
prune $Y$ to the remaining sinks, obtaining $Y'\subseteq Y$.
At least one sink can be kept, since the right side
is nonnegative. Serve each represented index $i$ by using
its cheapest selected continuation, of cost $p_i$. Write
$\Delta$ for the score of these distinct indices.
The six-sink bound and nonnegative rewards give
\[
 6\lambda c(Y')\le 6\lambda c(Y)\le 6\sum_{i\ \mathrm{served\ now}}(L_i-\lambda p_i).
\]
The tree passes the reward test and each represented index
contributes at most six times the reward of its cheapest
continuation. Dividing by $6\lambda$ and moving the continuation
costs to the left gives
\[
 c(Y')+\sum_{i\ \mathrm{served\ now}}p_i\le
 \Delta/\lambda=7B\Delta/(bR),
\]
by the definition of $\lambda$. The union cost is no greater.
Project the tree path to each chosen sink back to $G$ and append
its cheapest continuation. Deleting cycles gives a simple directed
path to $Q_i$ from the vertex of $F$ corresponding to $s$.

\begin{procedure}{Buying paths into selected intervals of $F$}
\label{alg:links}
\begin{enumerate}
\item Use the above inputs with $b=3/25$, positive integer $B$,
zero working cost on $A$ and nonnegative integer costs elsewhere.
Keep parallel copies of the arcs of $F$ in its cut disk, with the
boundary order cut at a root corner. Ignore zero scores. Start
with all positive-score indices unserved, no arrows and no saved
triples. While the remaining total score $R$ exceeds $49B/(3b)$, perform
the following steps.
\begin{enumerate}[label=(\alph*)]
\item For each remaining $i$, compute $U_i$ from the current arrows
by combining $K_i$ with the regions of the two highest-scoring
positive-score vertices at positive even distance from $i$ in its
tree (all such vertices if fewer, breaking ties arbitrarily).
Set the reward multiplier $\lambda$ to $bR/(7B)$ for this batch.
\item For each boundary source $s$ maximize total leaf reward less
$6\lambda$ times charged tree cost over complete derivations of
Lemma~\ref{lem:derivation} in the order cut immediately after $s$.
Forbid consecutive selected sinks in the same ordinary interval of
a constituent region of any remaining $U_i$. Require at least one
selected sink, each with $w\in U_i$, $s\notin U_i$ and a finite-cost
continuation to $Q_i$ for some remaining $i$. If no source
allows a nonnegative objective, return the separating inequality
$\sum_{i\ \mathrm{remaining}}L_iq_O(Q_i)\le\lceil bR\rceil-1$.
\item From an optimal derivation of nonnegative objective reconstruct
a pruned tree $Y$ without increasing cost or changing the selected
sinks and their indices. Discard only strictly negative-reward sinks.
For each represented index keep a cheapest continuation, recording
the projected tree path followed by that continuation to $Q_i$.
Mark these indices served. If the common origin lies in $K_j$ for
a positive-score index $j$, add $i\to j$ for each newly served $i$.
Otherwise add no arrow. Whenever an odd cycle forms, save the
independent triple consisting of the tail $i$ of its new arrow and
the two partners forbidden for $i$ in this batch.
\end{enumerate}
\item In each component of the undirected simple graph induced by
served indices take a heavier side of a bipartition if one exists.
Otherwise remove a minimum-score cycle vertex, take a heavier side
of the resulting bipartition and choose the heavier of that side
and the saved triple in the component. Break ties arbitrarily.
Return the union $I$ of these sets and the recorded routes for
its indices, with cycles deleted.
\end{enumerate}
\end{procedure}
Each successful batch removes at least one index. The independent
set computation only uses paths in trees, two-coloring and the
triples saved when odd cycles form. Pruning unneeded paths from
the final union cannot increase the cost.

\paragraph{Net saving.}
Summing gives a net saving of at least
$\sum\Delta(3/7-7B/(bR))$. These are right-endpoint
rectangles for the nondecreasing function
$f$ given on positive arguments $x$ by the positive part of
$3/7-7B/(bx)$, with value zero at the origin. The stopping
threshold makes $f$ zero on the remaining interval.
For a positive total score the
net saving is therefore at least
\[
 \int_0^{L_0} f(x)\,dx
 \ \ge\ \int_{L_0/15}^{L_0}\left(\frac37-\frac{7B}{bx}\right)dx
 \ =\ \frac25 L_0-\frac{7\log 15}{b}B.
\]
The inequality restricts the range and drops the positive part.
The constant term then integrates to two fifths of $L_0$, and
the reciprocal term gives the logarithm of the ratio of the
limits. If the total score is zero, the empty purchase suffices.
\end{proof}

\section{Two ways to save a constant fraction}
\label{sec:constant10-pack}

Return to the original tree $O$ of
Section~\ref{sec:reverse7}, keeping the same hit threshold $b$
of $3/25$.
We first record what happens once we have bought a connected
drawing reachable from a set of origins.

\begin{lemma}\label{lem:weak10-two}
Let $H$ be a vertex set containing $T^+$, with a connected
purchased drawing containing $H$ in which every vertex is
reachable within the drawing from some member of $H$. For each $h\in H$ let
$Q_h$ be a nonempty interval in $F$ ending at $h$ (possibly $\{h\}$), or the singleton
$\{h\}$ if $h$ is outside $F$, with all its
internal arcs already bought and with hit value at least $b=3/25$.
Then we can reach all terminals from $r$ at additional cost
(excluding all previously bought arcs, including $A$, the drawing
and the internal arcs of all $Q_h$) at most
\[
                63.63B/b=530.25B,
\]
by substitution of the hit threshold, or separate the current
query. A separator is a rational affine function on the distinct
second-search hit coordinates of nonempty intervals and vertices, of
value at least one at $q$ and nonpositive at $q_{U_O}$ for every
original pruned feasible out-tree $O$ of cost at most $B$.
Its Euclidean slope norm is bounded by a fixed polynomial in
$|V|+\sum_e c_e$, independently of query precision. The algorithm
is deterministic and takes time polynomial in the binary input
length, including the graph, subgraphs, origins and rational
query, plus the nonnegative integer costs and positive integer $B$.
\end{lemma}

\begin{proof}
For each vertex $v$ of the drawing fix an origin $h(v)$
in $H$ and a directed path from this origin to $v$ in the drawing. Give
all purchases cost zero, including bought arcs outside
the drawing. Start with $O\cup A$ and its reached vertices $U_O$ and
extend each hit on $Q_h$ to $h$ by the purchased suffix.
Append the fixed paths from the reached origins. In the union of
$O$ and all purchased arcs, take a search out-tree spanning every
vertex reachable from $r$ and prune it to the reached vertices of
the drawing.
These operations preserve reach at each such vertex and
the working cost is at most $B$. Thus the new reach indicator
of $v$ dominates the hit indicator in $U_O$ of $Q_{h(v)}$
pointwise. Use a geometric spanning tree of the drawing
as the tree along which we cut and apply Theorem~\ref{lem:supplied9} with
the hit on $Q_{h(v)}$ as $\ell_v$ and the threshold $b$ as
$\beta$. The augmented tree
can be fixed once per original $O$ before the local
search starts. No upper bound on its hits is needed.
\end{proof}

\subsection{Partitioning the current tree}
For accounting on $F$, use the \emph{original rounded costs}
of this iteration, before making any purchases free. This applies
to $W$, all prefix sums, and all savings. If an already purchased
red arc is charged again in an upper bound, the true cost can
only decrease. Paths outside this accounting use the indicated
working costs.

Name each red edge by its head and sum costs using these names.
Order the vertices of a descending branch from the root toward
its leaf. For vertices $x,y$ in this order let $F[x,y]$ be their
path, including both ends. A parenthesis instead of a bracket
omits that endpoint. The cost assigned to a set of vertices
counts exactly the arcs with heads in that set, including the
arc entering its first vertex when present.
Call a nonroot vertex special if it is branching or a leaf in $F$.
We will select vertex-disjoint parts, possibly leaving some vertices
unassigned. Unless explicitly shortened, a part with top $x$ follows each descending branch through
the first vertex $y$ for which $F[x,y]$ has hit value at least
$b$, including this stop $y$.
Such a stop exists because leaves are terminals. In particular, the
prefix strictly before the stop has hit value less than $b$.
We arrange that between successive special vertices, excluding the
upper one and including the lower one, at most two part tops occur.
The same bound holds starting at the root.

Start the following procedure at each child of the root. At a fresh
start $x$ let $v$ be the first special vertex at or below $x$ along
the unique chain up to that vertex. If the hit value of $F[x,v)$ is below $b$, select the
part with top $x$ and restart at the children of its stops.
This part contains $v$ since it could not have stopped earlier.

Otherwise write $a$ for the parent of $x$ and let $l$ be the
last vertex strictly before $v$ on this chain for which $F[l,v]$
has hit value at least $b$. Such a vertex exists because $F[x,v)$
already meets the threshold. By maximality the open interval
$F(l,v)$ has hit value below $b$. For $i$ on $F[x,l]$ let $p_i$
be the sum of costs with heads in $F[x,i]$. For each ordered pair
of vertices $s,t$ on $F[x,l]$, including coincident vertices,
consider $F[s,t]$ as a possible first interval. Record the path
$F[a,v]$ with score $L$ given by
\[
 L=\max_{\substack{x\le s\le t\le l\\ q(F[s,t])\ge b}}
                   \min\{p_s,p_l-p_t\},
\]
where we maximize the smaller of the two savings and use zero for
an empty maximum. The left end must be at or below $x$. The right
end must follow the left one or coincide with it. It cannot pass
$l$, the end of the prefix. The hit threshold makes the interval usable. For a positive score, fix a maximizer. The two steps from $a$ to $t$ and from $t$ to $v$ then have cost
at least $L$ each after excluding the internal edges of their
respective intervals $F[s,t]$ and $F[l,v]$. In particular the edge
entering an interval still counts. The vertex $t$ precedes $l$
strictly, since the second saving is positive.

Figure~\ref{fig:steps} shows the two steps in the positive case.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
 \draw[deep!13,line width=9pt,line cap=round] (2.5,0)--(4.6,0);
 \draw[deep!13,line width=9pt,line cap=round] (8,0)--(10.45,0);
 \draw[arc,redtree,very thick] (0,0)--(2.5,0);
 \draw[arc,sea] (2.5,0)--(4.6,0);
 \draw[arc,redtree,very thick] (4.6,0)--(8,0);
 \draw[arc,sea] (8,0)--(10.45,0);
 \foreach \x/\name in {0/a,2.5/s,4.6/t,8/l,10.45/v}{
 \node[dot,label=above:$\name$] at (\x,0){};}
 \node[sea,below] at (3.55,-.10) {first interval};
 \node[sea,below] at (9.23,-.10) {second interval};
 \node[redtree,below] at (1.18,-.1) {cost at least $L$};
 \node[redtree,below] at (6.3,-.1) {cost at least $L$};
 \draw[decorate,decoration={brace,amplitude=4pt}] (0,.61)--(4.55,.61)
 node[midway,above=4pt]{first step};
 \draw[decorate,decoration={brace,amplitude=4pt}] (4.65,.61)--(10.45,.61)
 node[midway,above=4pt]{second step};
\end{tikzpicture}
\caption{The two steps of a path with positive score. We can
afford to keep the arcs internal to both shaded intervals.
Deleting either red segment saves at least the score of the path.
The last vertex of either interval can be reached from any hit
on that interval.}
\label{fig:steps}
\end{figure}

Take the first vertex $y$ of $F[x,l]$ for which $p_y$ exceeds
$L$, using $x$ itself when $p_l$ vanishes. Such a choice is possible
since $2L\le p_l$, as the two savings are disjoint in that prefix.
Select the part with top $y$. Stop at the first vertex $z$ of
$F[y,l]$ for which $F[y,z]$ has hit value at least $b$, or at
$l$ if no such vertex exists. This shortening preserves the
strict bound on the prefix before the stop.

Skip the vertices in $F[x,y)$ and $F(z,l]$. The former cost at
most $L$ by choice of $y$. So do the latter, since otherwise
$z$ would precede $l$ and $(y,z)$ would be a feasible pair with
both savings strictly larger than $L$. Restart at the child of
$l$ toward $v$. The open interval $F(l,v)$ has hit value below
$b$, so the next part contains $v$. Thus at most two tops lie
on this chain, even if a previous part covered its beginning.

Write $Z$ for total cost of selected parts and $L_0$ for the sum of
recorded scores. The recorded paths have disjoint edges and no
interior branches or terminals. All skipped costs have been accounted
for, so
\[
                           W\le Z+2L_0.
\]
Each cost outside the parts belongs to one of the two skipped
intervals of a recorded path, each charged at most its score.
All choices can be made by scanning the branches and enumerating
pairs of endpoints. Both the scores and their sum are bounded
by the cost of the current tree.

\subsection{Routing marked vertices to terminals}
\begin{lemma}\label{lem:constant10-branches}
Use the setup of Sections~\ref{sec:model} and~\ref{sec:reverse7}
with a finite loopless planar multidigraph $G=(V,E)$, a genus-zero
rotation system and the cut-disk order along the current pruned
feasible $F$ using a narrow corridor per arc. All vertices are reachable
from $r$, terminals are private leaves with zero-cost incoming arcs,
the original rounded costs $c_e$ are nonnegative integers, and $B$
is a positive integer. Let $W=c(F)$ and $C_*=\sum_e c_e$.
For valid queries $m,q$, with $A$ fixed at $d=3/50$ and $c(A)\le202B$,
the parts selected at $b=3/25$ of total cost $Z$ give a feasible
solution of working cost excluding $A$ at most
\[
              W-Z/5+(75+530.25)B
\]
or a separating inequality. As in Theorem~\ref{thm:guard10-projected},
this is a rational affine function on the distinct joint coordinates,
of value at least one at $(m,q)$ and at most zero at $(m_O,q_{U_O})$
for every pruned feasible out-tree $O$ with $c(O)\le B$.
Its Euclidean slope norm is bounded by a fixed polynomial in
$|V|+|E|+C_*$ independent of $A$ and query precision. The deterministic
time and space are polynomial in the binary input length plus $B+C_*$.
\end{lemma}

\begin{proof}
Fix a part and one of its stops $x$. On every branch descending
from $x$ mark the first vertex $h$ at or below $x$
for which $F[x,h]$ has hit value at least $b$. Associate $F[x,h]$ with
this marked vertex. The interval may be the singleton at $x$.
Repeat for all stops of all parts. On each branch the vertex marked
for $x$ occurs by the stop of the next unshortened part, if any,
by monotonicity.

We give each part one of five colors, so that within each color
all associated intervals have their internal edges outside the parts of that
color, and each marked vertex has a descending path to a terminal using
only edges outside those parts. Process the tree downwards.
When assigning a color at a part top, start tracking that color
along every descending branch until its marked vertex there.
Once a marked vertex is reached, keep tracking its color down just one
path to a terminal. While tracked, the color may not be assigned
to a new part on the path. The marked vertex itself is processed after
any new assignment at its vertex.

At each fork we show that every child can inherit at most
three tracked colors. The root passes none. Assuming this bound
at the start of a chain, we can always accommodate its at most
two new assignments. At the next fork $v$ let $p$ be the
number still waiting for a marked vertex after processing $v$.
If two parts started on this chain then $p\le1$. Indeed
the first of them stops by $l$ and $F[l,v]$ meets the
threshold by the definition of $l$. Hence every stop at or
above $l$ has had its marked vertex by $v$.
The second part contains $v$. If at most one part started,
then $p\le2$. To see this, among three successive starts
still waiting, the middle part would have stopped already and
would therefore have forced the earliest marked vertex. A shortened
middle part also forces it by the end of its own chain, as
just proved. A part still before its stop is necessarily last.

Pass the $p$ waiting colors to every child and distribute
all remaining tracked colors evenly among children, each
to just one child. With two starts each child inherits at
most $p+\lceil(5-p)/2\rceil\le3$ colors, by splitting the
other colors among at least two children and using at most one
waiting color. With fewer starts at most four colors are tracked
and the bound is $p+\lceil(4-p)/2\rceil\le3$, by the same split
with at most two waiting colors. This proves the induction.
A part is
finished on a branch by its own marked vertex. Consequently neither
the edges internal to the associated interval nor the tracked continuation below
that marked vertex can belong to another part of the same color, and
they do not belong to the original part either. This proves
both desired properties.

Choose the heaviest color and buy all red edges except
those in its parts. The nominal red cost $U$ omitted from this
purchase is at least $Z/5$ by the choice of color. This counts
also any omitted arc already in $A$. Let $H$ consist of $T^+$
and the vertices marked for the stops of the chosen parts. Form $P$ from $H$
and the arcs reachable from $H$ using just the red arcs kept in
this purchase. We do not enlarge $P$ with $A$ at this stage.
Every component contains a terminal or the root, since each
marked vertex has a purchased path to a terminal. At a member of $T^+$
use its singleton as its interval.

Here are the pointers for the chosen parts. Each component
of $F-V(P)$ starts at a head of an omitted red edge in a chosen
part. On each branch through that head the component ends
before the corresponding marked vertex. Vertices strictly before
the stop of the part point to their parents. From the stop
onward each vertex points to an arbitrary child. Such a
child exists because terminals belong to $P$. Along a pointer
path starting before the stop all uncolored vertices lie in
the prefix strictly before the stop of a branch of the part.
Along one starting at or after the stop they all lie between
the stop, inclusive, and the marked vertex, exclusive. In either
case the hit value is less than $b$. If $P$ is enlarged,
truncate these paths at first contact with the new drawing.
After charging
$W-U$, Theorem~\ref{thm:guard10-projected} gives a
connected drawing reachable from the enlarged set of origins
at additional cost at most
$75B$. Any extra origin has its own singleton as its interval.
Apply Lemma~\ref{lem:weak10-two} for $530.25B$, completing
the proof.
\end{proof}

\subsection{Two possible omissions on a chain}
\begin{lemma}\label{lem:geometry10-straight}
Use the graph, costs, $B$ and $F$ of
Lemma~\ref{lem:constant10-branches}, now with an arbitrary fixed
purchase $A$. Give $q$ as a rational convex combination of hits
of vertex subsets containing $T^+$. Using only $q$ from the two
searches, a single deterministic algorithm runs in time and space
polynomial in the binary input length plus $B+C_*$. The paths
recorded at $b=3/25$ with total score $L_0$ give a feasible
solution of working cost excluding $A$ at most
\[
                  W-2L_0/5+(158.1+530.25)B
\]
or a rational affine separating inequality on the distinct
nonempty intervals in $F$ and singleton vertices outside $F$.
Its value is at least one at $q$ and at most zero at $q_{U_O}$
for every pruned feasible out-tree $O$ with $c(O)\le B$.
For any fixed polynomial bound on the costs and $B$ in $|V|+|E|$,
the Euclidean slope norm has a polynomial bound in $|V|+|E|$
independent of the instance and query precision.
\end{lemma}

\begin{proof}
Use only positive scores. For each path take the notation of
the partition. Mark the two vertices $t,v$ and denote them by
$h_1,h_2$, respectively. Use the strict
interior as region and $F[s,t]$ as target. The regions are
pairwise disjoint and no path endpoint is in any region.
Each region occupies at most two ordinary intervals of the
contour order, since the contour follows its two sides.
The proof of Theorem~\ref{thm:radial9-links} uses only the zero
working cost of $A$ and the hit identity for $O_F$, both valid
for any fixed $A$. Apply that theorem, retaining the paths
indexed by $I$. Write $L_I$ for their total score and let $C_I$ be the
cost of the purchased links. Then $L_I-C_I\ge2L_0/5-158.1B$,
by substituting the chosen $b$ and using $\log 15<2.71$.
For the last bound, the partial sum of the exponential series
at $2.71$ through degree ten exceeds $15$.
Every kept origin is exterior to all kept regions.

Delete the strict interiors and edges of the kept red paths,
restore their $h_1$ as isolated vertices, and contract each
remaining component. The two steps $a$ to $h_1$ and $h_1$
to $h_2$ per kept path form a tree on the contracted vertices.
Insert in any order the links from the corresponding purchased
origins to $h_1$, realized by the purchases and the suffixes
of the intervals $F[s,t]$. Immediately before each insertion its
$h_1$ still has exactly its own two steps incident with it,
since all origins are exterior. The link creates a cycle
containing one such step. Omit that step to restore a tree.
In particular one step of each kept path is omitted.

Buy all red edges except those on omitted steps, retaining even
on an omitted step the edges internal to its interval. This costs at most
$W-L_I$. Take $H$ to consist of $T^+$ and both marked vertices
$h_1,h_2$ of every kept path. The exterior, the restored
steps and the links form a connected drawing in which every
vertex is reachable from $H$. Indeed travel can resume at the marked vertex ending any
omitted step, so in particular all link origins are reachable from $H$.
The tree argument needs only the endpoints of the links,
allowing overlaps. Use the two indicated intervals for the
marked vertices and singletons for members of $T^+$. Purchased arcs
internal to an interval may lie outside the connected drawing.
They remain available for extending a hit to its marked vertex. Applying
Lemma~\ref{lem:weak10-two} completes the proof.
\end{proof}

\subsection{Obtaining the approximation}\label{sec:scaling10}

The following table gives all costs in a single replacement.
The first and last purchases are common to both alternatives.
Savings on a chain count the cost of the entering links in the
same row. The two middle rows follow from the proofs of
Lemmas~\ref{lem:constant10-branches} and~\ref{lem:geometry10-straight}
after separating out the common last step.
\begin{center}
\begin{tabular}{@{}llr@{}}
\toprule
Step & Bound used & Cost at most\\
\midrule
First interval purchase & Corollary~\ref{thm:disk-ranges} & $202B$\\
\addlinespace[2pt]
Selected parts & Theorem~\ref{thm:guard10-projected} & $W-Z/5+75B$\\
Recorded paths & Theorem~\ref{thm:radial9-links} & $W-2L_0/5+158.1B$\\
\addlinespace[2pt]
Reachability from $r$ & Lemma~\ref{lem:weak10-two} & $530.25B$\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{thm:constant10}]
Consider a replacement in the setting of
Lemma~\ref{lem:constant10-branches}, with $c_e$ the nonnegative
integer working costs before purchases (zero on the private terminal
arcs), $B$ a positive integer, $b=3/25$ and $d=3/50$. For each
valid query in the second search the partition uses only the hit
values and these costs, so $Z,L_0$ agree with those in
Algorithm~\ref{alg:replace} for the weighted list representing the query.
Including the first purchase and the final reachability step, put
\[
 U_{13}=202B+(W-Z/5+75B)+530.25B,\qquad
 U_{14}=202B+(W-2L_0/5+158.1B)+530.25B .
\]
Use the construction with the smaller guaranteed upper bound,
choosing the selected parts in a tie. Subtracting the common terms
and multiplying by ten, we choose Lemma~\ref{lem:constant10-branches}
exactly when $4L_0\le2Z+831B$. If that construction fails, return
its separating function, giving the $q$-only row of
Lemma~\ref{lem:geometry10-straight} zero slope on $m$. Keep the
joint row for transfer and evaluate its $m$-terms at the fixed
first-search query for use in the second search.

If it succeeds, use its actual solution $s$. Both $s$ and $A\cup s$
cost at most $\min\{U_{13},U_{14}\}$ before zeroing $A$, since
$c(A)\le202B$. The cost is thus bounded by the arithmetic
mean of the two upper bounds
\begin{align*}
 \min\{U_{13},U_{14}\}\le\frac{U_{13}+U_{14}}2
 &= W-\frac Z{10}-\frac{L_0}5
  +\left(202+530.25+\frac{75+158.1}2\right)B\\
        &\le (9W+8490B)/10.
\end{align*}
The last inequality uses the two savings with weight one half each
and the partition bound $W\le Z+2L_0$, since each recorded path
has at most two skipped intervals, each charged at most its score.
The positive terms pay for the first purchase, the final reachability
step, and the average of the intermediate costs. Their coefficient
of $B$ rounds up from $848.8$ to $849$.
Hence every accepting execution of Algorithm~\ref{alg:replace},
at its accepting second-search query $\bar q$, gives a pruned
feasible out-tree contained in the purchased arcs, of no greater
cost. It meets the chosen bound, the mean bound at $\bar q$ and
\eqref{eq:replace-c3}. By Section~\ref{sec:oracle}, rejection rules
out any feasible out-tree of cost at most $B$, since pruning can
only reduce cost. The separation proof needs only the validity
of each joint row for every actual tree $O$ within budget, even if
its vectors would have led us to use the other construction.

A single deterministic multitape Turing machine implements this
replacement independently of any polynomial bound on the costs.
Use the canonical rotation table and relabel the vertices densely
as $0,\ldots,|V|-1$ in input order, undoing the relabeling on output.
This preserves $W,B,Z,L_0$ and makes the computation invariant under
this relabeling. Return the empty arc set immediately if $T=\varnothing$.
Otherwise apply the two nested searches of Lemma~\ref{lem:regret10}
along $F$, fixing the Step~1 purchase before the second search.
The inner oracle returns precisely the chosen solution or restricted
row above. For each budget-feasible pruned tree $O$, its disk
witness $m_O$ is fixed and the same $q_{U_O}$ works for every
inner trial with that purchase. Thus inner exhaustion yields a
valid separator on the disk coordinates by Section~\ref{sec:oracle}.
On success prune within the returned solution.

With $C_*=\sum_e c_e$, the slope bounds below for
Lemmas~\ref{lem:constant10-branches}, \ref{lem:geometry10-straight}
and the enclosing searches are polynomial in $|V|+|E|+1+C_*$,
independently of query precision (in particular also with $B$
added to this parameter). By Section~\ref{sec:oracle}, the purchase,
both oracles, the search procedures and the whole replacement take
time and space polynomial in the binary input length plus $B+C_*$,
equivalently polynomial with costs and budget in unary.

Here are the details of a cost reduction. Assume the
instance feasible with positive optimum. Write $m_0$ for
the number of arcs. Guess the largest positive arc cost
$M_0$ used by an optimum by enumerating all distinct
positive costs. Delete arcs of larger cost and skip
infeasible instances. Replace each surviving cost $c_e$
by
\[
                \bar c_e=\lceil 1000m_0 c_e/M_0\rceil .
\]
This choice rounds up in units of $M_0/(1000m_0)$ so that
feasible trees pay at most one extra unit per arc. The rounded
values are in $\{0,\ldots,1000m_0\}$ and
can be obtained by comparisons with the corresponding
multiples of $M_0$. For the correct guess write
$\overline{\mathrm{OPT}}$ for the rounded optimum. It satisfies
\[
  \overline{\mathrm{OPT}}\le
          (1000m_0/M_0)\mathrm{OPT}+m_0
      \le (1001/1000)(1000m_0/M_0)\mathrm{OPT},
\]
where the first bound adds at most one per arc and the second
uses that a single arc of the optimum costs at most the whole
tree. Assume henceforth that the
costs in the replacement argument are these integers.

We make explicit one polynomial bound needed in
Lemma~\ref{lem:regret10}. Let $N_G$ count the vertices and let
$C_*$ be the sum of the rounded costs before any purchase.
We can use $4000N_G(C_*+1)$ as a bound on the Euclidean norm
of any slope. To see this, bound the sum of absolute values of its
coefficients as follows.
\begin{itemize}
\item In Section~\ref{sec:dynamic-growth} there is one hit and
there are at most four interval tests per active component on
average. The duration is at most $C_*$, and the number of active
components is at most $N_G$. Thus the unscaled norm is at most
$5N_G C_*$. At the chosen threshold of $3/25$, the margin lower
bound in a failed cost test is the positive integer $9D-525B$
divided by $175$. Multiplying the row by $175$ suffices.
A direct test of an unreachable vertex needs only a factor
of $25/3$.
\item In Section~\ref{sec:guard10-projected} the retained edges
give at most ten terms per component on average, two for a tree
edge and four for each of two further edges. The duration is
again at most $C_*$. In Section~\ref{sec:radial9-links} the
unscaled norm is at most the total score, at most $C_*$.
In either case a factor of $25$ suffices.
\end{itemize}
Finally, the at most two transfers to enclosing searches each
increase these bounds by at most a factor of two. This gives the
claimed uniform bound. All vectors have polynomially many
coordinates with entries bounded by the number of boundary
vertices or by one, so we also have a polynomial diameter bound.
Indeed, with $m$ arcs there are at most $2m$ boundary vertices,
hence at most $(2m)^4$ ordered pairs of nonempty disjoint intervals
with counts in $[0,2m]$. Empty intervals contribute zero.
There are at most $N_G^2$ distinct nonempty hit sets, by using
the two endpoints for a path and a repeated vertex for a singleton.
Each hit lies in $[0,1]$. These estimates suffice for the Euclidean diameters below.

\begin{procedure}{Directed Steiner tree in a planar digraph}\label{alg:outer}
\textbf{Input.} A finite loopless sphere-embedded planar
multidigraph $G=(V,E)$ with root $r$, private terminal leaves $T$
and nonnegative rational costs $c_e$. Count parallel and antiparallel
arcs separately in $m_0=|E|$. The specification permits unreachable
vertices and nonzero terminal arc costs. In the application to
Theorem~\ref{thm:constant10}, the reduction of Section~\ref{sec:model}
gives zero-cost terminal arcs.
\begin{enumerate}
\item Report infeasibility if a terminal is unreachable from the
root. Return any feasible out-tree of cost zero if the free arcs
suffice, without requiring pruning. Otherwise enumerate the distinct
positive arc costs before discarding unreachable vertices.
\item For each guess $M_0$ retain all arcs with $c_e\le M_0$.
Skip the guess if any terminal becomes unreachable. Otherwise
discard all vertices now unreachable from $r$ and their incident
arcs, restrict the embedding and round the surviving costs to
$\bar c_e=\lceil1000m_0 c_e/M_0\rceil$ using the original $m_0$.
\item For each feasible guess and each integer budget
$B\in\{1,\ldots,1000m_0^2\}$, take any feasible pruned out-tree
$F$ in the restricted rounded graph. While its rounded cost strictly
exceeds $8490B$, run Algorithm~\ref{alg:replace} with costs $\bar c_e$,
budget $B$ and current tree $F$. Use the bounds of
Lemma~\ref{lem:regret10}
\[
 H_\ell=4000N_G(C_*+1),\quad
 R_1=R_3=(4m^2+1)(4m^2)+1,\quad R_2=N_G+1,
\]
where $\ell=1,2,3$ and $N_G,m,C_*$ count vertices, arcs and total rounded cost,
respectively, in the surviving reachable graph. Abandon this budget
on rejection. Otherwise prune the returned solution to any feasible
out-tree with leaves in $T$ and continue with the resulting tree.
Record the final tree once its rounded cost is at most $8490B$.
\item Lift only trees obtained at a successful stopping test
back to their original arcs in $G$ and return one of least original
rational cost.
\end{enumerate}
\end{procedure}
All valid choices of zero-cost or initial trees, executions of
Algorithm~\ref{alg:replace}, pruning and final ties are allowed.
In the parameterized variant one may supply any valid triple of
pairs $(R_\ell,H_\ell)$ per trial.

All rounded solution costs are at most $1000m_0^2$, since there
are at most $m_0$ arcs and each costs at most $1000m_0$.
Thus Algorithm~\ref{alg:outer} tries the rounded optimum as a
budget. At this budget it cannot reject. Whenever the loop test
succeeds, \eqref{eq:replace-c3} gives a strict decrease of an
integer, so each trial ends within $1000m_0^2$ replacements.
In the trial at the rounded optimum, scaling the stopping bound
back gives a ratio at most
\[
                (1001/1000)\cdot 8490=8498.49<8500.
\]
Here the product pays for rounding and for the stopping threshold.
Multiplication gives the stated decimal, which leaves more than
one unit of slack. Returning the least original cost across
trials preserves this guarantee.
Only polynomially many trials and iterations are used.
After rounding all searches and arithmetic have
bit complexity polynomial in the graph size. The original
costs are used in comparisons, the rounding step and the
final cost evaluation, each using polynomially many
arithmetic operations on numbers of polynomial bit length
in the original input. For uniform bounds use the graph size
before trial restrictions, since $B,C_*\le1000m_0^2$ even when few
arcs survive.

On the RAM of Theorem~\ref{thm:constant10}, compute each ceiling by
finding the first integer $j$ in $[0,1000m_0]$ with
$jM_0\ge1000m_0c_e$ by comparisons. The loop index is a word and
its rational counterpart can be maintained by unit increments.
After rounding, simulate the polynomial-time bit computation on
words, including the searches and tie rules. Polynomially many tape
cells need only logarithmic address width. Compute each final cost
afresh by summing original arc costs, whose denominator divides the
product of the input denominators. Thus the total instruction count
is polynomial in the graph size, with no extraction of rational bits.
This proves the theorem.
\end{proof}

\section{A sharper bound for acyclic digraphs}\label{dag:section}
\begingroup
\postdisplaypenalty=10000\relax

Acyclicity makes it possible to change the incoming paths of many
vertices independently. The resulting paths can share expensive arcs.
The problem is to find a profitable change without enumerating the sets
of vertices that could share a path.

We prove the result also for digraphs whose strongly connected
components have small weak diameter. The \emph{weak
diameter} of a set of vertices is the largest distance between two of
them (possibly equal) in the whole underlying undirected graph, counting edges.
It is zero for the empty set and singletons, and infinite if the
set meets two connected components. A shortest path may leave the set. For this section keep the original
drawing for measuring distances, including vertices that are
unreachable from the root. No directed path from the root to a terminal can use such a vertex. Attaching private terminal leaves preserves the diameter
bound, since each new vertex forms a singleton strongly connected component.

We prove Theorem~\ref{thm:dagintro}. Fix a positive rational
$\varepsilon$ and a nonnegative integer bound $d_0$ on the weak
diameters of the strongly connected components. The running-time
exponent may depend on both parameters.

Write $\kappa$ for $15/2$. We will pay a factor $\kappa$ for replacing
a fractional collection of directed trees in a disk by paths that can
be used together. The remaining slack pays for sharing a tree across
several exchanges and for stopping the algorithm after polynomially
many improvements. In an acyclic digraph we take $d_0$ to be zero,
since all strongly connected components are singletons.

\subsection{What the search must find}\label{dag:what}

Use the original rational costs throughout this section. Let $F$
be a pruned feasible out-tree rooted at $r$, drawn in red, and
write $W$ for its cost. Write $n$ for the number
of vertices in the instance, including any added leaves. Cut at $F$
as in Section~\ref{sec:model}, keeping a traversable copy of each
red arc. In clockwise order put the red arc immediately before
its copy at the tail and immediately after it at the head. The vertex of $F$ giving rise to a boundary vertex is its original
endpoint. A tree leaving $F$ by one arc and stopping each branch
at its first return has a simple description on the boundary of the disk. It
uses a single source and a nonempty set of sinks. We use a star with
one spoke to each of these boundary vertices to depict the request for such a
tree. A star specifies only the boundary vertices. Its realization is a disk
out-tree from the indicated source with exactly the indicated sinks
as leaves. Pruning to those leaves can only reduce its cost.

An exchange is specified by the following choices.
\begin{enumerate}
\item Retain a set of vertices of $F$ containing $T^+$, and keep a
subset of the red arcs between retained vertices. In each component of
the resulting forest the vertex nearest $r$ in $F$ is its root. Assign
each component an integer rank from $1$ through $n$.
\item For each source $s$, prescribe a set $A_s$ of sinks.
Use a star at $s$ exactly when $A_s$ is nonempty. All used boundary vertices
must have retained original endpoints, and no boundary vertex may occur twice. Every
component root other than $r$ must receive exactly one sink, meaning that it
is the original endpoint of a unique boundary sink across all
sets $A_s$. No other
vertex receives a sink. From a source to each of its prescribed
sinks the component rank must increase strictly, using the
components of the original endpoints.
\end{enumerate}
A realized exchange pairs an exchange with a realization of each
used star. Write $S$ for the cost of all discarded red arcs and $D$ for the sum
of the costs of the realizing trees, counting different trees
separately. Given realizations, we can reach the retained vertices
in order of component rank. The root component is already accessible
from $r$ along its kept arcs. The root of each other component
receives a directed path in its realizing disk out-tree from a retained
vertex in a component of strictly smaller rank, and its kept arcs
then reach the entire component from that root.
Consequently the union of the kept arcs and the realizing trees
reaches every retained vertex, hence $T^+$, from $r$ at cost at
most $W-S+D$ by nonnegativity. It therefore contains a pruned
feasible out-tree rooted at $r$ of cost at most $W-S+D$.
Different realizations may intersect.

The search will compete with certain exchanges that have simple
drawings. Draw their used stars disjointly in the open cut disk except for
their specified ends on the boundary. Equivalently, no two stars have
alternating boundary vertices in cyclic order. Restore the incidences
at $F$ to obtain a sphere embedding with the inherited cut-disk
incidences at each vertex of $F$ and the complementary disk's
boundary order of spokes at each star center.
In the union of $F$ and these stars, contract each kept red arc and
each red arc whose endpoints were both discarded, splicing the
cyclic orders of half-edges and leaving all spokes uncontracted.
Denote the resulting loopless plane multigraph by $Q$, retaining
parallel edges. It depends only on the exchange, independently of
its realizations. Its red edges are exactly the discarded red arcs
with at least one retained endpoint.
All contractions here describe only the drawing. Arcs with both ends
discarded remain discarded, and only kept arcs can be
used as red paths in the new solution.

The radius of a nonempty connected graph is the smallest possible maximum
distance from a vertex to all vertices, including itself. An empty
or disconnected graph has infinite radius. We use unweighted undirected
distances in the containing graph.

\begin{lemma}\label{dag:search}
Fix a positive integer $a$. A deterministic algorithm, given only a
finite loopless planar directed Steiner tree instance with a fixed
sphere embedding, root $r$, private zero-cost terminal leaves $T$
and nonnegative rational arc costs, and a pruned feasible out-tree
$F$ rooted at $r$ of cost $W$, returns a pruned feasible out-tree
$F'$ rooted at $r$. Its improvement $W-c(F')$ is at least
$S-\kappa D$, with $\kappa=15/2$, for every realized exchange
admitting a drawing $Q$ that is an embedded subgraph of a finite
connected loopless plane multigraph of unweighted undirected
radius at most $a$. The embedding uses injective vertex and edge
maps preserving the induced cyclic orders of incident half-edges,
up to auxiliary edge orientations. Both the algorithm and its
polynomial time bound in the binary input length may depend on $a$.
\end{lemma}

The extra edges can certify small radius even when they are expensive
or directed the wrong way. The proof of Lemma~\ref{dag:search} will
use the radius to divide a description of the exchange into small
parts. First we explain why such exchanges suffice.

\subsection{Changing the predecessors of common vertices}
\label{dag:predecessors}

Fix a pruned feasible out-tree $O$ rooted at $r$ of cost at most
a budget $B$, and draw it in blue. Use separate copies of shared arcs. The common
vertices of the two trees include every member of $T^+$. At each
common vertex start a separate piece for every outgoing arc,
stopping each branch at the next common vertex. Every branch
reaches such a vertex because each tree is pruned. A piece has
a single first arc. We call the common vertices at which its
branches end its exits. The vertices other than the start and the
exits are private to the piece. In each color the pieces partition
the arcs and each common vertex other than $r$ has exactly one
incoming piece.

For each piece put an auxiliary arc from its start to each exit.
The resulting directed graph on the common vertices consists of two
out-trees. Indeed, within each color every nonroot common vertex has one
predecessor, and repeatedly taking predecessors traces the path
toward $r$ in that tree. An auxiliary arc represents a nonempty
directed path of the input.

\paragraph{Which arrivals to change.}
Choose any nonempty group of red pieces to discard. In a directed
acyclic graph we can change to the blue predecessor at every exit of
these pieces and keep all other red predecessors. In reverse, each
chosen arc strictly decreases a topological ordering of the input, so
following predecessors must end at $r$.

In general, mark every strongly connected component
of the auxiliary graph containing an exit of the group. At all
common vertices in a marked component choose their blue predecessors, and
keep red predecessors at the other nonroot common vertices. The root has
no incoming arc of either color, so its singleton component is
unmarked. Any cycle of chosen arcs would lie in a single strongly connected component. All its arcs would have the same color, since the choice
depends on the component of the head. Neither color contains a
cycle. Again every common vertex is reached. This rule specializes to the
one above on acyclic inputs.

Discard all arcs and all private vertices of the red pieces in the
group. For every other red piece discard only the last arc into each
marked exit, keeping all its private vertices. All common vertices remain
retained. Each marked common vertex has lost its incoming red arc and
becomes a component root. All other retained vertices except $r$
keep their incoming arcs. For each blue piece with a marked exit,
use its star restricted to its marked exits. Pruning the blue piece
to those exits realizes the star. For every such nonempty group, this
gives a valid realized exchange. Its stars can be drawn disjointly
in the open cut disk, restoring their incidences at $F$,
by shrinking the private interiors of the blue pieces in the disk,
reserving a short segment even on a piece of one arc. Thus $Q$ is
well-defined.

Each chosen auxiliary arc gives a nonempty simple directed input
path of kept red arcs or of arcs in a realizing blue disk out-tree,
according to its color. Thus $r$ reaches all common vertices in
the chosen auxiliary graph and hence using the kept red arcs and
the new blue paths. All private vertices of each red piece outside
the group are retained and reached along the kept red arcs of that
piece from its start. Thus, on contracting the kept components, the
links from the source component of each star to its receiving
components reach every component from the root component. Every
nonroot component has one incoming link, and the root component has
none. These links therefore form a spanning out-tree rooted at the
root component. Its order from the root gives the required ranks in
$\{1,\ldots,n\}$. Since all group arcs are discarded, $S$ is at least
their total cost. The used sources are precisely the departures of
blue pieces with a marked exit, and each realizing tree costs at
most the corresponding blue piece.

\paragraph{Which pieces can occur together.}
We need a plane graph in which proximity of red and blue pieces
predicts which trees are paid for. Form a finite undirected plane
multigraph $P$ as follows. Use the full input drawing with its
genus-zero rotation system, including parallel edges, disconnected
components, isolated vertices and vertices unreachable from $r$.
Loops may also be retained for this construction. There is
one rotation cycle on the incidences of each nonisolated vertex, with
$|V_C|+|F_C|=|E_C|+2$ for the vertices, faces and edges of
each component $C$ containing an edge, considered separately.
For the two colored trees $F$ and $O$, split each shared arc
into parallel copies bounding a digon, red immediately before blue
at the tail and blue immediately before red at the head in clockwise
order, as in the cut at $F$. Subdivide each colored arc twice into three edges with two
degree-two subdivision vertices.
For each piece, contract its private interior (its private
input vertices and both subdivision vertices of every arc in the
piece) to a center, preserving cyclic orders of incidences and leaving
one edge to its start and one edge to each exit. There is a connected
interior to contract even on a single arc, since the two subdivision
vertices are joined. For a larger piece, the single departure keeps
the interior connected after removing the start and exits.
Keep edges outside both trees unsubdivided and distinct at the
images of their endpoints. A noncommon vertex of either tree maps
to its piece's center. The centers are distinct even for the two
copies of a shared arc. All common vertices and all vertices outside
both trees survive unchanged. Use unweighted distances in the
underlying undirected simple graph of $P$, allowing infinity.

Each original edge has a walk of length at most three between its
endpoint images in $P$, since it acquired at most two subdivisions
before contractions. Two common vertices in one strongly connected component of the
auxiliary graph lie in one input strongly connected component, by lifting paths
in both directions. Hence they are at distance at most $3d_0$ in
$P$, by mapping an undirected path witnessing the weak diameter.
Use the integer
\[
                   j=3d_0+2.
\]
This defines the distance allowance by adding two incident spokes.
Indeed, for each blue piece used in the exchange, some marked exit
is in the same strongly connected component as an exit of a red piece in the
group. Their two centers are therefore within $j$ steps of one
another. In the acyclic case the two exits coincide.

\begin{lemma}\label{dag:radius}
Fix a nonnegative integer $R$. Under the weak diameter bound $d_0$,
with $j=3d_0+2$, suppose all red centers of the nonempty group
lie within $R$ unweighted undirected steps of one vertex of $P$.
Then the drawing $Q$ of the resulting group exchange is an embedded
subgraph, in the sense of Lemma~\ref{dag:search}, of a finite connected
loopless plane multigraph of unweighted undirected radius at most $R+j+2$.
\end{lemma}
\begin{proof}
Perform the following contractions in $P$, keeping the additional
edges while estimating distances. For each red piece outside the
group contract its center into its start, and also contract the
spokes to all exits with kept incoming arcs. Its private vertices
all belong to the kept component of its start. Inside the group,
leave the red center in place if there are private vertices, since
they form one connected set of discarded vertices. For a single
red arc in the group contract one spoke, restoring a single edge.
These operations give exactly the red contractions defining $Q$.
For example, an unselected piece with all its exits marked retains
the whole path to each last arc, which explains the contraction
into the start even in this case.

In the resulting plane graph the images of group centers are still
within $R$ steps of the image of the given vertex, since contractions
cannot increase distances. All used blue centers are within $R+j$
steps of that image by the preceding proximity bound. Each remaining
red edge either belongs to a group piece or ends at a marked common vertex.
In the first case both ends are within one step of the image of the
group center. In the second case the common vertex is adjacent to a used
blue center, and the other end is one step farther at most.
Every vertex of the contracted red tree is incident to a remaining
red edge, since the tree is connected and at least one group edge
survives. The ball of radius $R+j+2$ thus contains all of $Q$.
Shortest paths to the center stay in the ball. Remove loops,
which do not affect distances. Deleting extraneous
edges and unused spokes recovers the required rotations, since
contracting each tree interior preserves the cyclic order of its
incident tips.
\end{proof}

\subsection{Grouping the red pieces}\label{dag:groups}

The proof uses the shortest-path partition for excluded
complete minors of van den Heuvel et al.~\cite{vdH} and the
binomial bound for an ordering of bounded treewidth of
Grohe et al.~\cite{GKRSS}. We construct a neighborhood cover
as in Grohe, Kreutzer, and Siebertz~\cite{GKS}. We then perturb
the distances to the complements of the covering sets by
independent random shifts, adapting the exponential start time
argument of Miller et al.~\cite{MPVX}. We include the details to
obtain the required expected multiplicity.

If we formed a separate exchange for each red piece, many of them
might buy the same blue piece. Instead, assign centers of red pieces
to nearby vertices of $P$, and make one group per distinct assignment.
A blue piece can be charged at most once for each distinct assignment
in the radius-$j$ ball about its center. We need a bound on the
\emph{number} of these assignments, even in a ball with many vertices.

For a vertex $x$ of an undirected graph and a nonnegative integer
$s$, write $B_s(x)$ for the set of vertices within $s$ steps of $x$.

\begin{lemma}\label{dag:balls}
Given a positive integer $j$ and a positive rational $\delta$, one
can choose a nonnegative integer $L$ depending only on $j,\delta$ such that
every finite planar simple undirected graph $G$ on $V$ admits a
random assignment $f:V\to V$ of its vertices to centers, that is,
a distribution over such functions. Here $G$ may be empty or
disconnected, and planarity means being isomorphic to the underlying
simple graph of a finite graph with a noncrossing polygonal plane
embedding. For every $f$ in the support and $v\in V$, the center
$f(v)$ lies in the same component within $2L$ steps of $v$.
For every vertex $x$, the expected number of distinct centers assigned
to vertices of $B_j(x)$ satisfies $\mathbb E|f(B_j(x))|\le1+\delta$.
\end{lemma}
\begin{proof}
We first construct sets of radius at most $2L$ such that every ball
of radius $L$ lies in one set and each vertex belongs to only
polynomially many sets in $L$. We then randomize the choice among
the sets containing a vertex.

\paragraph{An order of the vertices.}
In a graph as in the lemma with a linear order on its vertices,
consider simple paths of at most $s$ edges starting at $v$ and
ending at the least vertex on the path. Include the path of length
zero. Walks give the same endpoints by erasing repetitions.
We claim that every such graph admits a single order in which,
simultaneously for every nonnegative integer $s$ and every vertex $v$,
the number of possible last vertices is bounded by
\[
                    M_s=2(2s+1)\binom{s+3}{3}.
\]
This defines the bound as the product of a count along shortest paths
and a count of parts of the graph, proved next. The order works for
all radii at once.

Partition the vertices into connected parts, ordered by time of
creation. Maintain the invariant that the earlier parts adjacent to
any remaining connected component form a clique of size at most three
in the graph of parts, where adjacency means that an edge joins
the two parts. Initially there are no earlier parts. In a remaining
component $U$, pick, for each earlier neighboring part, a vertex
of $U$ adjacent to that part. If there are none, pick any one
vertex of $U$.
Take as the next part the union of shortest paths in $U$ from the
first picked vertex to the others, using the singleton itself if
necessary. This part is a union of at most two shortest paths.
It forms a clique with the earlier neighbors of $U$. A new component
inside $U$ can have earlier neighbors only in that clique. If it
touched four of them, contracting the four parts and the new
component would give a $K_5$ minor, impossible in a planar graph.
Other remaining components are unaffected. This proves the invariant.

Order the vertices by their parts, breaking ties arbitrarily.
Consider a path as in the claim. Its walk in the graph of parts ends
in its earliest part. Coalesce consecutive occurrences of the same
part and shortcut any internal part later than both its neighbors.
This is possible because those two neighbors coincide or belong to
the clique of earlier neighbors at the time the part was formed.
Repeat, coalescing any new repetitions. The resulting walk is
strictly decreasing in part order. Otherwise an increase followed
eventually by a decrease would give a further internal maximum.
The length has not increased.

For the next counting fact let $k$ denote a local nonnegative
integer. Consider any finite simple undirected graph with a linear
order $<$ in which the neighbors $w<x$ of each vertex $x$ form
a clique of size at most $k$. For any nonnegative integer $s$,
the number of endpoints of strictly decreasing simple paths
$v=v_0>v_1>\cdots>v_\ell$ of $0\le\ell\le s$ edges
from one vertex $v$ is at most $\binom{s+k}{k}$. To prove this by
induction, if either parameter is zero, only the starting vertex
is possible. The same holds if it has no earlier neighbor.
Otherwise let $a$ be its earliest neighbor. Strictly before the first step
reaching $a$ or an earlier vertex, the path stays among the later
neighbors of $a$. Indeed, from any such neighbor a decreasing step
to a vertex other than $a$ leads to another neighbor of $a$ by the
clique property. Paths staying strictly later than $a$ are counted
in the order induced by these later neighbors, with parameter at
most $k-1$ because $a$ already occupies one earlier position.
All remaining endpoints can be reached by first stepping to $a$.
If such a path skips $a$, its first vertex earlier than $a$ is adjacent
to $a$ and took at least two steps to reach by the choice of $a$.
The two inductive bounds therefore sum to
\[
                \binom{s+k-1}{k-1}+\binom{s-1+k}{k}
                       =\binom{s+k}{k},
\]
by Pascal's identity. Applying this count to the parts with
parameter three gives the binomial factor in $M_s$.

For each possible last part, return to the original path.
It was entirely within the component $U$ in which that part was
constructed, because no earlier part occurs on the path.
All possible last vertices in that part thus lie within distance
$s$ of $v$ in $U$. On each shortest path used to form the part,
the first and last vertices within this distance are separated by
at most $2s$ edges, by going through $v$ in $U$ and using shortestness.
There are at most $2s+1$ possible vertices per path, giving the
remaining factor in $M_s$.

\paragraph{A family of sets.}
Use this one order on $G$ for all nonnegative integers $L$.
For a vertex $a$ let $C_a$ consist of those vertices from which a
simple path of length at most $2L$ ends at $a$ as its least vertex.
Then $C_a$ lies in $B_{2L}(a)$ for the extended graph distance, and each vertex lies in at most
$M_{2L}=2(4L+1)\binom{2L+3}{3}$ sets. Moreover $B_L(v)$ lies in the set corresponding
to its unique least vertex. Indeed, join any vertex of the ball to that
least vertex via $v$ by shortest paths within the ball and erase
repetitions.

\paragraph{Choosing one center per vertex.}
Choose $L$ larger than $4j$. Let $\lambda$ be a positive real
number, and choose independent exponential random variables $E_a$
of rate $\lambda$, one per center. Write $V$ for the vertex set
of this graph, using infinite distance to an inaccessible complement.
For a vertex $x$, give center
$a$ the score
\[
 \min\{L,\operatorname{dist}(x,V\setminus C_a)\}
                   +\min\{E_a,L/2\}.
\]
Assign $x$ to a center of highest score, with fixed tie breaking.
The maximum is at least $L$ by the ball containment property.
Thus a winner must have $x$ in its set. In particular the
assignment has the required distance bound.

Each score and the maximum score vary by at most one across an
edge, by the triangle inequality. A winner anywhere in $B_j(x)$
therefore scores at $x$ within $2j$ of the maximum there.
Its score there is greater than $L/2$ by our choice of $L$, so
its set contains $x$. Restrict attention to this fixed list of at
most $M_{2L}$ centers whose sets contain $x$.

Temporarily remove the caps on the shifts of the listed centers,
and take the maximum just within the list. More generally, for
any finite nonempty list, fixed real base scores $d_a$, independent
exponential shifts $E_a$ of rate $\lambda>0$ and any real $j\ge0$,
put $Z_a=d_a+E_a$ and $Z_{\max}=\max_a Z_a$. The expected number
of centers with $Z_a\ge Z_{\max}-2j$ is at most $\exp(2j\lambda)$.
For a single center the assertion holds directly. Otherwise
condition on all shifts in the list except one. If $t$ is the
threshold for the remaining shift to win, then
\[
 \exp\bigl(-\lambda\max\{t-2j,0\}\bigr)
      \le \exp(2j\lambda)\exp\bigl(-\lambda\max\{t,0\}\bigr).
\]
This follows because lowering the threshold by $2j$ decreases its
positive part by at most $2j$. The two exponential tails give,
respectively, the probability of coming within $2j$ and the
probability of winning, with the displayed multiplier on the latter.
Sum over the list, using uniqueness of the uncapped winner almost
surely.

The probability of capping any listed shift is at most
$M_{2L}\exp(-\lambda L/2)$ by the union bound. On this event use
the entire list size as the bound. Otherwise the comparison within
the list is unchanged. Consequently the expected number of distinct
assignments in $B_j(x)$ is at most
\[
                \exp(2j\lambda)+M_{2L}^2\exp(-\lambda L/2).
\]
Choose a rational $q$ strictly larger than one with $q^{2j}$ at
most $1+\delta/2$, possible by continuity at one. Try one plus the
reciprocal of each successive positive integer. Use the natural
logarithm of $q$ for $\lambda$. Take the first even $L$ larger than $4j$ for which
$M_{2L}^2 q^{-L/2}$ is at most $\delta/2$. Such an $L$ exists
because the exponential dominates the polynomial $M_{2L}^2$.
These rational tests fix the parameter and the two terms sum
to at most $1+\delta$.
\end{proof}

For any nonnegative integer $d_0$, put $j=3d_0+2$ as in
Section~\ref{dag:predecessors}. For any positive rational $\delta$,
Lemma~\ref{dag:balls} supplies a nonnegative integer $L$ depending
only on $j,\delta$. The following works for every such $L$ on
every finite loopless planar instance with $n=|V|$, private
zero-cost terminal leaves and strongly connected components of weak
diameter at most $d_0$, with pruned feasible out-trees $F,O$ of
costs $W$ and at most $B$, respectively.
Apply the lemma to the underlying simple graph of $P$, ignoring
parallel edges and loops for distances. Use one nonempty group of
red pieces per distinct vertex assigned to their centers, and form
its realized exchange as in Section~\ref{dag:predecessors}.
Each red center is within $2L$ steps of its group's assigned vertex.
By Lemma~\ref{dag:radius} each group gives a drawing as in
Lemma~\ref{dag:search} with radius bound $2L+j+2$. The savings sum
to at least $W$, since every red piece has all its arcs
discarded in its own group. A blue piece can be used only in a
group having a red center within $j$ steps of its center. Thus its
expected number of uses is at most $1+\delta$. Charge its full cost
on each use. By linearity of expectation, some partition into $m$ nonempty
groups has total savings at least $W$ and total realization cost at most $(1+\delta)B$, since the blue pieces
partition the arcs of $O$. We have $m\le n$, with $m=0$ if $F$ has no red
pieces, because
each group contains at least one distinct first arc of $F$.
The algorithm never samples these assignments or constructs $P$.

\subsection{Describing the exchanges by a polynomial system of rules}
\label{dag:parse}
Fix the positive integer radius bound $a$ of Lemma~\ref{dag:search}.

We now prove the search lemma. The search makes two decisions
separately. It specifies which red arcs to keep and which boundary vertices to
join. It also chooses trees to pay for these requests. The two
descriptions will communicate through their interval statistics.

\paragraph{Labels on the contour.}
Follow the contour of the pruned feasible red out-tree $F$ rooted at
$r$, with $T\subseteq V(F)$, $T^+=T\cup\{r\}$, nonnegative rational
arc costs and $|V(F)|\le n$ for a positive integer $n$, in the
order of the boundary
of the cut disk. Write one symbol for each traversal of a tree
edge, once in each direction, and one for each boundary vertex
(source or sink with original endpoint in $F$) in its corner
of the contour. Add a symbol for a visit at every vertex of $F$,
using a fixed corner there. The positions in this circular sequence are
fixed and indexed, with length $N\ge1$. A traversal records the labels of its two
endpoints in traversal order. A boundary symbol carries the label of its original
endpoint and, if used, its star pointer data.
A visit carries the label of the visited vertex. Adjacent symbols must agree at their common vertex, and the
two traversals of each edge must have reversed label pairs. These
tests ensure that all occurrences of each vertex carry one label.
In fact, the occurrences immediately before and after an excursion
into a child subtree agree by the traversal test. Together with
adjacent agreements this connects all occurrences of the parent.

A discarded vertex has label zero. A retained vertex has a pair
consisting of its component rank in $\{1,\ldots,n\}$ and the name of the sink
entering its component root, with a special name for the component
of $r$. Every nonspecial name must be a boundary sink. Use the following tests on individual symbols.
\begin{enumerate}
\item Require valid labels, nonzero labels at all members of $T^+$ and the special
name at $r$. Keep a red arc exactly when its ends have the same
nonzero label. On its downward traversal, if the child is retained
and the two labels differ, the child's name must be a sink
at that child.
\item Use a sink exactly when its own name occurs in its
endpoint label. Every used boundary vertex must have a retained endpoint.
\item At every used boundary vertex record a boundary source, its rank
in $\{1,\ldots,n\}$, and the preceding and following used boundary vertices of its star in
cyclic order. A used source must name itself and state its actual
rank. At a sink the stated source rank must be strictly smaller than
the rank of its endpoint.
\end{enumerate}
The first two tests enforce the prescribed arrivals. Following
equal nonzero labels upward leads to $r$ or to the component root
bearing the name of the sink assigned to that root. Only that vertex in the
component can be incident to the named sink, since each
boundary vertex represents a single incidence.

For the last test, require a pointer to a successor to be matched
by the opposite predecessor assertion, with identical source and
source rank, and conversely. Disallow pointers to the same position.
Starting the cyclic order at the named source, each successor must
come strictly later, except for a return to that source. Check
both requirements locally on the incoming and outgoing steps
at every used boundary vertex.
The tests force a fixed-point-free permutation of the used
boundary vertices. Each cycle has a constant source and source
rank and contains its named source
because a cycle must wrap around. Thus each used source has one
cycle and at least one sink, and a source $s$ is used exactly
when $A_s\ne\varnothing$. For a single sink the predecessor and
successor of either position are the same other position. These
rules certify a valid exchange specification, with component ranks
matching the label ranks, regardless of whether its
stars have a disjoint drawing.

We report the cost of each discarded red arc (including those with two
zero labels) at its downward traversal only. For every source $s$ and possibly empty interval $I$ of sinks
in the order after $s$, skipping intervening sources, report one unit at a sink in $A_s\cap I$
if its predecessor is $s$ or strictly precedes every sink of $I$ in that order. This
counts exactly the first sink of $A_s$ in $I$, if any, and reports
zero otherwise. Hence the
savings and all hit indicators for intervals are sums of reports on
single symbols.

\paragraph{The states and rules.}
Fix a positive integer $K$, to be chosen from $a$ below. A state
describes a nonempty subset of positions and the information
needed for the remaining tests.
\begin{enumerate}
\item Represent the subset by its maximal disjoint cyclic intervals
of positions. Allow at most $K$ of them, counting the full circle
as one interval. Store the valid
labels for adjacent agreements across the boundary of the subset,
the left label when the cyclic predecessor is outside and the
right label when the cyclic successor is outside.
\item Allow at most $K$ successor pointers crossing this boundary,
counting both directions together. For each, store both position
indices, the boundary source and its rank. The assertion at the included
position specifies whether it concerns the successor or predecessor.
\item For every red edge with just one traversal in the subset,
record that traversal's pair of valid labels. Allow at most $K$ such edges
with unequal labels. Require consistency at all vertices common to
the recorded pairs, respecting traversal direction.
\end{enumerate}

There may be many pairs in the third record, but they admit a short
description. On one contour interval the edges traversed an odd
number of times form the path in $F$ between its endpoints. Indeed,
each tree edge separates the tree into two sides and has odd parity
exactly when the interval changes sides overall. Over the specified
intervals take the symmetric difference of these paths. It consists
of precisely the edges with one traversal in the subset. The
resulting forest has at most $2K$ leaves because each odd-degree
vertex is an endpoint of at least one path. Record the at most $K$
exceptional unequal pairs by their edge indices and labels. Removing
these edges creates at most $K$ additional connected components.
Every remaining component containing an edge has one common label.
There are at most $2K$ such components, since there were at most $K$
before removal. This gives a bound $C(N+n)^d$ on the number
of states and also of rules below, for positive integers $C,d$
depending only on $K$. We can expand the lists to check all tests.

A singleton rule chooses the data of its symbol and performs the
individual tests. If the whole sequence has just one position,
also test its agreement with itself. A binary rule divides a
subset into two nonempty
disjoint children whose union is that subset. In combining their
records, check all newly internal adjacent agreements, reversed
pairs and pointer matches. In particular an assertion naming a
position in the other child must find a matching assertion there
with identical source and source rank.
Pass on precisely the outstanding records and test the state
restrictions again. Use one start rule for each possible state on
the full circle with all tests discharged, from a common start.
Thus start rules are indexed by discharged full-circle states,
binary rules by valid triples of states, and singleton rules by
valid position--data pairs. For $N\ge2$ the singleton state alone
determines these data by the boundary records. For $N=1$ and
$n\ge2$, different ranks at $r$ give the same discharged state.
Enumerating these indices suffices to list the rules.
They are acyclic since the rank, $N+1$ at the start and the subset
size at each state, strictly decreases. Each complete derivation
uses $N$ singleton rules, one per position, and $N-1$ binary rules.
It determines a unique valid contour assignment and hence an
exchange whose summed reports are exactly the discarded red cost
and the indicator of $A_s\cap I\ne\varnothing$ for each $s,I$.

\paragraph{Why bounded radius suffices.}
We show that the rules admit every exchange required in
Lemma~\ref{dag:search}. We need to bound changes of side in cyclic
orders even at vertices with very many incident edges.

We use a tree of faces as in the planar case of the layered
separator construction of Dujmovi\'c, Morin, and Wood~\cite{DMW}.
The point here is to count changes around a vertex, including
different visits to the same vertex.

\begin{lemma}\label{dag:cuts}
Fix a positive integer $b$. Let a finite loopless plane multigraph $H$ with
at least one edge be an embedded subgraph of a finite connected plane
multigraph, possibly with loops and parallel edges, of
radius at most $b$. There is a full rooted binary tree (two children per
internal node) with the edges of $H$ as leaves, each appearing
once, such that for each node the set of
leaves descending from it (including itself for a leaf) gives at most $12(2b+3)+12$ changes of
side in total around the vertices. A change is a transition in
the cyclic order of $H$ at a vertex from one side of the set to the other. Count
transitions by position, so two incidences on opposite sides at
a vertex of degree two give two changes. Vertices of degree at
most one give none.
\end{lemma}
\begin{proof}
Drop loops in the containing graph, and triangulate it on the sphere
by adding a vertex in each face and a spoke to every occurrence
on the face boundary. Repeated vertices give parallel spokes.
Every face is now a triangle and the graph has a spanning
tree of depth at most $b+1$, by breadth-first search from the old
center. The duals of the edges outside this spanning tree form a
tree on the triangles. Indeed, contracting the spanning tree leaves
a one-vertex drawing with just these dual adjacencies. Its dual is
connected and has one fewer edge than vertices by Euler's formula.

For each desired edge attach a leaf to one incident triangle in the
dual tree. An original dual tree edge separates its triangles into
the two sides of the cycle formed by the corresponding primal edge
and the tree path joining its ends. This cycle is simple, possibly
a pair of parallel edges. Only the given dual tree edge crosses
the cycle, since all other cycle edges are tree edges in the
primal drawing. The cycle has length at most $2b+3$ by the depth
bound and the single added edge.

Away from cycle vertices, the assigned leaves of all incident
edges lie on the same side. At a cycle vertex the two cycle
incidences cut the rotation into two intervals, each entirely
on one side. The two cycle edges can be assigned to either side,
so at most four changes occur there. Discarding incidences outside
the desired multigraph cannot increase the number of changes.
Thus each original dual tree cut has at most $4(2b+3)$ changes.
A cut isolating a single attached leaf has at most four, two
at each endpoint.

A triangle node has at most three neighboring triangles in the
tree and at most three attached leaves. Replace it by a tree of
maximum degree three joining its incident branches. A new cut is
a union of some of these branches, so each change across it was a
change for at least one branch. Adding the bounds for three dual
branches and three leaves gives the stated bound. Prune branches
with no desired leaf, suppress degree-two nodes, and root by
subdividing an edge. A single desired leaf needs no cut.
\end{proof}

For the application, augment $Q$ by a separate pendant edge for
each unused boundary vertex, each visit, and each traversal of a contracted
red edge. Place the pendant edges in the inherited contour order.
Equivalently, before contracting, insert the pendant edge of each
such traversal immediately before it at its departure vertex.
Every uncontracted red edge represents both its traversals, and
each star spoke represents one used boundary vertex.
For example, take the path $r,x,y,z$ in Figure~\ref{dag:fig}
with its middle arc kept. Denote the merged vertex by $xy$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
 \begin{scope}
 \draw[redtree,semithick,dashed] (0,0)--(1.8,0) (3.6,0)--(5.4,0);
 \draw[redtree,line width=1.6pt] (1.8,0)--(3.6,0);
 \draw[bluetree,semithick] (0,0)--(2.7,2.05)--(5.4,0)
                            (1.8,0)--(2.7,2.05);
 \node[dot,fill=bluetree,label=above:star] at (2.7,2.05){};
 \node[dot,label=below:$r$] at (0,0){};
 \node[dot,label=below:$x$] at (1.8,0){};
 \node[dot,label=below:$y$] at (3.6,0){};
 \node[dot,label=below:$z$] at (5.4,0){};
 \end{scope}
 \draw[arc,deep] (5.73,0.9)--(6.83,0.9);
 \begin{scope}[xshift=7.2cm]
 \draw[redtree,semithick,dashed] (0,0)--(5.4,0);
 \draw[bluetree,semithick] (0,0)--(2.7,2.05)--(5.4,0)
                            (2.7,0)--(2.7,2.05);
 \draw[sea,semithick] (3.15,.47)--(2.7,0)--(2.7,-.77);
 \node[dot,fill=bluetree,label=above:star] at (2.7,2.05){};
 \node[dot,label=below:$r$] at (0,0){};
 \node[dot,label=below left:$xy$] at (2.7,0){};
 \node[dot,label=below:$z$] at (5.4,0){};
 \node[pt,draw=sea,label=right:$x\to y$] at (3.15,.47){};
 \node[pt,draw=sea,label=right:$y\to x$] at (2.7,-.77){};
 \end{scope}
\end{tikzpicture}
\caption{A star from $r$ supplies $x$ and $z$ on a portion of a red
path. The continuation beyond $z$ is omitted. The dashed edges are discarded. After contracting the kept edge,
two pendant edges record
the opposite contour traversals at the merged vertex. Other pendant
edges are omitted.}
\label{dag:fig}
\end{figure}

We can add these pendant edges in the same corners of the containing
plane graph, placing them between the appropriate old incidences.
Its radius increases by at most one. Choose
\[
                  K=12(2a+5)+12.
\]
This is the bound of Lemma~\ref{dag:cuts} with the extra step for
pendant edges. Use its binary tree for the augmented graph.
At each star center the changes of side count exactly the crossing
successor pointers, since the order of spokes agrees with boundary
order up to reversal by planarity.

At the vertices of the contracted
red tree, consecutive incidences describe consecutive contour
symbols. A traversal arrives along its tree edge and the
next symbol uses the next incidence at that end. A pendant edge or
a spoke contributes a single symbol between its neighbors.
Contracting a tree edge splices the two rotations, with the inserted
pendant edges preserving both traversal positions. Hence changes
around the contour are bounded by the total rotation count as well.
The subset has at most $K$ contour intervals, and an edge with
unequal labels still has both traversal positions together.
Finally split each leaf representing two positions into two
singleton leaves. The only new cuts isolate single positions,
which satisfy all three bounds. Thus for every valid exchange
whose $Q$ embeds, up to global sphere orientation, in a finite
connected plane multigraph of unweighted undirected radius at
most $a$ (loops and parallel edges allowed), there is a complete
derivation for this $K$. It assigns each position uniquely,
passes all contour tests and recovers exactly the retained vertices,
kept arcs, component ranks and prescribed sink sets. Its reports
sum to the discarded cost $S$ and the hit indicators for every
sink interval after every source, including the empty interval.

\subsection{One system of paths for all requests at a source}
\label{dag:paths}

For the moment fix one source $s$ and remove the other sources
and their incident arcs from the disk. More generally, take any
finite loopless directed multigraph with nonnegative rational arc
costs $c_e$ embedded in a closed disk. Parallel and antiparallel
arcs are allowed. The boundary vertices are $s$ and a possibly
empty set of distinct sinks other than $s$. No arc enters $s$ or
leaves a sink, with no restriction on the other degrees. Order the
sinks linearly by following the boundary counterclockwise after $s$.
Let $z$ be a finitely supported nonnegative rational measure on disk
out-trees $Y$ from $s$, each with a nonempty set $T(Y)$ of boundary
sinks as its leaves. Write $z_Y$ for the weights and
$C(z)=\sum_Y z_Y c(Y)$ for the total weighted cost.
For a contiguous interval $I$ of the sink order after $s$, write
$m(I)=\sum_{Y:T(Y)\cap I\ne\varnothing}z_Y$ for the mass of trees
reaching at least one sink in $I$. Allow the empty interval, of mass
zero, and call $m(\{t\})$ the singleton mass of $t$.

\begin{lemma}\label{dag:universal}
Given the combinatorial disk embedding (vertices, arcs with costs
and incident faces, vertex rotations, faces, source $s$, ordered
boundary sinks and sector faces) and a duplicate-free list of the
positive-weight trees of $z$ with their weights, one can compute
the following in deterministic polynomial time in the binary
input length, including rational costs and weights. The output
gives each arc $e$ a possibly empty interval $I_e$ of the sink
order after $s$ and each sink $t$ of positive singleton mass a
simple directed path $P_t$ from $s$ to $t$, with no path for
zero-mass sinks. It satisfies $t\in I_e$ whenever $P_t$ uses $e$,
and
\[
                  \sum_e c_e m(I_e)\le \kappa C(z),
\]
where $\kappa=15/2$. The cost bound comes from rounding the values on the two sides of
each arc, with disagreement charged to trees using that arc.
\end{lemma}

To see the use of this statement, fix any intervals and paths
satisfying Lemma~\ref{dag:universal}. Such intervals and paths
exist and can be chosen before the request is known. Consider a
measurable random request $A$ for a set of sinks. Suppose its
probability of hitting each interval $I$ is at most $m(I)$.
No sink of zero mass occurs with positive probability, by its
singleton constraint. For every realization, the union of the paths
$P_t$ to the requested positive-mass sinks can use arc $e$ only if
$A$ meets $I_e$. Thus its expected cost is at most
$\sum_e c_e m(I_e)\le\kappa C(z)$ by summing the charges of the lemma.

\paragraph{An ordered set of boundary values.}
Drop the sinks of zero singleton mass from the order. At the end we
lift each nonempty interval to its hull in the original order, which
does not change its mass. If the list is empty there is nothing to
route. Otherwise $z$ has positive total mass. Normalize $z$ to a
probability distribution for the proof by dividing by its total mass, which scales both sides of the cost bound by the same factor.
Until we restore the original weights, both $m$ and $C$ refer
to the normalized measure.
For every tree $Y$ of positive weight, write $z_Y$ for its
normalized weight. Omit the other trees. Let $N\ge1$ be the number
of remaining sinks. Number them from $1$ through $N$ in order
after $s$.

For a positive-weight tree $Y$ and a label $t$ from $0$ through $N$, let $b_Y(t)$
count the sinks reached by $Y$ among the first $t$ positions, so $b_Y(0)=0$.
Write $b(t)$ for the vector of all these counts. An input vector
$g$ has one integer coordinate per tree $Y$ in the range
$\{b_Y(t):0\le t\le N\}$ of its count
function. Write $g_Y$ for that coordinate. For vectors $g,h$,
write $\rho(g,h)=\sum_{Y:g_Y\ne h_Y}z_Y$ for the probability
that a random tree has different coordinates in the two vectors.
This weighted Hamming distance gives a metric $d$ on the labels,
by taking the distance $d(t,u)=\rho(b(t),b(u))$ between their count
vectors. Write $(t,u]=\{i\in\{1,\ldots,N\}:t<i\le u\}$, empty
when $u\le t$. For $t\le u$ we have
\[
                        d(t,u)=m((t,u]).
\]
Indeed, the two counts differ exactly when the tree reaches a sink
in that interval. Distinct labels are separated by at least one
positive-mass sink. Shortening the interval cannot increase the
distance. Write $\mu=\min_{1\le i\le N}m(\{i\})>0$ for the
minimum normalized singleton mass. The next lemma uses $L$ locally for a rounding map.

\begin{lemma}\label{dag:round}
For $N\ge1$, normalized $z$ and $\kappa=15/2$, the median $L$
of three independent copies of the map $R$ constructed below is
a measurable random map from input vectors to labels. It is
coordinatewise nondecreasing for every realization and almost
surely fixes each boundary value, sending $b(t)$ to $t$.
For each pair $g,h$ it satisfies
\[
           \mathbb E\,d(L(g),L(h))\le \kappa\,\rho(g,h)
\]
by charging $5/2$ for each of three possible changes in the
median construction. Splitting the weights into equal shares
will make the remaining error from multiple changes vanish.
\end{lemma}

\begin{proof}
We first construct a monotone map fixing the boundary values almost surely and
then use three independent copies to control its expected cost.

\paragraph{One choice.}
Draw an independent sequence of positive-weight trees from normalized $z$, using the same
sequence for all inputs. A draw of $Y$ at $g$ specifies the
closed interval $J_Y(g)=\{t\in\{0,\ldots,N\}:b_Y(t)=g_Y\}$ of labels whose count in $Y$ is $g_Y$.
It is a nonempty interval because the count increases by zero or
one at each step. Start with the whole label interval $[0,N]$ and intersect
with each successive draw interval. If a draw interval misses the
current interval, retain the nearer endpoint of the current interval
as a singleton. Leave singletons unchanged and denote the
first singleton's label by $R(g)$. If none occurs, use the supremum
of the successive lower endpoints. This formula also gives the
stopped label on termination and makes $R$ measurable, since each
finite update depends on only finitely many draws.

For a threshold $i$ from $1$ through $N$, consider the adjacent
labels $i-1,i$. The first draw interval omitting at least one
of these labels decides on which side the answer lies. Earlier
intervals contain both. If the deciding interval lies below $i$,
the output is below $i$, even in the disjoint case. If it lies at
or above $i$, the output is at or above $i$. Recall that $\mu>0$ is the
minimum normalized singleton mass. A tree reaching sink $i$ must distinguish
the two adjacent labels, so each threshold is decided with
probability at least $\mu$ on each fresh draw while undecided.
The process terminates almost surely, with mean number of draws at
most $N/\mu$ by summing the mean waiting times for the thresholds.

Increasing an input coordinate moves its draw interval to the
right. At any particular threshold the draw can therefore only
move from favoring the lower side toward being undecided or
favoring the upper side, or from undecided to favoring the upper
side. An upper decision cannot become a lower one under the same
sequence. If a threshold is never decided, the lower-endpoint
convention places the output below it. Thus $R$ is monotone for every
sequence. At $b(t)$ all draw intervals contain $t$, so $R(b(t))=t$
on every terminating sequence, hence almost surely. Let $L$ be the
median of three independent copies of $R$. It is measurable, is monotone for
every realization and fixes every boundary value on termination
of all three copies, hence almost surely.

\paragraph{Why take a median?}
Suppose the output changes in only one copy when we change the
input. Holding the other two outputs fixed, the median simply
projects the changing output onto the interval between them.
Thus only the part of the remaining uncertainty inside that
interval can matter. We bound the sum of these diameters over time
for a single input, then use that estimate to compare two inputs.

Fix $g$. Write $l,h$ for the smaller and larger of two independent
outputs at $g$. For a nonnegative number $j$ of draws of a third
independent sequence let $K_j$ be the
intersection of $[l,h]$ with its first $j$ draw intervals at $g$,
starting with $K_0$ equal to $[l,h]$. Continue drawing even after
a singleton has been determined. Empty sets and singletons have
diameter zero. We will show
\begin{equation}\label{dag:diam}
             \sum_{j\ge 0}\mathbb E\,\operatorname{diam}_d(K_j)
                         \le \frac52 .
\end{equation}
The sum starts with the uncertainty before any draw. The bound will
follow by adding the contributions at the two ends of each possible
nontrivial interval.

\paragraph{The distribution of one output.}
For one draw at $g$ write $\ell,u$ for the ends of its interval.
For each threshold $i$ let $A_i$ be the probability that $u$ is
below $i$ and $B_i$ the probability that $\ell$ is at least $i$.
Use the same definitions for the two exterior thresholds $0$
and $N+1$. Let $\sigma_i$ be the sum of these probabilities, and
$p_i,q_i$ the probabilities that $R(g)$ is at least $i$ and
below $i$, respectively. Then
\[
              p_i=B_i/\sigma_i,\qquad q_i=A_i/\sigma_i .
\]
The first quotient conditions on a decision and takes the fraction
favoring the upper side, since repeated independent draws leave
that fraction unchanged up to the first decision. The second takes
the fraction favoring the lower side by the same independence.
These two events are disjoint and $\sigma_i$ is positive.
At the exterior thresholds the decision is certain.
For each label $v$ write $D_v$ for its output probability, which
is $p_v-p_{v+1}$ by subtracting the two nested tails.

If the two distinct ends of $K_j$ are $v,t$ in increasing order,
then
\[
                        d(v,t)\le B_{v+1}+A_t .
\]
A fresh tree distinguishing the counts at $v,t$ has a draw interval
that cannot contain both labels. Its left endpoint is past $v$ or
its right endpoint precedes $t$, giving the bound by a union.
The diameter is the distance of the ends by monotonicity under
shortening. Charge the first term to the left endpoint and the
second to the right.

\paragraph{Left endpoint charges.}
Fix a label $v$ other than $N$. To have left endpoint $v$ and
positive diameter, $K_j$ must contain both $v$ and $v+1$.
There are two cases, illustrated in Figure~\ref{dag:projection}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
 \node[anchor=east] at (-.18,1.45) {other outputs};
 \node[anchor=east] at (-.18,.75) {first $j$ draws};
 \node[anchor=east] at (-.18,.05) {intersection $K_j$};
 \draw[deep,thick] (1,1.45)--(4.4,1.45);
 \draw[bluetree,thick] (0,.75)--(3.45,.75);
 \draw[sea,line width=1.5pt] (1,.05)--(3.45,.05);
 \draw[muted,dashed] (1,1.4)--(1,.1) (3.45,.7)--(3.45,.1);
 \node[dot,label=above:$l$] at (1,1.45){};
 \node[dot,label=above:$h$] at (4.4,1.45){};
 \node[dot,label=below:$v$] at (1,.05){};
 \node[dot,label=below:$t$] at (3.45,.05){};
 \node at (2.2,-.87) {(a) $v$ comes from $l$};
 \begin{scope}[xshift=5.9cm]
 \draw[deep,thick] (0,1.45)--(4.4,1.45);
 \draw[bluetree,thick] (1,.75)--(3.45,.75);
 \draw[sea,line width=1.5pt] (1,.05)--(3.45,.05);
 \draw[muted,dashed] (1,.7)--(1,.1) (3.45,.7)--(3.45,.1);
 \node[dot,label=above:$l$] at (0,1.45){};
 \node[dot,label=above:$h$] at (4.4,1.45){};
 \node[dot,label=below:$v$] at (1,.05){};
 \node[dot,label=below:$t$] at (3.45,.05){};
 \node at (2.2,-.87) {(b) A draw starts at $v$};
 \end{scope}
\end{tikzpicture}
\caption{The median projects one output onto the interval between
the other two. The middle row shows the common part of the first
$j$ draw intervals. In (a) this part already contains $l$.
In (b) a draw must supply the left endpoint of $K_j$.}
\label{dag:projection}
\end{figure}
\begin{enumerate}
\item The smaller of the two independent outputs is $v$ and the
larger exceeds $v$. The probability of this event is
$2D_v p_{v+1}$, using independence and the two possible orders.
Each of the first $j$ intervals must contain both adjacent labels,
with joint probability $(1-\sigma_{v+1})^j$.
Summing over $j$ and charging $B_{v+1}$ gives
\[
              2D_v p_{v+1}\frac{B_{v+1}}{\sigma_{v+1}}
                      =2D_v p_{v+1}^2 .
\]
The equality uses the upper decision probability, after summing
the geometric series to the reciprocal of $\sigma_{v+1}$.
\item The smaller output is strictly below $v$ and the larger is
strictly above it, of probability $2q_v p_{v+1}$ by the same
independence. Now at least one of the first $j$ intervals must
also start at $v$. Let $\beta_v$ be the probability of a draw
starting at $v$ and containing $v+1$. The joint probability
required of the $j$ intervals is
\[
            (1-\sigma_{v+1})^j-(1-\sigma_{v+1}-\beta_v)^j ,
\]
since the second term excludes all draws starting at $v$ from
the event that every interval contains both labels. After summing
and charging $B_{v+1}$, the contribution is
\[
 2q_v p_{v+1}B_{v+1}
   \left(\frac{1}{\sigma_{v+1}}-
         \frac{1}{\sigma_{v+1}+\beta_v}\right)
     =2p_{v+1}^2\,\frac{q_v\beta_v}{\sigma_{v+1}+\beta_v}.
\]
The equality subtracts the two geometric sums over a common
denominator and substitutes the formula for $p_{v+1}$.
\end{enumerate}

\paragraph{Both endpoints together.}
Let $E_v$ denote the fraction multiplying $2p_{v+1}^2$ in the
last display, with value zero at $N$. For right endpoints reflect
the labels by sending $t$ to $N-t$. In this order the chance of
an output strictly above the reflected $v$ is $q_v$, the chance
strictly below it is $p_{v+1}$, and the adjacent threshold now
has decision probability $\sigma_v$. Let $\alpha_v$ be the
probability of a draw ending at $v$ and containing $v-1$.
Write $H_v$ for $p_{v+1}\alpha_v/(\sigma_v+\alpha_v)$
for positive $v$ and zero at $0$. Thus the right endpoint terms
are $2D_v q_v^2$ and $2q_v^2 H_v$. At the extreme labels the
impossible cases contribute zero, taking $\alpha_0$ and $\beta_N$
to be zero.

The important point is that the two terms for endpoints created
by a draw share a single allowance of $D_v$. To see this, the
probability of starting at $v$ is $B_v-B_{v+1}$ and the probability
of ending there is $A_{v+1}-A_v$, by taking differences of nested
events. They bound $\beta_v$ and $\alpha_v$, respectively.
Dropping the nonnegative extra terms from the denominators of
$E_v,H_v$ and substituting the decision probabilities gives
\[
 E_v+H_v
 \le \frac{A_v(B_v-B_{v+1})+
              B_{v+1}(A_{v+1}-A_v)}{\sigma_v\sigma_{v+1}}
 \le \frac{A_{v+1}B_v-A_vB_{v+1}}{\sigma_v\sigma_{v+1}}
 =D_v .
\]
The first inequality drops the nonnegative increments in the
denominators, substitutes the decision probabilities, and
uses the two endpoint probability bounds.
The second increases the coefficient of $B_v-B_{v+1}$ from $A_v$
to $A_{v+1}$ and cancels the cross terms. In particular the slack
in this step has numerator $(A_{v+1}-A_v)(B_v-B_{v+1})$,
which is nonnegative. The final equality puts $p_v-p_{v+1}$ over
a common denominator. The exterior threshold conventions give
the same proof at $0$ and $N$.

It follows that the total contribution at $v$ is at most
\[
          2D_v\bigl(p_{v+1}^2+q_v^2+
                                \max\{p_{v+1}^2,q_v^2\}\bigr),
\]
by using the larger coefficient on the combined extra terms.
For $x$ in $[p_{v+1},p_v]$ the numbers $x$ and $1-x$ dominate
$p_{v+1}$ and $q_v$ respectively, by the endpoints of this interval.
These intervals have lengths $D_v$ and partition the unit interval
up to endpoints. The total is therefore bounded by
\[
 2\int_0^1\bigl(x^2+(1-x)^2+\max\{x^2,(1-x)^2\}\bigr)\,dx
                  =\frac52 .
\]
The equality uses one third for each square and seven twelfths for
the maximum, obtained by integrating twice the upper square $x^2$
from one half to one. This proves~\eqref{dag:diam}.

\paragraph{Changing the input.}
Now compare $g$ with a second input $g'$, using the same sequences.
Let $\rho$ abbreviate $\rho(g,g')$ in this calculation. A draw
is discrepant if the two input coordinates differ at the drawn
tree, an event of probability $\rho$. In one copy the chance of
different outputs is at most $\rho N/\mu$. Indeed a discrepancy
must occur by the stopping time at $g$. The decision to take each
draw depends only on prior draws, so summing over draw positions
bounds the probability by $\rho$ times the mean stopping time.
By independence and a union bound over pairs, at least two copies
change with probability at most $3(\rho N/\mu)^2$. On that event
charge at most one, the diameter bound for the normalized metric.

When precisely one copy changes, projection onto the interval of
the other two outputs gives the two medians. If the first discrepancy
in the changing copy occurs on draw $j+1$, both outputs lie in the
intersection of its first $j$ draw intervals at $g$. An earlier
collapse would have forced them to agree. After projection their
distance is at most the diameter of $K_j$. If the intersection
misses $[l,h]$ entirely, both project to the same endpoint.
For an upper bound keep just the event of a discrepancy at draw
$j+1$, dropping all other event restrictions. That draw is
independent of $K_j$, which uses only the earlier draws and the
other two sequences at $g$. Summing gives
\[
       \mathbb E\,d(L(g),L(g'))
            \le \frac{15}{2}\rho+3(\rho N/\mu)^2 .
\]
The first term uses~\eqref{dag:diam} times the discrepancy probability
for each of the three possible changing copies. The second covers
multiple changes by the preceding union bound.

To remove the quadratic error, fix a positive integer $M$ and split
each tree coordinate into $M$ identical copies of equal shares of
its mass. Index these copies separately, so their coordinates can
be chosen independently in the product domain. Repeat both inputs
on the copies. Ignoring the copy
indices in each draw gives exactly the original joint law of both
outputs. The label metric and $\mu$ are unchanged. Interpolate
between the inputs in $M$ steps, each step changing the next copy
of every coordinate. All intermediate vectors are in the product
of the coordinate ranges. Use the same three sequences throughout.
Each step has discrepancy probability $\rho/M$, so the triangle
inequality and the last estimate give
\[
       \mathbb E\,d(L(g),L(g'))
             \le \frac{15}{2}\rho+\frac{3}{M}(\rho N/\mu)^2 .
\]
The bound sums $M$ linear terms and $M$ squared terms at the reduced
discrepancy probability. Letting $M$ tend to infinity proves the
lemma. This splitting is only for the analysis.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{dag:universal}]
The count vectors on the boundary extend naturally to all faces.

\paragraph{From face labels to paths.}
For each face $f$ in the disk define an input $g(f)$ as follows.
For each positive-weight tree $Y$ and each sink $t$ reached by $Y$, the tree path
from $s$ to $t$ separates the disk into two sides. Give the side
incident with the counterclockwise boundary strictly after $t$ up to $s$ value one and the
other side value zero. Sum these indicators at $f$ over the sinks
reached by $Y$ to obtain its coordinate $g_Y(f)$. It is in the count range
because the prefix counts attain every integer from zero through the
total number reached. For each $i$ from zero through $N$, every sector
preceded by exactly $i$ positive-mass sinks in the order after $s$
borders a face $f$ with $g(f)=b(i)$. Precisely the paths to these sinks contribute
there. No positive-weight tree ends a branch at an omitted sink,
so its two neighboring sectors have the same value. This rule
also gives the values on both sides of the source.

For each directed arc $e$, take $f_e^-$ on its right and $f_e^+$
on its left. In every disk out-tree each path indicator is
nondecreasing across $e$ in this order. Indeed, it changes only
along its own directed path, where the counterclockwise boundary
arc from the sink back to $s$ closes the path with the side of
value one on its left. Consequently $g(f_e^-)\le g(f_e^+)$
coordinatewise and
\[
       \rho(g(f_e^-),g(f_e^+))\le\sum_{Y\ni e} z_Y .
\]
Only a positive-weight tree using the arc can change its
coordinate there. The indicators can be computed from the
incident faces by traversing face adjacencies without crossing
the path, starting at the sectors on each side. For any face labeling $\lambda$ in $\{0,\ldots,N\}$
with $\lambda(f_e^-)\le\lambda(f_e^+)$ for each arc and value $i$
at each sector preceded by $i$ positive-mass sinks after $s$, give
arc $e$ the interval $I_e=(\lambda(f_e^-),\lambda(f_e^+)]$.
Its hit mass is $d(\lambda(f_e^-),\lambda(f_e^+))$, also when the
labels coincide and the interval is empty.

Applying any coordinatewise nondecreasing map sending $b(i)$ to $i$
to the vectors $g(f)$ gives such a labeling. The same holds almost
surely for any measurable random map having both properties almost
surely and satisfying the bound of Lemma~\ref{dag:round} for every
pair of inputs. Use the same map at all faces. Multiplying the
rounding bound by the nonnegative arc costs and summing gives
\[
 \mathbb E\sum_e c_e m(I_e)
 \le \kappa\sum_e c_e\sum_{Y\ni e}z_Y=\kappa C(z),
\]
since each tree is charged only on its own arcs under the normalized
measure. The map of Lemma~\ref{dag:round} can even be restricted
to the probability-one event on which all boundary values are
fixed simultaneously. This gives both properties everywhere without
changing the expectation.

For any such monotone, boundary-matching labeling and any
positive-mass sink $t\in\{1,\ldots,N\}$, give each face the binary
value indicating that its label is at least $t$. Its signed change
from $f_e^-$ to $f_e^+$ equals the indicator of $t\in I_e$. Thus
its positive changes select exactly the arcs whose interval contains $t$.
With unit flow on each such
arc, the imbalance at an interior vertex is zero by telescoping
the signed changes around its rotation. At a boundary vertex use a
semicircle. The two end values are prescribed because boundary
labels are fixed. They coincide with those of the side indicator
of every tree path from $s$ to $t$ in the support. At least
one such path exists by positive singleton mass. The boundary imbalances are therefore those of such a path,
one unit leaving $s$, one entering $t$, and zero elsewhere.
If the vertices reachable from $s$ along selected arcs excluded
$t$, their total outflow would exceed their inflow although no
selected arc leaves them. Hence the selected arcs contain a
simple directed $s$--$t$ path.

\paragraph{Choosing the labels deterministically.}
If $N=0$, then $z$ has total mass zero since every tree has
a sink leaf. Empty intervals and no paths give cost zero.
For $N\ge1$ use the normalized weights. For each of the three
sequences maintain the current nonempty interval at each face,
initially $[0,N]$. The conditional objective is the expected sum of arc
costs times the normalized distances
$d(\lambda(f_e^-),\lambda(f_e^+))$ between the final median labels of incident
faces. To evaluate it, consider any two faces and one sequence.
Their pair of current intervals takes at most $(N+1)^4$ values,
by the four endpoints. A common draw updates both by intersection
or projection as above, fixing singletons. From every unfinished pair a positive
weight draw changes at least one interval, by distinguishing two
adjacent labels in a nonsingleton interval. Skip draws that change
neither. We skip draws only when evaluating this table for this
pair. The algorithm itself chooses one draw for all faces of
a copy. Conditional on a change, use the original weights restricted
to changing draws and renormalized. Since total interval size
strictly decreases at a change, this gives a finite recursion
for the exact joint distribution of the two final labels from any
state. This is the absorption law for independent draws from $z$,
since the first changing draw has this conditional distribution
and occurs almost surely.
Combine the three independent pair distributions to evaluate the
expected distance between the medians. Add the resulting terms
over arcs by linearity. Initially this objective is at most
$\kappa C(z)$ in normalized units.

In any unfinished sequence there is a positive-weight draw strictly shrinking at least
one face interval without increasing the conditional objective.
Indeed, averaging over the next draw gives the current objective,
and a draw changing nothing leaves the objective unchanged.
Enumerate the support to choose such a draw, applying it to every
face in that sequence. Each face interval shrinks at most $N$
times in each of the three copies. Thus at most $3N|\mathcal F|$
draws suffice, where $\mathcal F$ is the face set. When all intervals
are singletons, take the median at each face and extract simple
directed paths as above for precisely the positive-mass sinks. Each fixed
sequence prefix consists of positive probability draws, so the
boundary and monotonicity properties still apply.

All computations have polynomial bit complexity. Scale the positive
draw weights to integers $w_Y$ by the least common multiple of
their denominators, and put $W_z=\sum_Y w_Y$. Each transition
denominator after skipping unchanged draws is a sum of these
integers in $[1,W_z]$. For each face pair $(f,f')$, multiplying
the denominators over all unfinished pair states gives a common
denominator $\Delta(f,f')\le W_z^{(N+1)^4}$ for all table entries
and transition partial sums, since a strictly shrinking history
visits each state at most once. Combining the three copies and
taking the normalized distance gives a denominator dividing
$W_z\Delta(f,f')^3$. Thus if $D_c$ is a common denominator of
the arc costs obtained by multiplying their denominators, the
objective has denominator dividing
$D_c W_z\prod_e\Delta(f_e^-,f_e^+)^3$. These products have
polynomial bit length, and the probabilities and distances are at
most one, so the objective is bounded by $\sum_e c_e$. Finally undo the normalization of the measure and lift
each nonempty interval to its contiguous hull in the original sink
order. This preserves its unnormalized hit mass and gives total
interval cost at most $(15/2)C(z)$ for the original measure.
\end{proof}

\begin{procedure}{Simultaneous paths for one source and tree measure}
\label{dag:one-source}
\begin{enumerate}
\item Given the single-source disk, nonnegative rational arc
costs and measure $z$ of Lemma~\ref{dag:universal}, omit sinks of
zero singleton mass from the order. If none remain, return empty
intervals on all arcs and no paths. Otherwise normalize $z$ to a
probability measure, number the remaining sinks $1,\ldots,N$ in
boundary order after $s$, and form the count vectors $g(f)$ on faces.
\item Start three copies with the full label interval $[0,N]$ at
every face. A draw of $Y$ at face $f$ intersects the current
interval with $J_Y(g(f))=\{t\in\{0,\ldots,N\}:b_Y(t)=g_Y(f)\}$.
If disjoint, keep the nearer endpoint of the current interval as
a singleton. For each ordered pair of incident faces $(f_e^-,f_e^+)$
tabulate the joint law of their final labels in one copy, in
increasing order of total interval size, skipping unchanged draws
and renormalizing over those that strictly shrink at least one interval.
\item While a nonsingleton interval remains, choose a copy with
such an interval. Try all trees of positive weight. Use the tables
to choose one that strictly shrinks a face interval in that copy
without increasing the conditional expected normalized cost
$\sum_e c_e\mathbb E[d(\lambda(f_e^-),\lambda(f_e^+))]$ after
taking medians over the three independent copies. Update every face in
that copy with the chosen tree, leaving the others unchanged.
\item Once all intervals are singletons, take the median $\lambda(f)$
at each face and form $I_e=(\lambda(f_e^-),\lambda(f_e^+)]$.
For each remaining sink find a simple directed path from $s$ using only
arcs whose interval contains that sink. Return these paths (none
for omitted sinks) and the intervals lifted to their contiguous
hulls in the original order, keeping empty intervals empty.
\end{enumerate}
\end{procedure}

\subsection{Finding an exchange by linear programming}\label{dag:lp}

We combine the contour rules with the disk rules of
Lemma~\ref{lem:derivation}. The contour rules report requests and
savings. For each source the disk rules report the intervals hit
by one tree and the sum of the costs of its paths. We use masses
on rules to describe distributions without listing all derivations.

In either system there are finitely many rules and finitely
many designated start states. Each rule expands one parent state
into a finite, possibly empty list of children. Use one nonnegative
rational variable $x_p$ per rule $p$ and nonnegative rational
external masses supported on the start states. At each
state require the sum of the masses of rules expanding that state
to equal the mass of all calls to it as a child, counted with
multiplicity, plus the external mass at that state.
For any finite acyclic rule system these are precisely the balances
obtained by summing complete derivations with nonnegative rational
weights. Indeed, every nonroot occurrence is called once.
Conversely, in a nonzero balanced assignment, take the first state
with positive outgoing rule mass in a topological order from
parents to children. It has no positive incoming calls, so its
outgoing mass equals its positive external mass. Trace a complete
derivation from it by choosing positive-mass rules recursively.
The balances ensure that each required rule exists and acyclicity
ensures termination. Subtract the largest multiple $w$ of the
derivation allowed by the variables, dividing each used rule mass
by its multiplicity before taking the minimum. This preserves all
balances after reducing the external mass at the root by $w$,
which cannot exceed the chosen root rule's mass, and exhausts at
least one positive rule. When total start mass vanishes,
acyclicity forces the remaining masses to vanish. Thus the list
of complete derivations with strictly positive rational weights
has length at most the initial number of positive-mass rules.
Each subtraction multiplies a common denominator by at most the
derivation length, since one need only multiply by the minimizing
rule's multiplicity. Hence all extracted weights have a common
denominator at most the least common multiple of the initial rule-mass
denominators times the product of the extracted derivation lengths.
This gives polynomial list and bit lengths when the rule count and
derivation lengths are polynomial, since no mass increases.

For the finite loopless planar instance with nonnegative rational
arc costs, cut along the current pruned feasible out-tree $F$ rooted
at $r$, keeping a separate traversable copy of each red arc.
Fix a positive integer radius bound $a$ and set $K=12(2a+5)+12$.
Use the above balances in each system.
Take start mass one for the contour system. Any decomposition gives
a probability distribution on specifications, denoted by $\pi$.
For a boundary source $s$ and a possibly empty interval $I$ in
the sink order after $s$, let $H_{s,I}$ be the linear sum of the
contour rule masses times their hit reports for $s,I$. This equals
the probability under $\pi$ that $A_s$ meets $I$.
Use a separate disk system for each $s$, allowing only start
rules with that source and total start mass between zero and one.
The empty interval has zero report in both systems. For a
nonempty interval of sinks take the full interval of boundary vertices from
the first sink to the last in the order cut at $s$. It excludes
$s$ and has exactly the specified sinks, so the report from
Lemma~\ref{lem:derivation} for the singleton source and this
interval gives the desired hit. Other sources cannot occur
inside a directed path since they have no entering arc. Write $m_s(I)$ for the mass hitting $I$
reported by the disk system for $s$ and $U$ for the total weighted path cost in all disk
systems. Impose
\[
                         H_{s,I}\le m_s(I)
                 \qquad\text{for every boundary source $s$ and sink interval $I$ after $s$}.
\]
These constraints require enough mass to cover each interval request
in expectation. The two descriptions need no other joint constraints.
All entries and the expected savings are linear in rule masses by
the additive reports. With $\kappa=15/2$, maximize
\[
                           \mathbb E_\pi S-\kappa U .
\]
Keeping all red arcs with any single root component rank in
$\{1,\ldots,n\}$ and requesting nothing gives a feasible rational point
of value zero. Indeed the contour with a single component and no
used boundary vertices admits a derivation by successively joining consecutive
symbols one at a time. Each subset so formed is one cyclic interval,
with no crossing pointers and only constant exposed pairs. Give
this derivation unit mass and every disk system zero mass. Requests,
savings and disk path costs then vanish.

The feasible region is bounded, since the total \emph{start} mass
per system is at most one and every derivation has length bounded
by a universal polynomial in $|V|+|E|$, independent of $a$.
Indeed, a contour derivation uses $2N$ rules including the start,
where $N$ is the contour length. A disk derivation selecting $h$
sinks uses $2h$ rules, one start, $h-1$ splits and $h$ final rules.
Both $N$ and $h$ are at most $3|V|+2|E|$ by counting traversals,
visits and boundary incidences. Thus the total
rule mass in each system, hence every coordinate, is bounded by
the same polynomial. The decomposition argument also works over
the reals, omitting the denominator bound.

For fixed $a$ the numbers of variables and constraints are polynomial
in $|V|+|E|$. All matrix, right-hand-side and objective coefficients
have bit lengths bounded by a universal polynomial in $|V|+|E|$
and the binary lengths of the arc costs, since the rules use
integer counts and costs of arcs or simple paths. The nonempty
bounded rational polytope admits a rational optimum over both
real and rational feasible points. For fixed $a$ we can compute
an optimal rational assignment and its value deterministically in
polynomial time in the binary input length~\cite{Schrijver}.

\begin{procedure}{Find an exchange for the current tree and radius bound}
\label{dag:algorithm}
\begin{enumerate}
\item Given the finite loopless planar instance with sphere embedding
and nonnegative rational arc costs, the current pruned feasible
out-tree $F$ rooted at $r$ and a positive integer $a$, cut at $F$.
Keep a separate traversable copy of each red arc and private
degree-one boundary vertices. Use the corresponding contour
sequence. Form the contour rules with $K=12(2a+5)+12$ and start
mass one, and the disk rules of Lemma~\ref{lem:derivation} for
each boundary source with start mass in $[0,1]$.
\item Find an optimal rational solution of the linear program. Greedily
decompose the rule masses of each system into positively weighted
complete derivations as above.
\item For each boundary source $s$, realize each disk derivation
by a shortest simple directed path for each path rule occurrence.
Extract a search out-tree from $s$ in their union and prune to the
selected sinks. Remove all other boundary sources and their outgoing
arcs. Sum weights of identical trees to form $z_s$ and apply
Algorithm~\ref{dag:one-source} with the original costs to obtain
paths from $s$ to exactly the sinks of positive singleton mass.
\item For each contour derivation of positive weight, combine its
kept red arcs with the step~3 paths to its requested sinks at each source.
Restore the original endpoints in $G$, extract a search out-tree from
$r$ in the combined arc set, and prune to $T\cup\{r\}$. Return a
cheapest resulting out-tree, breaking ties arbitrarily.
\end{enumerate}
\end{procedure}

\begin{proof}[Proof of Lemma~\ref{dag:search}]
Each realized exchange satisfying the drawing and radius hypotheses
has a contour derivation by
Section~\ref{dag:parse}. Use that derivation with unit mass and
one disk derivation of unit mass per used source, leaving unused
systems empty. This gives exactly the same interval reports on
the two sides, with total path cost at most $D$ by
Lemma~\ref{lem:derivation}. Hence the optimum objective is at
least $S-\kappa D$.

For the reverse direction, let $z_s$ be the measure on disk trees
computed in step 3 of Algorithm~\ref{dag:algorithm}. Its interval
masses are $m_s(I)$ by Lemma~\ref{lem:derivation}. In particular
all requested paths in step 4 exist by the singleton constraints.
If $D_{\mathrm{out}}$ is the sum over sources of the costs of the
unions of requested paths in a random specification from $\pi$,
then
\[
       \mathbb E_\pi D_{\mathrm{out}}
                 \le \kappa\sum_s C(z_s)\le \kappa U .
\]
The first inequality applies the consequence of
Lemma~\ref{dag:universal} separately at each source using the
interval constraints. The second uses the cost bound of the disk
derivations after taking unions and pruning. No independence between
requests is required. The component ranks ensure feasibility of
each returned candidate, and pruning can only lower the cost.
The best candidate improves on $W$ by at least the objective,
which proves the lemma.
\end{proof}

\subsection{Choice of parameters and completion of the proof}
\label{dag:parameters}

\begin{proof}[Proof of Theorem~\ref{thm:dagintro}]
In the feasible case take $O$ to be a pruned optimum tree and $B$ its cost
for the analysis. Neither is needed by the algorithm.
Reserve half the additive slack for the grouping estimate.
Choose the allowable excess $\delta$ in the expected number of
groups and the stopping parameter $\eta$ as follows.
\[
             \delta=\frac{\varepsilon}{2\kappa},
             \qquad \eta=\frac{\varepsilon}{2(\kappa+\varepsilon)}.
\]
The first choice allows an extra cost of $\varepsilon B/2$ after
multiplying the grouping cost by $\kappa$. The second is the
fraction of the target ratio represented by the other half of
the slack. Use $j$ from Section~\ref{dag:predecessors}, choose $L$
by Lemma~\ref{dag:balls}, and use $2L+j+2$ as the radius bound $a$
by Lemma~\ref{dag:radius}. All these choices depend only on the
two fixed parameters of the theorem.

\begin{procedure}{Repeated exchanges for bounded weak diameter}
\label{dag:iterate}
\begin{enumerate}
\item Given a finite loopless planar instance with sphere embedding,
nonnegative rational arc costs and $n=|V|$ vertices (including
any added leaves and vertices unreachable from $r$), fix a positive
rational $\varepsilon$ and a nonnegative integer $d_0$ bounding
the weak diameter of each strongly connected component in the
whole underlying undirected graph. Test directed reachability
from $r$. Report infeasibility if some terminal is unreachable,
and return any zero-cost feasible out-tree rooted at $r$, possibly
unpruned, if the zero-cost arcs suffice. Otherwise start with any
pruned feasible out-tree $F$ rooted at $r$.
\item With $W=c(F)$ the current cost, apply Algorithm~\ref{dag:algorithm}
to $F$ with bound $a=2L+j+2$ to obtain $F'$. Here $j=3d_0+2$
and $L$ is fixed by the rational tests in Lemma~\ref{dag:balls}.
Take $q=1+1/h$ for the least integer $h\ge1$ with $q^{2j}\le1+\delta/2$,
then the least even $L>4j$ with $M_{2L}^2q^{-L/2}\le\delta/2$,
where $M_s=2(2s+1)\binom{s+3}{3}$.
\item If $W-c(F')>\eta W/n$, replace $F$ by $F'$ and repeat
step~2. If $W-c(F')\le\eta W/n$, return $F$.
\end{enumerate}
\end{procedure}

For the approximation guarantee apply Algorithm~\ref{dag:iterate}
after the private zero-cost leaf reduction of Section~\ref{sec:model}.
Step~1 handles infeasibility and zero cost. Otherwise the pruned
optimum has $B=c(O)=\mathrm{OPT}>0$, the minimum over all feasible
arc sets. Use the stated $L$ or any nonnegative integer $L$ satisfying
Lemma~\ref{dag:balls} for $j,\delta$, with $a=2L+j+2$.
For every pruned feasible out-tree $F$ rooted at $r$ of cost $W=c(F)$,
the grouping of Section~\ref{dag:groups} gives at most $n$ realized
exchanges satisfying the radius-$a$ drawing hypothesis of
Lemma~\ref{dag:search}, whose scores $S-\kappa D$ sum to at least
\[
 W-\kappa(1+\delta)B=W-(\kappa+\varepsilon/2)B,
\]
by substituting the choice of $\delta$. If the current cost exceeds
$(\kappa+\varepsilon)B$, then
\[
 W-(\kappa+\varepsilon/2)B
    > W-\frac{\kappa+\varepsilon/2}{\kappa+\varepsilon}\,W
    = \eta W .
\]
The inequality substitutes the strict upper bound on $B$ from
the current cost assumption, with a negative coefficient. The
equality subtracts the fractions and uses the definition of
$\eta$. Some group therefore has score greater than $\eta W/n$.
Lemma~\ref{dag:search} supplies a pruned feasible out-tree meeting
its improvement bound. Every tree $F'$ meeting that bound, in
particular every output of Algorithm~\ref{dag:algorithm}, satisfies
$W-c(F')>\eta W/n$. Since the outputs are pruned and feasible,
Algorithm~\ref{dag:iterate} can stop in this branch only at a pruned
feasible out-tree $F$ rooted at $r$ with $c(F)\le(\kappa+\varepsilon)B$.

For every input of Algorithm~\ref{dag:iterate}, $n\ge1$ and
$0<\eta<1/2$, so $0<1-\eta/n<1$. The strict acceptance test gives
$c(F')<(1-\eta/n)c(F)$. After $i$ accepted changes from $F_0$
the cost is therefore at most $(1-\eta/n)^i c(F_0)$. Every arc set,
including any out-tree, costs at most $\sum_e c_e$ by nonnegativity.
If it has positive cost, a smallest positive arc cost $c_{\min}$
exists and bounds its cost from below. In particular, these bounds
hold for every feasible out-tree when zero-cost arcs do not suffice.

Let $L_{\rm in}$ be $|V|+|E|$ plus the sum of the framed binary
lengths of the reduced arc costs. This is at most the full binary
input length, which includes terminal indicators, the root, the
arc list and the rotation system. Every arc cost, every arc-set
cost and $c_{\min}$ when defined have reduced numerators and
denominators of at most $L_{\rm in}$ bits. Indeed, use the product
of the input denominators and allow $|E|$ extra bits for adding
the scaled numerators. Thus, for any positive-cost initial tree,
\[
 \ln\frac{c(F_0)}{c_{\min}}
 \le \ln\frac{\sum_e c_e}{c_{\min}}
 \le 2L_{\rm in}\ln 2 ,
\]
since each positive cost lies between $2^{-L_{\rm in}}$ and
$2^{L_{\rm in}}$. If zero-cost arcs do not suffice, every sequence
of feasible trees with $t$ accepted changes satisfies
\[
 c_{\min}\le c(F_t)\le e^{-t\eta/n}c(F_0),
 \qquad t\le\frac n\eta\ln\frac{c(F_0)}{c_{\min}},
\]
using $1-x\le e^{-x}$ and taking logarithms. Thus the number of
search calls, including the last rejected call, is at most
$1+(2/\eta)L_{\rm in}^2$, uniformly in $L$. An early exit in
step~1 makes no calls.

With private zero-cost terminal leaves and fixed $\varepsilon,d_0,L$,
implement step~2 by the deterministic polynomial-time search of
Lemma~\ref{dag:search} and fix all tie choices deterministically.
The entire algorithm runs in polynomial time in the full binary
input length. With the stated choice of $L$ the algorithm and
bound depend only on $\varepsilon,d_0$. Finding an embedding, deleting loops and
reducing to private leaves preserve the guarantee.
Removing the added leaf arcs gives the required feasible arc set on
the original input, with $d_0=0$ in the acyclic case.
\end{proof}
\endgroup

\section{Consequences and limits of the reduction}

\begin{corollary}\label{cor:genus}
Suppose that for some real $C$ a deterministic polynomial-time
$C$-approximation is available for arbitrary planar digraphs. Use
finite directed multigraphs with nonnegative rational costs, counting
parallel and antiparallel arcs and self-loops separately. For instances
given with a combinatorial embedding on a connected closed surface of
Euler genus $g\in\mathbb N$ and Euler characteristic $2-g$, there is a
deterministic $(C+2g)$-approximation using time and space polynomial
in the binary input length uniformly in $g$. It reports infeasibility
if a terminal is unreachable and otherwise returns a feasible set of
cost at most $(C+2g)\mathrm{OPT}$, hence of cost zero if $\mathrm{OPT}=0$. In particular, the factor
is $8500+2g$ by Theorem~\ref{thm:constant10}. For acyclic
digraphs and every fixed positive rational $\varepsilon$ the
factor is $15/2+\varepsilon+2g$ by Theorem~\ref{thm:dagintro},
independently of the hypothesis on $C$. The polynomial bounds may
then depend on $\varepsilon$ and remain uniform in $g$.
\end{corollary}
\begin{proof}
An embedding specifies cyclic orders of incident half-edges and
a twist bit per edge. These determine a regular neighborhood with
one boundary circle per facial walk and one per isolated vertex.
Each complementary region $R$ is given with its incident circles,
numbering $h_R$, and its Euler genus $g_R\ge0$. The incidence graph
of graph components and regions is connected. Adding the Euler
characteristics of the neighborhood and regions along circles gives
\[
 \chi=|V|-|E|+\sum_R(2-g_R-h_R)=2-g.
\]
For a nonempty connected graph the embedding is cellular if each
region is an open disk ($h_R=1$, $g_R=0$). Thus the number of faces
is $2-g-|V|+|E|$. The dual multigraph has one vertex per face and
one edge per primal edge. A connected subgraph has one disk face
if its neighborhood has one boundary circle and capping it preserves
the ambient Euler characteristic.

Use the original costs. Discard vertices unreachable from $r$,
after checking feasibility. Compute the minimum directed path costs from $r$.
For each distinct finite distance $D$, keep the vertices of
distance at most $D$ and their induced arcs. Skip the trial if
any terminal was discarded. Consider the trial in which $D$
is the largest distance of a vertex of an optimal out-tree.
This retains the tree and $D\le\mathrm{OPT}$, since the cost
of each root path in that tree is at most the cost of the whole
tree. All retained
vertices still have their original distances, by nonnegativity.

The remaining graph is nonempty and its underlying undirected
graph is connected. More generally, for any such subgraph restrict
the cyclic incidence orders and edge twists to the subgraph. Take
a closed regular neighborhood of its drawing and cap each boundary
circle with a disk, including the single circle for an isolated
vertex. This gives a cellular embedding on a connected closed
surface of Euler genus $g'\in\mathbb N$ with $g'\le g$. Indeed each connected component
of the removed complement with a positive number $h$ of boundary
circles has Euler characteristic at most $2-h\le h$, by the
Euler characteristic formula and positivity of $h$. Its
replacement has characteristic $h$, so capping cannot increase
Euler genus. For genus zero use the planar algorithm directly to obtain the
candidate for this trial.

We use a tree--cotree decomposition~\cite{Epp}, as in the cut
graph construction of Borradaile, Demaine, and Tazari~\cite{BDT}.
Only the directed tree paths to the endpoints will be purchased.

Take a shortest-path out-tree $T_0$ from $r$ to all retained
vertices. Call an arc tight when the head distance equals the tail
distance plus the arc cost. A search along tight arcs constructs
such a tree even with zero costs. In the dual take a spanning tree using
only edges dual to edges outside $T_0$. Such edges connect
all faces because the complement of a thickened tree is
connected. Euler's formula gives exactly $g'$ remaining
primal edges $E_0$ in neither tree (counting parallel arcs
separately). The drawing of $T_0\cup E_0$ has one disk face.
Indeed remove the primal edges of the dual tree one by one.
Each removal joins two distinct disk faces along a boundary
interval, as each dual tree edge joins two previously
unconnected groups of faces.

Keep in $T_0$ just the rooted paths to the endpoints of $E_0$
and denote their union by $P$. Pruning the other pendant
branches leaves one disk face, since deleting a pendant edge
only retracts a slit in the face. Buy $P$ for at most $2g'D$.
The root now reaches every vertex of the cut graph $P\cup E_0$.
The edges in $E_0$ themselves need not be bought.

In the disk, drop the cut-graph vertices from the list of
required terminals and discard all arcs entering them. Give
each remaining departure from the cut graph a distinct boundary
vertex. Attach a new root to these vertices by free outward arcs
drawn in the complementary disk as a star. The resulting graph
is planar. Each remaining terminal has a route in the optimal
tree whose suffix after its last cut-graph vertex is present,
so the planar optimum is at most $\mathrm{OPT}$. Conversely,
any planar solution lifts with $P$ to a solution in the
original graph, since $P$ reaches the tail of every departure.
Taking the best lifted solution proves the bound. In an acyclic
instance every directed cycle in the planar problem would have to
avoid the new root and its immediate successors, and hence would already
be present in the original graph. Thus we can also apply
Theorem~\ref{thm:dagintro} for acyclic inputs. The construction
uses local incidence orders and, on a nonorientable surface,
edge twists or equivalent face-tracing data from the supplied
embedding. All operations are polynomial in the input size.
\end{proof}

\paragraph{Why arboricity alone is insufficient.}
In any finite directed Steiner tree instance, with the conventions
of Section~1 but without the planarity assumption, subdivide each arc $e=(u\to v)$ once at its own new
vertex $x_e$, keeping $r$ and $T$ unchanged. There are now
$|V|+|E|$ vertices and $2|E|$ arcs. Put the old cost $c_e$ on
$u\to x_e$ and give $x_e\to v$ cost zero. In the underlying
undirected multigraph all first edges form a star forest and
all last edges form another, edge-disjoint from the first.
This holds even for a loop, whose two halves lie in different
forests. Each feasible solution in the original instance extends
at exactly the same cost by taking both halves of each chosen arc.
Conversely, in any feasible subdivided solution choose one directed
path from $r$ to each original terminal. Retain exactly the original
arcs whose two halves occur on these paths. Suppressing
the subdivision vertices on these paths recovers a feasible solution
at no greater cost. This preserves feasibility, optimum cost, the
terminal count and also acyclicity when present. All three operations
take deterministic polynomial time. Thus for every rational $\alpha$
a deterministic polynomial-time $\alpha$-approximation on graphs of
arboricity at most two, even just on unions of two edge-disjoint
star forests, gives one for unrestricted instances and likewise
for directed acyclic graphs. Fixed excluded
minors impose stronger conditions. The surface argument above
does not treat every fixed excluded minor.
\section{Further questions}

The gap between the two guarantees has a specific source. In an
acyclic graph we can prescribe incoming paths at common vertices
independently. In the general case we pay separately for two kinds
of connectivity and for the recovery of the paths that the root
will use. Can one carry out the exchanges of
Section~\ref{dag:section} while controlling directed cycles
without a diameter assumption? A second question is whether the
cut relaxation for planar directed Steiner tree has a constant
integrality gap. The statistics used here involve whole trees
between successive visits to the boundary. Recovering comparable information from
individual flows would give a different route to this question.

\paragraph*{AI Use Statement.}
This work resulted from extensive interaction between the author and OpenAI Astra, with the
author providing suggestions and critically checking Astra's responses through iterative exchanges.
OpenAI Astra was also used in writing and revising the manuscript through detailed prompts
from the author, with Gemini Neon assisting in some parts. The author directed the process
and evaluated the proposed ideas and arguments. Lean formalization files associated with the
main qualitative algorithmic statements and supporting results are available on GitHub https://github.com/hajiaghayi/PlanarDirectedSteiner.

\bibliographystyle{plain}
\bibliography{PlanarDirectedSteiner}

@inproceedings{FM,
 author={Friggstad, Zachary and Mousavi, Ramin},
 title={An {$O(\log k)$}-Approximation for Directed {Steiner} Tree in Planar Graphs},
 booktitle={50th International Colloquium on Automata, Languages, and Programming (ICALP)},
 series={LIPIcs},volume={261},pages={63:1--63:14},year={2023},doi={10.4230/LIPIcs.ICALP.2023.63}}

@misc{FMQ,
 author={Friggstad, Zachary and Mousavi, Ramin},
 title={A Constant-Factor Approximation for Quasi-bipartite Directed {Steiner} Tree on Minor-Free Graphs},
 howpublished={\href{https://arxiv.org/abs/2111.02572v3}{arXiv:2111.02572v3}},year={2022}}

@inproceedings{BDHM,
 author={Bateni, MohammadHossein and Demaine, Erik D. and Hajiaghayi, MohammadTaghi and Marx, D{\'a}niel},
 title={A {PTAS} for Planar Group {Steiner} Tree via Spanner Bootstrapping and Prize Collecting},
 booktitle={Proceedings of the 48th Annual ACM Symposium on Theory of Computing (STOC)},pages={570--583},year={2016}}

@inproceedings{CJKZZ,
 author={Chekuri, Chandra and Jain, Rhea and Kulkarni, Shubhang and Zheng, Da Wei and Zhu, Weihao},
 title={From Directed {Steiner} Tree to Directed Polymatroid {Steiner} Tree in Planar Graphs},
 booktitle={32nd Annual European Symposium on Algorithms (ESA)},series={LIPIcs},volume={308},year={2024},doi={10.4230/LIPIcs.ESA.2024.42},note={Article 42}}

@inproceedings{DHK,
 author={Demaine, Erik D. and Hajiaghayi, MohammadTaghi and Klein, Philip N.},
 title={Node-Weighted {Steiner} Tree and Group {Steiner} Tree in Planar Graphs},
 booktitle={Automata, Languages and Programming (ICALP)},year={2009}}

@book{Schrijver,
 author={Schrijver, Alexander},
 title={Theory of Linear and Integer Programming},
 publisher={Wiley}, year={1986}}

@inproceedings{GLL,
 author={Grandoni, Fabrizio and Laekhanukit, Bundit and Li, Shi},
 title={{$O(\log^2 k/\log\log k)$}-Approximation Algorithm for Directed {Steiner} Tree: A Tight Quasi-Polynomial-Time Algorithm},
 booktitle={Proceedings of the 51st Annual ACM Symposium on Theory of Computing (STOC)},year={2019},
 note={Theorem numbers refer to \href{https://arxiv.org/abs/1811.03020v1}{arXiv:1811.03020v1}}}

@article{vdH,
 author={van den Heuvel, Jan and Ossona de Mendez, Patrice and Quiroz, Daniel and Rabinovich, Roman and Siebertz, Sebastian},
 title={On the generalised colouring numbers of graphs that exclude a fixed minor},
 journal={European Journal of Combinatorics},volume={66},pages={129--144},year={2017}}

@article{GKRSS,
 author={Grohe, Martin and Kreutzer, Stephan and Rabinovich, Roman and Siebertz, Sebastian and Stavropoulos, Konstantinos},
 title={Coloring and Covering Nowhere Dense Graphs},
 journal={SIAM Journal on Discrete Mathematics},volume={32},number={4},pages={2467--2481},year={2018}}

@article{GKS,
 author={Grohe, Martin and Kreutzer, Stephan and Siebertz, Sebastian},
 title={Deciding First-Order Properties of Nowhere Dense Graphs},
 journal={Journal of the ACM},volume={64},year={2017},note={Article 17}}

@inproceedings{MPVX,
 author={Miller, Gary L. and Peng, Richard and Vladu, Adrian and Xu, Shen Chen},
 title={Improved Parallel Algorithms for Spanners and Hopsets},
 booktitle={Proceedings of the 27th ACM Symposium on Parallelism in Algorithms and Architectures (SPAA)},year={2015},pages={192--201}}

@inproceedings{CJ,
 author={Chekuri, Chandra and Jain, Rhea},
 title={A Polylogarithmic Approximation for Directed {Steiner} Forest in Planar Digraphs},
 booktitle={Proceedings of the 2025 ACM-SIAM Symposium on Discrete Algorithms (SODA)},pages={2095--2110},year={2025}}

@inproceedings{Epp,
 author={Eppstein, David},
 title={Dynamic Generators of Topologically Embedded Graphs},
 booktitle={Proceedings of the Fourteenth Annual ACM-SIAM Symposium on Discrete Algorithms (SODA)},
 year={2003},pages={599--608}}

@article{BDT,
 author={Borradaile, Glencora and Demaine, Erik D. and Tazari, Siamak},
 title={Polynomial-Time Approximation Schemes for Subset-Connectivity Problems in Bounded-Genus Graphs},
 journal={Algorithmica},volume={68},number={2},year={2014},pages={287--311}}

@article{DMW,
 author={Dujmovi{\'c}, Vida and Morin, Pat and Wood, David R.},
 title={Layered Separators in Minor-Closed Graph Classes with Applications},
 journal={Journal of Combinatorial Theory, Series B},volume={127},year={2017},pages={111--147}}

@article{BK,
 author={Borradaile, Glencora and Klein, Philip N.},
 title={An {$O(n\log n)$} Algorithm for Maximum {$st$}-Flow in a Directed Planar Graph},
 journal={Journal of the ACM},volume={56},number={2},year={2009},note={Article 9}}
\end{document}